\documentclass[10pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in,headsep=18pt,footskip=24pt]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{microtype}
\SetExpansion[context=]{encoding=*,family=tt*}{0}
\usepackage{xcolor}
\definecolor{linknavy}{rgb}{0.05,0.20,0.48}
\definecolor{citegreen}{rgb}{0.08,0.36,0.20}
\definecolor{urlblue}{rgb}{0.06,0.24,0.52}
\usepackage[
  colorlinks=true,
  linkcolor=linknavy,
  citecolor=citegreen,
  urlcolor=urlblue,
  linktoc=all,
  hypertexnames=true,
  bookmarksnumbered=true,
  bookmarksopen=true,
  bookmarksopenlevel=1
]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\makeatletter
\def\l@section{\@tocline{1}{3pt}{0pt}{2.1em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2.1em}{2.8em}{}}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PPproj}{\mathbb{P}}
\newcommand{\DD}{\mathbb{D}}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\Gm}{\mathbb{G}_m}

\newcommand{\OO}{\mathcal{O}}
\newcommand{\EE}{E}
\newcommand{\AAb}{A}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\JJ}{J}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\TT}{\mathcal{T}}

\newcommand{\VV}{\mathcal{V}}
\newcommand{\fS}{\mathfrak{S}}
\newcommand{\fM}{\mathfrak{M}}
\newcommand{\fN}{\mathfrak{N}}
\newcommand{\fC}{\mathfrak{C}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fb}{\mathfrak{b}}

\newcommand{\What}{\widehat{W}}
\newcommand{\BK}{\Lambda_{\mathrm{BK}}}
\newcommand{\HdR}{H_{\mathrm{dR}}}
\newcommand{\Dcris}{D_{\mathrm{cris}}}

\newcommand{\Dist}{\operatorname{Dist}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\spr}{\operatorname{spr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Ev}{\operatorname{Ev}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\et}{\mathrm{\acute{e}t}}

\newcommand{\CM}{\mathrm{CM}}
\newcommand{\ren}{\mathrm{ren}}

\newcommand{\glob}{\mathrm{glob}}
\newcommand{\scal}{\mathrm{scal}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\LT}{\mathrm{LT}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\cont}{\mathrm{cont}}
\newcommand{\univ}{\mathrm{univ}}
\newcommand{\prim}{\mathrm{prim}}
\newcommand{\eval}{\mathrm{eval}}
\newcommand{\Lp}{L_p}
\newcommand{\Up}{U_p}

\hypersetup{
  pdftitle={Integral Theta Jets and Frobenius Contact on CM Elliptic Curves},
  pdfauthor={Ziyan Song}
}

\title[Integral Theta Jets and Frobenius Contact]{%
  Integral Theta Jets and Frobenius Contact\\
  on CM Elliptic Curves}

\author{Ziyan Song}
\date{December 2026}


\begin{document}

\pdfbookmark[1]{Abstract}{abstract}
\begin{abstract}
Let $\EE$ be an elliptic curve of good reduction over the ring of integers $\OO_K = W(k_K)$ of a finite unramified extension $K/\Qp$ at an odd prime $p \ge 3$, of formal-group height $h \in \{1, 2\}$. We establish a unified \emph{Frobenius-Contact Theorem} for the order-$m$ divided-power and ordinary theta-jet lattices of $\EE$ relative to $\HdR = H^1_{\dR}(\EE/\OO_K)$. The lattice distance $\dist(\JJ_{\theta,m}^{\dR}, \HdR)$ decomposes into a universal base-$p$ digit-sum defect minus a projective contact penalty over $k_K$. At ordinary primes \textup{(}$h = 1$\textup{)}, Serre--Tate coordinates and Katz's $\theta$-operator yield drift-free periodicity governed by the Hasse invariant; at inert CM primes \textup{(}$h = 2$\textup{)}, Frobenius-adapted Lubin--Tate coordinates and Cartier vanishing yield $p$-uniform ramp divisibility $v_p(D^n F_s(0)) \ge \lfloor np/(p^2 - 1)\rfloor$, drift-free periodicity off $(p^2 - 1) \mid n$, and an affine unipotent Frobenius drift on class~$0$. In both heights, $\dist(\JJ_{\theta,m}^{\dR}, \HdR) = \frac{2m}{p^h - 1} + O(\log m)$, whereas scalar renormalization stabilizes at distance $O(\log m)$. Globally, we deduce higher-rank Pl\"ucker and Fitting-ideal contact bounds, an adelic evaluation determinant criterion, and stability of exterior-power Frobenius depths and Harder--Narasimhan/Bost Arakelov slopes.
\end{abstract}

\maketitle

\pdfbookmark[1]{Contents}{toc}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Background and Motivation}\label{subsec:background}

A central quantitative problem in integral $p$-adic Hodge theory and the arithmetic of formal groups is to determine the exact rate at which differentiation along an invariant vector field fails to preserve integrality on local sections of an ample line bundle. Let $\OO_K = W(k_K)$ be the ring of integers of a finite unramified extension $K/\Qp$ at an odd prime $p \ge 3$, and let $\EE/\OO_K$ be an elliptic curve of good reduction of formal-group height $h \in \{1, 2\}$, equipped with local uniformizer $t = -x/y$ at the origin $O$, invariant differential $\omega = dx/(2y)$, formal logarithm $u = \log_{\EE}(t)$, and dual derivation $D = d/du$. Because the $p$-adically completed divided-power envelope $\OO_K\langle t\rangle$ coincides with $\OO_K\langle u\rangle$, the ordinary derivatives $D^n$ preserve $\OO_K[[t]]$, whereas the divided-power operators $D^{[n]} = D^n/n!$ acquire $p$-adic denominators governed by the Lubin--Tate radius $1/(p^h - 1)$~\cite{LT,Honda,Hazewinkel}.

Via multiplication by $\omega$ and the \v{C}ech--de~Rham and Berthelot--Ogus comparisons~\cite{BO}, $H^0(\EE, \OO_{\EE}(2[0]))$ identifies unimodularly with $\HdR := H^1_{\dR}(\EE/\OO_K) \cong H^1_{\cris}(\EE_{k_K}/\OO_K)$. Evaluating $D^{[n]}$ ($0 \le n \le m$) on a generic theta section defines the order-$m$ divided-power theta-jet lattice $\JJ_{\theta,m}^{\dR} \subset \HdR \otimes_{\OO_K} K$. When $\EE$ has complex multiplication (CM) by an order $\OO_c$ unramified at $p$ (or is ordinary for $h = 1$), we prove that the elementary-divisor distance $\dist(\JJ_{\theta,m}^{\dR}, \HdR)$ grows as $\frac{2m}{p^h - 1} + O(\log m)$, while the scalar-renormalized sublattice $p^{a_m}\JJ_{\theta,m}^{\dR} \subseteq \HdR$ ($a_m = \lceil m/(p^h - 1)\rceil$) remains within distance $O(\log m)$ of $\HdR$, stabilizing homothety-invariant Frobenius depths and Harder--Narasimhan/Bost Arakelov slopes~\cite{Bost,HN,Grayson,Stuhler}.

Passing to ordinary derivatives $D^n$---the normalization supplying finite-place divisibility in Chebyshev--Stepanov arguments~\cite{Alpoge,RZhang}---yields our first main structural result: a unified \emph{Frobenius-Contact Theorem} (Theorem~\ref{thm:intro-contact}; \S\S\ref{sec:ramp}--\ref{subsec:h1-contact}) decomposing $\dist(\JJ_{\theta,m}^{\dR}, \HdR)$ into a universal base-$p$ digit-sum defect minus a projective contact penalty $\epsilon_p^{(h)}(n_1, n_2)$ over $k_K$:
\begin{itemize}[leftmargin=1.8em]
    \item \emph{Ordinary primes \textup{(}$h = 1$, $q = p$, no CM required\textup{)}:} The Serre--Tate coordinate $T = \phi_{\mathrm{ST}}(t)$ transforms $D$ into Katz's operator $\theta_{\mathrm{Katz}} = (1 + T)\frac{d}{dT}$~\cite{Katz73}, whose $p$-curvature $\theta_{\mathrm{Katz}}^p = \theta_{\mathrm{Katz}}$ gives $D^p F \equiv A(\bar{E}) DF \pmod p$, drift-free periodicity modulo $p - 1$, finite determinacy from $(p - 1)/2$ even jets, and level-$\kappa$ periodicity modulo $\phi(p^\kappa)$ (\S\ref{subsec:h1-contact}).
    \item \emph{Inert CM primes \textup{(}$h = 2$, $q = p^2$\textup{)}:} Digit sums in Legendre's formula and Fuss--Catalan valuations cancel identically, forcing ramp divisibility $v_p(D^n F(0)) \ge \rho_p(n) := \lfloor np/(p^2 - 1)\rfloor$ outside $(q - 1) \mid n$, while Cartier vanishing $\CC^2(\overline{F_s\omega}) = 0$~\cite{Serre,Katz} eliminates the exceptional loss on theta components $F_s = t^2 s$, yields drift-free periodicity off class~$0$ and affine unipotent drift on class~$0$, and assembles globally into a rational integer $N_n$ with $\log N_n = \frac{1}{2}\log n! + O_{\EE}(n)$ (\S\S\ref{sec:ramp}--\ref{subsec:theta-no-drift}).
\end{itemize}
All local results are proved unconditionally relative to $\HdR$; transfer to a Tate-module Breuil--Kisin lattice $\BK$ via prismatic Dieudonn\'e theory~\cite{BMS,BS1,BS2,ALB23,ALB25,CGM} is isolated in Hypothesis~\ref{hyp:bk-comp} (\S\ref{subsec:bk-boundary}).

Globally, the paper forms a four-stage local-to-global architecture: \textup{(I)}~local Frobenius-contact geometry (\S\S\ref{sec:ramp}--\ref{subsec:h1-contact}); \textup{(II)}~higher-rank Pl\"ucker/Fitting-ideal contact and an adelic evaluation determinant criterion (\S\ref{subsec:gaussian-gap}); \textup{(III)}~the conditional archimedean Gram amplification target (Remark~\ref{rem:amplification-target}, Open Problem~\textup{(d2)}); and \textup{(IV)}~Harder--Narasimhan and Gram-to-Bost Arakelov slope stability (\S\ref{sec:frob-arakelov}).

\subsection{Main Results}\label{subsec:main-thm}

We first fix the elliptic-curve setting for Theorems~\ref{thm:intro-contact} and~\ref{thm:main}. Let $p \ge 3$ be an odd prime, let $K/\Qp$ be a finite unramified extension with ring of integers $\OO_K = W(k_K)$, uniformizer $p$, and $p$-adic valuation $v_p$ normalized by $v_p(p) = 1$, and let $\EE/\OO_K$ be a smooth proper elliptic curve of good reduction of formal-group height $h \in \{1, 2\}$ ($q := p^h$). For the CM theorems (Theorem~\ref{thm:main} and Part~(B) of Theorem~\ref{thm:intro-contact}), $\EE/\OO_K$ carries complex multiplication $\OO_c \hookrightarrow \End_{\OO_K}(\EE)$ by an order $\OO_c = \Z + c\OO_F$ of an imaginary quadratic field $F$ of discriminant $d_F$ with $p \nmid cd_F$, and $K$ contains the images of all embeddings $F_{\fp} \hookrightarrow \overline{\Q}_p$ for primes $\fp \mid p$ of $F$; then $h = 1$ ($q = p$) if $p$ splits in $F$, and $h = 2$ ($q = p^2$) if $p$ is inert in $F$. (Part~(A) of Theorem~\ref{thm:intro-contact} requires only that $\EE/\OO_K$ be ordinary, with no CM hypothesis.)

\medskip
\noindent\textbf{Fixed Weierstrass model and projective contact invariants.} Because $2 \in \OO_K^\times$, completing the square in $y$ yields a smooth Weierstrass model $\EE : y^2 = x^3 + a_2 x^2 + a_4 x + a_6$ with $\Delta_{\EE} \in \OO_K^\times$. Whenever $p \ge 5$, or $(p, h) = (3, 2)$ (where supersingularity forces $j(\EE) \equiv 0 \pmod 3$ and hence $3 \mid a_2$), translating $x \mapsto x - a_2/3$ yields a smooth short Weierstrass model $y^2 = x^3 + Ax + B$ ($a_2 = 0$, $a_4 = A$, $a_6 = B$). We fix this smooth model at the outset---short whenever $p \ge 5$ or $(p, h) = (3, 2)$, and completed-square when $(p, h) = (3, 1)$---and put $d_0 := 4$ if $p \nmid a_4$ and $d_0 := 6$ if $p \mid a_4$. Set $t := -x/y$, $\omega := dx/(2y)$, $u := \int \omega = \log_{\EE}(t)$, $D := d/du$, $D^{[n]} := D^n/n!$, and $\LL := \OO_{\EE}(2[0])$ with meromorphic frame $t^{-2}$ at $O$. Put $\bar{\theta}_0 := t^2(x + a_2)$, $\bar{\theta}_2 := t^2$, and $\widehat{\mathbf{w}}_n := (D^n\bar{\theta}_0(0), D^n\bar{\theta}_2(0)) \in \OO_K^2$, so $\widehat{\mathbf{w}}_0 = (1, 0)$, $\widehat{\mathbf{w}}_2 = (0, 2)$, and $\widehat{\mathbf{w}}_n = 0$ for odd $n$ (model dependence under $x$-translations is recorded in Remark~\ref{rem:model-dep}).

For any two full $\OO_K$-lattices $\Lambda_1, \Lambda_2$ in a rank-$r$ $K$-vector space with elementary divisors $p^{e_1}, \dots, p^{e_r}$, their lattice distance is $\dist(\Lambda_1, \Lambda_2) := \sum_{j=1}^r |e_j|$. Writing $\rho_p^{(1)}(n) := 0$ and $\rho_p^{(2)}(n) := \rho_p(n) = \lfloor np/(p^2 - 1)\rfloor$, with digit-sum defect $\kappa_p^{(h)}(n) := v_p(n!) - \rho_p^{(h)}(n)$, each normalized jet vector $\mathbf{v}_n^{(h)} := p^{-\rho_p^{(h)}(n)}\widehat{\mathbf{w}}_n$ lies in $\OO_K^2$; when $\widehat{\mathbf{w}}_n \ne 0$, we write $c_{p,n}^{(h)} := \min_i v_p(\mathbf{v}_{n,i}^{(h)}) \ge 0$ for its $p$-adic content, $s_n^{(h)} := [p^{-c_{p,n}^{(h)}}\mathbf{v}_n^{(h)}] \in \PPproj^1(\OO_K)$ for the associated projective section, and $i_p(s_m^{(h)}, s_n^{(h)})$ for the scheme-theoretic intersection multiplicity on $\PPproj^1_{\OO_K}$ (Definition~\ref{def:proj-section}; for $h = 2$ we drop the superscript $(2)$). Finally, $L_p^{(h)}(m) \le L_p^{(h),\cont}(m) \le U_p^{(h)}(m)$ denote the residue-pair, contact-free, and universal digit-sum bounds defined in Theorems~\ref{thm:p-uniform}\textup{(3)}, \ref{thm:contact-sandwich}, and~\ref{thm:h1-contact}\textup{(4)}.

Our first main result determines the modulo-$p$ reduction, projective intersection penalty, finite determinacy over $k_K$, and contact sandwich of theta-jet lattices symmetrically in heights $h = 1$ and $h = 2$.

\begin{theorem}[Unified Frobenius-Contact Theorem for Theta Jets, $h \in \{1, 2\}$]\label{thm:intro-contact}
Under the hypotheses and fixed smooth Weierstrass model above, let $\HdR := H^1_{\dR}(\EE/\OO_K) \cong H^1_{\cris}(\EE_{k_K}/\OO_K)$, and for $\alpha, \beta \in \OO_K^\times$ let $\JJ_{\theta,m}^{\dR}$ be the order-$m$ divided-power theta-jet lattice of $s = \alpha s_0 + \beta s_1 \in H^0(\EE, \LL)$ \textup{(}Definition~\ref{def:theta-jet}\textup{)}.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.4em]
    \item \textup{(Ordinary primes, $h = 1$, $q = p \ge 3$; Lemma~\ref{lem:serre-tate-katz} and Theorem~\ref{thm:h1-contact}.)} Let $\EE/\OO_K$ be \emph{any} ordinary elliptic curve of good reduction, let $A(\bar{E}) := [t^{p-1}](\bar{\omega}) \in k_K^\times$ be its Hasse invariant \textup{(}equaling the leading coefficient $\bar{c}$ of $[p]_{\bar{E}}(t) = \bar{c}\,t^p + O(t^{p+1})$, and $a_p \bmod p$ if $\EE$ descends to $\Zp$\textup{)}, and set $\overline{\mathbf{v}}_n^{(1)} := \widehat{\mathbf{w}}_n \bmod p \in k_K^2$ and $\epsilon_p^{(1)}(m, n) := v_p\det(\widehat{\mathbf{w}}_m, \widehat{\mathbf{w}}_n)$. Then:
    \begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.0em]
        \item \emph{$p$-curvature and drift-free periodicity:} Via the Serre--Tate multiplicative coordinate $T = \phi_{\mathrm{ST}}(t)$ and Katz's $\theta$-operator $\theta_{\mathrm{Katz}} = (1 + T)\frac{d}{dT}$, one has $D^p F \equiv A(\bar{E})\, DF \pmod{p\OO_K[[t]]}$ for every $F \in \OO_K[[t]]$, and for every $n \ge 1$ with $n \equiv k \pmod{p - 1}$ \textup{(}$1 \le k \le p - 1$, including $k = p - 1$\textup{)},
        \[
        \overline{\mathbf{v}}_n^{(1)} = A(\bar{E})^{(n-k)/(p-1)}\,\overline{\mathbf{v}}_k^{(1)} \qquad \text{in } k_K^2,
        \]
        with no affine Frobenius drift on any residue class.
        \item \emph{Projective contact and exact distance:} For $m \ge 2$, $\dist(\JJ_{\theta,m}^{\dR}, \HdR) = \max_{0 \le n_1 < n_2 \le m}(v_p(n_1!) + v_p(n_2!) - \epsilon_p^{(1)}(n_1, n_2))$, where $\epsilon_p^{(1)}(n_1, n_2) = c_{p,n_1}^{(1)} + c_{p,n_2}^{(1)} + i_p(s_{n_1}^{(1)}, s_{n_2}^{(1)})$. For even $m, n \ge 2$ with residues $a, b \in \{2, 4, \dots, p - 1\}$, $\epsilon_p^{(1)}(m, n) = 0$ iff $\det(\overline{\mathbf{v}}_a^{(1)}, \overline{\mathbf{v}}_b^{(1)}) \ne 0$, and $\epsilon_p^{(1)}(m, n) \ge 1$ if $a = b$.
        \item \emph{Finite determinacy, coincidence dichotomy, and level-$\kappa$ periodicity:} The vanishing locus of $\epsilon_p^{(1)}$ on $m, n \ge 1$ is periodic mod $p - 1$ and determined by $\widehat{\mathbf{w}}_2, \dots, \widehat{\mathbf{w}}_{p-1}$. Its restriction to $m, n \ge 2$ is nonempty except when $(p, h) = (3, 1)$ \textup{(}or $(p, h) = (5, 1)$ with $5 \mid a_4$ on a non-short model $5 \nmid a_2$; on our short model $a_2 = 0$, $A(\bar{E}) = 2\bar{A} \in k_K^\times$ automatically forces $5 \nmid A$\textup{)}, where all even jets $n \ge 2$ collapse to $[0 : 1] \in \PPproj^1(k_K)$. For every $\kappa \ge 1$, $\min(\epsilon_p^{(1)}(m, n), \kappa)$ is periodic mod $\phi(p^\kappa)$ on $m, n \ge \kappa$ \textup{(}recovering Theorem~\ref{thm:h1-nondeg}\textup{)}.
        \item \emph{Height-$1$ contact sandwich:} Whenever $d_0 \not\equiv 2 \pmod{p - 1}$ \textup{(}all $p \ge 5$ on short models\textup{)}, $L_p^{(1)}(m) \le L_p^{(1),\cont}(m) \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le U_p^{(1)}(m) \le \frac{2m}{p - 1}$ for all $m \ge p - 1$.
    \end{enumerate}

    \item \textup{(Inert CM primes, $h = 2$, $q = p^2$; Theorems~\ref{thm:ramp-div}, \ref{thm:cartier-vanishing}, \ref{thm:theta-contact}, \ref{thm:contact-profile}, and~\ref{thm:contact-sandwich}.)} Let $p \ge 3$ be inert in $F$, put $\rho_p(n) := \lfloor np/(p^2 - 1)\rfloor$, $\kappa_p(n) := v_p(n!) - \rho_p(n)$, $\mathbf{v}_n := p^{-\rho_p(n)}\widehat{\mathbf{w}}_n$, $\overline{\mathbf{v}}_n := \mathbf{v}_n \bmod p \in k_K^2$, and $\epsilon_p(m, n) := v_p\det(\mathbf{v}_m, \mathbf{v}_n)$, and let $\bar{c} \in k_K^\times$ be the leading coefficient of $[-p]_{\bar{E}}(t) = \bar{c}\,t^q + O(t^{q+1})$ \textup{(}$\bar{c} = 1$ if $\EE$ descends to $\Zp$ with $a_p = 0$\textup{)}. Then:
    \begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.0em]
        \item \emph{Ramp integrality and periodicity off class~$0$:} Every $\mathbf{v}_n$ lies in $\OO_K^2$ for all $n \ge 0$ \textup{(}including $(q - 1) \mid n$, via Cartier vanishing\textup{)}. If $(q - 1) \nmid n$ and $n \equiv k \pmod{q - 1}$ \textup{(}$1 \le k \le q - 2$\textup{)}, then
        \[
        \overline{\mathbf{v}}_n = \bar{c}^{(n-k)/(q-1)}\,\overline{\mathbf{v}}_k \qquad \text{in } k_K^2.
        \]
        \item \emph{Affine Frobenius drift on class~$0$:} If $n = r(q - 1)$ with $r \ge 1$, then
        \[
        \overline{\mathbf{v}}_n = \bar{c}^r\Bigl((2 - r)\bar{c}^{-1}\overline{\mathbf{v}}_{q-1} + (r - 1)\bar{c}^{-2}\overline{\mathbf{v}}_{2(q-1)}\Bigr) \qquad \text{in } k_K^2.
        \]
        \item \emph{Projective contact and exact distance:} For $m \ge d_0$, $\dist(\JJ_{\theta,m}^{\dR}, \HdR) = \max_{0 \le n_1 < n_2 \le m}(\kappa_p(n_1) + \kappa_p(n_2) - \epsilon_p(n_1, n_2))$ with $\epsilon_p(n_1, n_2) = c_{p,n_1} + c_{p,n_2} + i_p(s_{n_1}, s_{n_2})$. For even $m, n$ with $(q - 1) \nmid m, n$ and residues $a, b \in \{2, 4, \dots, q - 3\}$, $\epsilon_p(m, n) = 0$ iff $\det(\overline{\mathbf{v}}_a, \overline{\mathbf{v}}_b) \ne 0$, and $\epsilon_p(m, n) \ge 1$ if $a = b$.
        \item \emph{Finite determinacy and height-$2$ contact sandwich:} The full vanishing locus of $\epsilon_p$ is determined by $\widehat{\mathbf{w}}_2, \widehat{\mathbf{w}}_4, \dots, \widehat{\mathbf{w}}_{2(q-1)}$ together with $\bar{c} \in k_K^\times$ \textup{(}with $\bar{c} = 2^{-1}(\overline{\mathbf{v}}_{q+1})_2$ already encoded in $\widehat{\mathbf{w}}_{q+1}$; Remark~\ref{rem:c-recovery}\textup{)}, and for all $m \ge 2(q - 1)$,
        \[
        \Lp(m) \le \Lp^{\cont}(m) \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \Up(m).
        \]
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}[Theta-Jet Slope Theorem for CM Elliptic Curves]\label{thm:main}
Under the CM hypotheses and fixed Weierstrass model above, let $\{e_0, e_2\}$ be the integral CM eigenbasis of $\HdR := H^1_{\dR}(\EE/\OO_K) \cong H^1_{\cris}(\EE_{k_K}/\OO_K)$ \textup{(}carrying crystalline Frobenius $\varphi$\textup{)}, let $\{s_0 = x + \lambda, s_1 = 1\}$ be its unimodular pullback to $H^0(\EE, \LL)$ \textup{(}Proposition~\ref{prop:eigenbasis}\textup{)}, and for $s = \alpha s_0 + \beta s_1$ \textup{(}$\alpha, \beta \in K^\times$\textup{)} set $a_m := \lceil m/(p^h - 1)\rceil$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
    \item \textup{(Unimodular period map.)} Multiplication by $\omega$, the \v{C}ech--de~Rham map, and Berthelot--Ogus identify $H^0(\EE, \LL) \xrightarrow{\sim} \HdR \xrightarrow{\sim} H^1_{\cris}(\EE_{k_K}/\OO_K)$ via an $m$-independent unimodular $\OO_K$-isomorphism.
    \item \textup{(Exact upper bound.)} If $\alpha, \beta \in \OO_K^\times$, then $\HdR \subseteq \JJ_{\theta,m}^{\dR}$ \textup{(}$m \ge 2$\textup{)}, $p^{a_m}\JJ_{\theta,m}^{\dR} \subseteq \HdR$, and $\dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \lfloor\frac{\max(0, m - 4)}{p^h - 1}\rfloor + \lfloor\frac{\max(0, m - 2)}{p^h - 1}\rfloor \le \frac{2m}{p^h - 1}$.
    \item \textup{(Slope formula and renormalization.)} For any $\alpha, \beta \in K^\times$, $\dist(\JJ_{\theta,m}^{\dR}, \HdR) = \frac{2m}{p^h - 1} + O(\log m)$ and $\dist(p^{a_m}\JJ_{\theta,m}^{\dR}, \HdR) = O(\log m)$. Whenever $\alpha, \beta \in \OO_K^\times$ and $d_0 \not\equiv 2 \pmod{q - 1}$ \textup{(}all $h = 2$ curves for $p \ge 3$, and all $h = 1$ curves on short models for $p \ge 5$\textup{)}, $\frac{2m}{p^h - 1} - 2\lfloor \log_p m \rfloor - 6 \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \frac{2m}{p^h - 1}$ for all $m \ge 2$.
    \item \textup{(Frobenius depth stability.)} $|\mu_j(\varphi, \JJ_{\theta,m}^{\dR}) - \mu_j(\varphi, \HdR)| \le \dist(p^{a_m}\JJ_{\theta,m}^{\dR}, \HdR) = O(\log m)$ for $j \in \{1, 2\}$, with $\mu_2(\varphi, \JJ_{\theta,m}^{\dR}) = \mu_2(\varphi, \HdR) = 1$.
    \item \textup{(Breuil--Kisin transfer.)} Under Hypothesis~\ref{hyp:bk-comp}, \textup{(1)--(4)} and Theorem~\ref{thm:intro-contact} transfer verbatim to $\BK$ \textup{(}and up to $|a_0| + |a_2|$ under a fixed diagonal shift $\diag(p^{a_0}, p^{a_2})$; Proposition~\ref{prop:bk-transfer}\textup{)}.
\end{enumerate}
\end{theorem}

\begin{remark}[Scope and structural boundaries]\label{rem:scope}
\textup{(1)}~\emph{Odd unramified primes ($p \ge 3$, $p \nmid cd_F$):} $2 \in \OO_K^\times$ is used in Weierstrass completion, Cartier residue parity, and PD-structures on $(p)$ for Berthelot--Ogus and Grothendieck--Messing lifting; unramifiedness makes CM idempotents $p$-integral and yields Lubin--Tate formal models. Ramified primes and $p = 2$ remain open. \textup{(2)}~\emph{Intrinsic de~Rham vs.\ Breuil--Kisin lattices:} All local results hold unconditionally relative to $\HdR$; transfer to $\BK$ is isolated in Hypothesis~\ref{hyp:bk-comp}. \textup{(3)}~\emph{Conditional interfaces and higher dimension:} Constructing growing families with super-linear archimedean Gram saving (Open Problems~\textup{(d2)--(d3)}) remains open. Extensions of the theta-jet slope and contact theory to higher-dimensional CM abelian schemes, where $h^0(\AAb, \OO_{\AAb}(2\Theta)) = 2^g$ no longer matches $\rk H^1_{\dR}(\AAb/\OO_K) = 2g$ for $g \ge 3$~\cite{Mum70,Mu83}, will be treated separately.
\end{remark}

\subsection{Organization of the Paper}\label{subsec:organization}

Section~\ref{sec:lt-fc} establishes the Lubin--Tate Fuss--Catalan congruence and multinomial non-cancellation criterion. Section~\ref{sec:general-ec} proves Theorem~\ref{thm:main} and isolates the Breuil--Kisin comparison boundary. Section~\ref{sec:ramp} develops ordinary-derivative ramp divisibility, Cartier vanishing, and global Gaussian bookkeeping. Section~\ref{sec:contact} proves Theorem~\ref{thm:intro-contact} symmetrically for $h = 2$ and $h = 1$, and establishes higher-rank Fitting-ideal contact and the adelic evaluation determinant criterion. Section~\ref{sec:proto} treats $E : y^2 = x^3 - x$. Section~\ref{sec:frob-arakelov} proves Frobenius depth bounds, the Harder--Narasimhan slope sandwich, and the Gram-to-Bost slope interface. Finally, Section~\ref{sec:global-open} records global prime-sum asymptotics and open problems.

\section{Lubin--Tate Theory and Exact Fuss--Catalan Valuations}\label{sec:lt-fc}

In this section we establish the $p$-adic valuation engine that drives the theorems of this paper. Throughout, $p$ is an odd prime, $h \ge 1$ is an integer, $q := p^h$, and $s_p(N)$ denotes the sum of the base-$p$ digits of an integer $N \ge 0$. We reserve $m$ exclusively for the jet depth and use $r, j, k$ for power-series indices.

We recall five elementary properties of $s_p$ for integers $A, B \ge 0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
    \item \emph{Shift invariance:} $s_p(p^r A) = s_p(A)$ for all $r \ge 0$.
    \item \emph{Subadditivity and submultiplicativity:} $s_p(A + B) \le s_p(A) + s_p(B)$ and $s_p(AB) \le s_p(A) s_p(B)$.
    \item \emph{Decrement identity:} For every $n \ge 1$, $s_p(n - 1) - v_p(n)(p - 1) = s_p(n) - 1$ \textup{(}writing $n = p^v m$ with $p \nmid m$, passing to $n - 1$ replaces the $v$ trailing base-$p$ zeros by $p - 1$ and decrements the $p^v$-digit by~$1$\textup{)}.
    \item \emph{Legendre--Kummer formula:} For $a_0 + a_1 + \cdots = N$,
    \[
    v_p(N!) = \frac{N - s_p(N)}{p - 1}, \qquad
    v_p\!\left(\frac{N!}{\prod_i a_i!}\right) = \frac{\sum_i s_p(a_i) - s_p(N)}{p - 1}.
    \]
    \item \emph{Logarithmic bound:} For every $N \ge 1$, $1 \le s_p(N) \le (p - 1)(\lfloor \log_p N \rfloor + 1)$.
\end{enumerate}

\subsection{Explicit Lubin--Tate Exponential and Rescaling}\label{subsec:lt-exp}

Fix a uniformizer $\varpi \in p\Zp^\times$ and consider the Lubin--Tate polynomial $f(X) := \varpi X + X^q$ (which satisfies $f(X) \equiv \varpi X \pmod{\deg 2}$ and $f(X) \equiv X^q \pmod{\varpi}$, the Frobenius-series hypotheses of~\cite[Lemma~1, Thm.~1]{LT}). Comparing coefficients of $u^n$ ($n \ge 2$) in $e_f(\varpi u) - \varpi e_f(u) = e_f(u)^q$ yields $(\varpi^n - \varpi) e_n = \sum_{n_1+\cdots+n_q=n} e_{n_1}\cdots e_{n_q}$. Since $\varpi^n - \varpi \ne 0$ for all $n \ge 2$, there is a unique formal power series $e_f(u) \in u + u^2\Qp[[u]]$ satisfying $e_f(\varpi u) = f(e_f(u))$, and induction shows it is lacunary:
\[
e_f(u) = \sum_{r=0}^{\infty} \delta_r u^{1+r(q-1)}, \qquad \delta_0 = 1.
\]
Fix an algebraic closure $\overline{\Q}_p$ of $\Qp$, equipped with the unique extension of $v_p$ normalized by $v_p(p) = 1$, and choose a root $\pi_1 \in \overline{\Q}_p$ of $\pi_1^{q-1} = -\varpi$. Thus $\pi_1$ lies in the totally tamely ramified extension $\Qp(\pi_1)/\Qp$ of ramification index $q - 1$ and satisfies $v_p(\pi_1) = 1/(q - 1)$ (in particular, $\pi_1 \notin \Qp$ and $\pi_1$ does not lie in any unramified extension of $\Qp$). Set $T := \varpi^{q-1} \in \Zp$ (so $v_p(T) = q - 1$). Define the rescaled coefficients and power series
\[
\tilde{\delta}_r := (-\varpi)^r \delta_r \quad (r \ge 0), \qquad
\tilde{e}_f(v) := \frac{1}{\pi_1} e_f(\pi_1 v) = \sum_{r=0}^{\infty} \tilde{\delta}_r v^{1+r(q-1)} \in \Qp[[v]].
\]
Although the substitution $u = \pi_1 v$ takes place over the ramified extension $\Qp(\pi_1)$, the lacunarity of $e_f$ ensures that $\pi_1^{r(q-1)} = (-\varpi)^r \in \Zp$, so $\tilde{e}_f(v)$ has coefficients in $\Qp$. Equating coefficients of $u^{1+r(q-1)}$ ($r \ge 1$) in $e_f(\varpi u) - \varpi e_f(u) = e_f(u)^q$ and multiplying by $(-\varpi)^{r-1}$ yields $\tilde{\delta}_0 = 1$ and
\begin{equation}\label{eq:lt-rec}
(1 - T^r)\tilde{\delta}_r = \sum_{\substack{r_1+\cdots+r_q = r-1 \\ r_j \ge 0}} \tilde{\delta}_{r_1}\cdots\tilde{\delta}_{r_q} \qquad (r \ge 1).
\end{equation}
Because $1 - T^r \in \Zp^\times$, induction gives $\tilde{\delta}_r \in \Zp$ and hence $v_p(\delta_r) \ge -r$ for all $r \ge 0$.

\subsection{Exact Fuss--Catalan Congruence for \texorpdfstring{$e_f(u)$}{ef(u)}}\label{subsec:fc-cong}

Let $Y_0(w) = \sum_{j=0}^{\infty} \beta_j w^{1+j(q-1)} \in w + w^q \Z[[w^{q-1}]]$ be the unique formal power series solution to $Y_0(w) - Y_0(w)^q = w$.

\begin{lemma}[Lagrange--B\"urmann formulas and exact valuations for $Y_0$]\label{lem:Y0}
Let $q = p^h$ for an odd prime $p$ and integer $h \ge 1$.
\begin{enumerate}
    \item For any $M \ge 1$ and $n = M + k(q - 1)$ \textup{(}$k \ge 0$\textup{)},
    \[
    [w^n] Y_0(w)^M = \frac{M}{n} \binom{n + k - 1}{k}.
    \]
    \item For every integer $d$ with $1 \le d < q$ and $n = d + r(q - 1)$ \textup{(}$r \ge 0$\textup{)}, the coefficient $\alpha_r^{(d)} := [w^n] Y_0(w)^d = \frac{d}{n}\binom{rq+d-1}{r}$ has exact $p$-adic valuation
    \[
    v_p\bigl(\alpha_r^{(d)}\bigr) = \frac{s_p(n) - s_p(d)}{p - 1}.
    \]
    In particular, for $d = 1$, $\beta_r = \frac{1}{1+r(q-1)}\binom{rq}{r}$ satisfies $v_p(\beta_r) = \frac{s_p(1+r(q-1)) - 1}{p - 1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $\phi(Y) := Y(1 - Y^{q-1}) \in Y + Y^q\Z[[Y]]$, so $w = \phi(Y_0(w))$. Working in $\Q((Y))$ with formal residue $\Res_Y := \Res_{Y=0}$ and integrating by parts (using $\Res_Y(d(Y^M \phi(Y)^{-n})) = 0$),
\begin{align*}
[w^n] Y_0(w)^M &= \Res_Y\!\left(Y^M \phi(Y)^{-n-1}\phi'(Y)\,dY\right) = -\frac{1}{n}\Res_Y\!\left(Y^M\,d\bigl(\phi(Y)^{-n}\bigr)\right) \\
&= \frac{M}{n}\Res_Y\!\left(Y^{M-1}\phi(Y)^{-n}\,dY\right) = \frac{M}{n}[Y^{n-M}](1 - Y^{q-1})^{-n} = \frac{M}{n}\binom{n + k - 1}{k}.
\end{align*}

(2) Taking $M = d$ and $k = r$ gives $n + r - 1 = rq + d - 1$. Since $0 \le d - 1 < q = p^h$, there is no base-$p$ carry between $rq = rp^h$ and $d - 1$, so $s_p(rq + d - 1) = s_p(r) + s_p(d - 1)$. By Legendre--Kummer,
\[
v_p\!\left(\binom{rq + d - 1}{r}\right) = \frac{s_p(r) + s_p(n - 1) - (s_p(r) + s_p(d - 1))}{p - 1} = \frac{s_p(n - 1) - s_p(d - 1)}{p - 1}.
\]
Applying the decrement identity $s_p(N - 1) - v_p(N)(p - 1) = s_p(N) - 1$ to both $N = n$ and $N = d$ (noting $s_p(0) = 0$ when $d = 1$) gives $v_p(\alpha_r^{(d)}) = (s_p(n) - s_p(d))/(p - 1)$.
\end{proof}

\begin{theorem}[Strong Fuss--Catalan congruence for $e_f(u)$]\label{thm:fc-cong}
For every odd prime $p$, every integer $h \ge 1$ \textup{(}$q = p^h$\textup{)}, every $\varpi \in p\Zp^\times$, and every integer $r \ge 0$, setting $n_r := 1 + r(q - 1)$, the rescaled coefficient $\tilde{\delta}_r = (-\varpi)^r \delta_r$ satisfies
\[
\tilde{\delta}_r \equiv \beta_r \pmod{p^{v_p(\beta_r) + (q - 1)}}, \qquad \text{and hence} \qquad v_p(\tilde{\delta}_r) = v_p(\beta_r) = \frac{s_p(n_r) - 1}{p - 1}.
\]
Equivalently, $v_p(\delta_r) = -r + \frac{s_p(1+r(q-1)) - 1}{p - 1}$ for all $r \ge 0$.
\end{theorem}

\begin{proof}
Define $W(v) := v + \sum_{k=1}^{\infty} T^k \tilde{\delta}_k v^{1+k(q-1)} \in v + v^q \Zp[[v^{q-1}]]$. By~\eqref{eq:lt-rec}, $\tilde{e}_f(v) - \tilde{e}_f(v)^q = W(v)$, so by uniqueness of the formal solution to $Y - Y^q = W$ in $v\Zp[[v]]$,
\[
\tilde{e}_f(v) = Y_0(W(v)) = \sum_{j=0}^{\infty} \beta_j W(v)^{1+j(q-1)}.
\]
We proceed by strong induction on $r \ge 0$. The case $r = 0$ is immediate ($\tilde{\delta}_0 = \beta_0 = 1$). Assume $r \ge 1$ and the result holds for all $0 \le k < r$. Extracting $[v^{n_r}]$ from $\tilde{e}_f(v) = \sum_{j=0}^r \beta_j W(v)^{1+j(q-1)}$, the $j = 0$ term is $T^r \tilde{\delta}_r$, the $j = r$ term is $\beta_r$, and for $1 \le j \le r - 1$ expanding $W(v)^N$ ($N := 1 + j(q - 1)$) by the multinomial theorem gives
\[
(1 - T^r)\tilde{\delta}_r = \beta_r + \sum_{j=1}^{r-1} \sum_{\substack{a_0 + \sum_{k \ge 1} a_k = N \\ \sum_{k \ge 1} k a_k = r - j}} \TT(j; a_0, a_1, \dots), \qquad
\TT := \beta_j \binom{N}{a_0, a_1, \dots} T^{r-j} \prod_{k \ge 1} \tilde{\delta}_k^{a_k}.
\]
In every summand, $1 \le r - j \le r - 1$, so every $k \ge 1$ with $a_k > 0$ satisfies $1 \le k < r$. Applying Lemma~\ref{lem:Y0}(2), Legendre--Kummer (with $s_p(N)$ cancelling identically), $v_p(T^{r-j}) = \sum_{k \ge 1} k a_k (q - 1)$, and the inductive hypothesis on $\tilde{\delta}_k$ yields
\[
v_p(\TT) = \frac{s_p(a_0) + \sum_{k \ge 1} a_k s_p(n_k) - 1}{p - 1} + \sum_{k \ge 1} \left(k a_k(q - 1) - \frac{a_k - s_p(a_k)}{p - 1}\right).
\]
Since $n_r = a_0 + \sum_{k \ge 1} a_k n_k$, subadditivity of $s_p$ makes the first fraction at least $(s_p(n_r) - 1)/(p - 1) = v_p(\beta_r)$. For each $k \ge 1$ with $a_k \ge 1$, using $s_p(a_k) \ge 1$, $k \ge 1$, and $q - 1 \ge p - 1 \ge 2 > \frac{1}{p - 1}$,
\[
k a_k(q - 1) - \frac{a_k - s_p(a_k)}{p - 1} \ge (q - 1) + (a_k - 1)\!\left(q - 1 - \frac{1}{p - 1}\right) \ge q - 1.
\]
As $\sum_{k \ge 1} k a_k = r - j \ge 1$, at least one $a_k \ge 1$, so $v_p(\TT) \ge v_p(\beta_r) + (q - 1)$. Thus $(1 - T^r)\tilde{\delta}_r \equiv \beta_r \pmod{p^{v_p(\beta_r)+(q-1)}}$; multiplying by $(1 - T^r)^{-1} \equiv 1 \pmod{p^{q-1}}$ completes the induction.
\end{proof}

\subsection{Generalized Multinomial Non-Cancellation Bound}\label{subsec:multinomial}

\begin{lemma}[Unified multinomial digit-sum bound]\label{lem:multinomial}
Let $p \ge 3$ be an odd prime, $h \in \{1, 2\}$, $q = p^h$, $d \in \{1, 2, 3, 4, 6\}$ with $d < q$, $s \ge 0$, $M := d + s(q - 1)$, and $n := d + r(q - 1)$ with $r \ge s$. Define
\[
\Delta_{h,d}(s) := s - \frac{s_p(d + s(q - 1)) - s_p(d)}{p - 1}.
\]
\begin{enumerate}
    \item \textup{(Termwise valuation lower bound.)} For every multiplicity function $\{c_k\}_{k \ge 0}$ with $\sum_k c_k = M$ and $\sum_k c_k n_k = n$ \textup{(}$n_k := 1 + k(q - 1)$\textup{)},
    \[
    v_p\!\left(\pi_1^{M-d}\frac{M!}{\prod_k c_k!}\prod_k \tilde{\delta}_k^{c_k}\right) \ge \frac{s_p(n) - s_p(d)}{p - 1} + \Delta_{h,d}(s).
    \]
    Consequently,
    \begin{align*}
    v_p\!\left(\pi_1^{M-d} [v^n]\tilde{e}_f(v)^M\right) &\ge \frac{s_p(n) - s_p(d)}{p - 1} + \Delta_{h,d}(s), \\
    v_p\!\left(\pi_1^{M-d} [v^n]\bigl(\tilde{e}_f(v)^M - Y_0(v)^M\bigr)\right) &\ge \frac{s_p(n) - s_p(d)}{p - 1} + \Delta_{h,d}(s) + (q - 1).
    \end{align*}
    \textup{(}This part uses only $1 \le d < q$ and holds verbatim for every residue $1 \le d \le q - 1$.\textup{)}

    \item \textup{(Strict positivity of the excess $\Delta_{h,d}(s)$.)} $\Delta_{h,d}(0) = 0$, and for all $s \ge 1$, $\Delta_{h,d}(s)$ is an integer satisfying $\Delta_{h,d}(s) \ge 1$, with precisely three exceptions for $d \in \{1, 2, 3, 4, 6\}$:
    \begin{itemize}[leftmargin=1.8em]
        \item $(h, d, s) = (2, 1, 2)$ \textup{(}for every odd prime $p \ge 3$, where $M = 2p^2 - 1$ and $\Delta_{2,1}(2) = 0$\textup{)};
        \item $(p, h, d, s) = (3, 2, 3, 1)$ \textup{(}where $q = 9$, $M = 11$, $s_3(11) = 3$, $s_3(3) = 1$, and $\Delta_{2,3}(1) = 0$\textup{)}; and
        \item $(p, h, d, s) = (3, 2, 6, 1)$ \textup{(}where $q = 9$, $M = 14$, $s_3(14) = 4$, $s_3(6) = 2$, and $\Delta_{2,6}(1) = 0$\textup{)}.
    \end{itemize}
    In particular, for $d \in \{2, 4\}$ \textup{(}any odd $p \ge 3$ with $d < q$\textup{)} and for $d \in \{3, 6\}$ whenever $p \ge 5$ \textup{(}and $d < q$\textup{)}, $\Delta_{h,d}(s) \ge 1$ holds for all $s \ge 1$ with no exceptions.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $v_p(\pi_1^{M-d}) = s$, Legendre--Kummer and Theorem~\ref{thm:fc-cong} give
\[
v_p\!\left(\pi_1^{M-d}\frac{M!}{\prod_k c_k!}\prod_k \tilde{\delta}_k^{c_k}\right) - \frac{s_p(n) - s_p(d)}{p - 1}
= \Delta_{h,d}(s) + \frac{\sum_k s_p(c_k) + \sum_k c_k s_p(n_k) - \sum_k c_k - s_p(n)}{p - 1}.
\]
By subadditivity and submultiplicativity applied to $n = \sum_k c_k n_k$, $s_p(n) \le \sum_k s_p(c_k) s_p(n_k)$, so the second numerator is at least $\sum_k (c_k - s_p(c_k))(s_p(n_k) - 1) \ge 0$. Summing over $\{c_k\}$ proves the first consequence; writing $\tilde{\delta}_k = \beta_k + \varepsilon_k$ with $v_p(\varepsilon_k) \ge v_p(\beta_k) + (q - 1)$ (Theorem~\ref{thm:fc-cong}) proves the second. Nothing in this argument uses $d \in \{1, 2, 3, 4, 6\}$ beyond $1 \le d < q$.

(2) Clearly $\Delta_{h,d}(0) = 0$ and $k := (s_p(M) - s_p(d))/(p - 1) \in \Z$ since $M \equiv d \pmod{p - 1}$. If $M$ has $L$ base-$p$ digits ($p^{L-1} \le M$), then $s_p(M) \le L(p - 1)$ and $s_p(d) \ge 1$ force $k \le L - 1$.
\begin{itemize}[leftmargin=1.8em]
    \item \emph{Large shifts $s > d$:} Here $M = sq + (d - s) < sp^h$ forces $p^{L-1-h} < s$. If $k \ge s$, then $p^{s-h} \le p^{k-h} \le p^{L-1-h} < s$. Since $p \ge 3$ and $h \in \{1, 2\}$, the inequality $p^{s-h} < s$ fails whenever $s \ge 4$ (as $3^{4-2} = 9 > 4$), and for $s = 3$ when $h = 1$, $p \ge 5$ (as $5^2 > 3$); in the single remaining case $(p, h, d, s) = (3, 1, 1, 3)$, $M = 7$ gives $s_3(7) = 3$ and $k = 1 < 3$. Thus $k < s$, i.e.\ $\Delta_{h,d}(s) \ge 1$, whenever $s \ge 4$ for $d \in \{1, 2, 3\}$, $s \ge 5$ for $d = 4$, and $s \ge 7$ for $d = 6$ (as well as $s = 3$, $h = 1$ for $d \in \{1, 2\}$).
    \item \emph{Remaining small shifts:} When $1 \le s \le d < p$, $M = sq + (d - s)$ has base-$p$ digits $s$ (at $p^h$) and $d - s$, so $s_p(M) = d = s_p(d)$ and $k = 0 < s$. The remaining finite cases ($p \le d$, or $s = 3$ for $h = 2, d \in \{1, 2\}$) are checked directly: for $(h, d) = (2, 1)$, $s = 1, 2, 3$ give $M = p^2, 2p^2 - 1, 3p^2 - 2$ with $k = 0, 2, 2$ (yielding $\Delta_{2,1}(2) = 0$); for $(h, d) = (2, 2)$, $s = 1, 2, 3$ give $k = 0, 0, 2 < s$; at $(p, h) = (3, 2)$, $d = 3$ ($s = 1, 2, 3$) gives $M = 11, 19, 27$ with $k = 1, 1, 0$ ($\Delta_{2,3}(1) = 0$), $d = 4$ ($1 \le s \le 4$) gives $k = 0, 1, 0, 0 < s$, and $d = 6$ ($1 \le s \le 6$) gives $M = 14, 22, 30, 38, 46, 54$ with $k = 1, 1, 0, 1, 1, 0$ ($\Delta_{2,6}(1) = 0$); at $(p, h, d) = (5, 2, 6)$ ($1 \le s \le 6$), $k = 0, 1, 1, 1, 0, 0 < s$.
\end{itemize}
This exhausts all cases and proves~(2).
\end{proof}

\begin{corollary}[Three-tier separation: lower bound, exact attainment, and non-cancellation]\label{cor:noncancel-1d}
Let $p \ge 3$ be an odd prime, $h \in \{1, 2\}$, $q = p^h$, $1 \le d < q$, $\varpi \in p\Zp^\times$, $\pi_1^{q-1} = -\varpi$, and $\eta \in \What^\times$. Let $G(X) = \sum_{M=1}^{\infty} \rho_M X^M \in X\What[[X]]$ satisfy $\rho_M = 0$ for every $1 \le M < d$ with $M \equiv d \pmod{q - 1}$ \textup{(}in particular, if $G(X) \in X^d\What[[X]]$\textup{)}. For any integer $r \ge 0$, set $n := d + r(q - 1)$ and $a_n := [u^n]\, G(e_f(\eta u))$. Then:
\[
\eta^{-n}(-\varpi)^r a_n = \rho_d\,[v^n]\tilde{e}_f(v)^d + \sum_{s=1}^{r} \rho_{d+s(q-1)}\,\pi_1^{s(q-1)}[v^n]\tilde{e}_f(v)^{d+s(q-1)},
\]
and the following three logically distinct properties hold:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
    \item \textup{(Valuation lower bound.)} For every $s \ge 0$, the $s$-th summand has valuation at least $\frac{s_p(n) - s_p(d)}{p - 1} + \Delta_{h,d}(s) + v_p(\rho_{d+s(q-1)})$. In particular, whenever $\Delta_{h,d}(s) \ge 0$ for all $0 \le s \le r$ \textup{(}e.g.\ for all $d \in \{1, 2, 3, 4, 6\}$ with $d < q$\textup{)}, one has $v_p(a_n) \ge -r + \frac{s_p(n) - s_p(d)}{p - 1}$.
    \item \textup{(Exact attainment on the $s = 0$ term.)} Whenever $\rho_d \in \What^\times$, the $s = 0$ summand satisfies
    \[
    \rho_d\,[v^n]\tilde{e}_f(v)^d \equiv \rho_d\,\alpha_r^{(d)} \pmod{p^{v_p(\alpha_r^{(d)}) + (q - 1)}},
    \]
    and hence attains the exact valuation $v_p(\rho_d[v^n]\tilde{e}_f(v)^d) = \frac{s_p(n) - s_p(d)}{p - 1}$.
    \item \textup{(Unique-minimum non-cancellation.)} If $\rho_d \in \What^\times$ \emph{and} every competing index $1 \le s \le r$ obeys the strict-excess condition $v_p\bigl(\rho_{d+s(q-1)}\pi_1^{s(q-1)}[v^n]\tilde{e}_f(v)^{d+s(q-1)}\bigr) \ge \frac{s_p(n) - s_p(d)}{p - 1} + 1$ \textup{(}automatically guaranteed whenever $\Delta_{h,d}(s) + v_p(\rho_{d+s(q-1)}) \ge 1$ for all $1 \le s \le r$, and in particular unconditionally for $d \in \{2, 4\}$ at any odd $p \ge 3$ with $d < q$ and for $d \in \{3, 6\}$ at any $p \ge 5$ with $d < q$\textup{)}, then the $s = 0$ summand is the unique minimum-valuation term and
    \[
    v_p(a_n) = -r + \frac{s_p(n) - s_p(d)}{p - 1}.
    \]
\end{enumerate}
\end{corollary}

\begin{proof}
Substituting $u = \eta^{-1}\pi_1 v$ into $G(e_f(\eta u)) = \sum_{M \ge 1}\rho_M \pi_1^M \tilde{e}_f(v)^M$, extracting $[v^n]$, and dividing by $\pi_1^d$ yields the displayed expansion because $\tilde{e}_f(v)^M$ is supported on exponents $\equiv M \pmod{q - 1}$ and $\pi_1^{n-d} = (-\varpi)^r$. Part~(1) is Lemma~\ref{lem:multinomial}(1). Part~(2) follows from Lemma~\ref{lem:Y0}(2) and the second inequality of Lemma~\ref{lem:multinomial}(1) at $s = 0$ (since $q - 1 \ge 2$). Part~(3) follows immediately from~(2) and the ultrametric triangle inequality once every $s \ge 1$ summand has strictly larger valuation than the $s = 0$ summand; the sufficient criteria follow from Lemma~\ref{lem:multinomial}(2).
\end{proof}

\section{General CM Elliptic Curves: Proof of\texorpdfstring{ Theorem~\ref*{thm:main}}{ Theorem 1.2} and the Breuil--Kisin Boundary}\label{sec:general-ec}

We maintain the notation and fixed Weierstrass model of \S\ref{subsec:main-thm}: $\EE/\OO_K$ is a smooth proper elliptic curve with CM by $\OO_c$ ($p \nmid cd_F$, $p \ge 3$), $\OO_K = W(k_K)$, $q = p^h \in \{p, p^2\}$, and $\HdR := H^1_{\dR}(\EE/\OO_K)$.

\subsection{CM Eigenbasis, Unimodular de~Rham Period Map, and \texorpdfstring{$2 \times 2$}{2 x 2} Determinant Formula}\label{subsec:eigenbasis}

\begin{proposition}[Integral CM eigenbasis and unimodular de~Rham/crystalline period map]\label{prop:eigenbasis}
Fix a smooth completed-square Weierstrass model $\EE : y^2 = x^3 + a_2 x^2 + a_4 x + a_6$ over $\OO_K$ with $\Delta_{\EE} \in \OO_K^\times$, and let $\LL := \OO_{\EE}(2[0])$.
\begin{enumerate}
    \item $H^0(\EE, \LL) = \OO_K \cdot 1 \oplus \OO_K \cdot x$ is a free rank-$2$ $\OO_K$-module. The differentials $\omega = dx/(2y)$ and $\eta = x\,dx/(2y)$ represent integral classes $[\omega], [\eta] \in \HdR = H^1_{\dR}(\EE/\OO_K)$ with Poincar\'e pairing $\langle[\omega], [\eta]\rangle_{\dR} = 1 \in \OO_K^\times$. Hence $\HdR = \OO_K[\eta] \oplus \OO_K[\omega]$.
    \item The class $[\omega]$ spans $\Fil^1 \HdR$ and is an $\OO_c$-eigenclass. There exists a unique $\lambda \in \OO_K$ such that $e_0 := [\eta] + \lambda[\omega]$ spans the complementary $\OO_c$-eigenline in $\HdR$, giving a unimodular CM eigenbasis $\{e_0, e_2 := [\omega]\}$ of $\HdR$ with $\langle e_2, e_0\rangle_{\dR} = 1$. \textup{(}The CM action lives on $\HdR$, not on the line bundle $\LL$, which is not preserved by general CM isogenies.\textup{)}
    \item The formal group $\widehat{\EE}$ has height $h = 1$ if $p$ splits in $F$ and $h = 2$ if $p$ is inert in $F$.
    \item Multiplication by $\omega$, the \v{C}ech--de~Rham class map, and the Berthelot--Ogus comparison isomorphism~\cite[Cor.~7.4, \S7.26]{BO} \textup{(}valid for the smooth proper scheme $\EE/\OO_K$ over unramified $\OO_K = W(k_K)$ since $p \ge 3$ equips $(p)$ with its canonical PD-structure\textup{)} define a single $m$-independent unimodular $\OO_K$-isomorphism
    \[
    \per_{\LL} : H^0(\EE, \LL) \xrightarrow[\sim]{\;\cdot\,\omega\;} H^0(\EE, \Omega^1_{\EE/\OO_K}(2[0])) \xrightarrow[\sim]{\;\dR\;} \HdR \xrightarrow[\sim]{\;\mathrm{BO}\;} H^1_{\cris}(\EE_{k_K}/\OO_K),
    \]
    pulling $\{e_0, e_2\}$ back to the unimodular $\OO_K$-basis $\{s_0 = x + \lambda, s_1 = 1\}$ of $H^0(\EE, \LL)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Riemann--Roch for the degree-$2$ line bundle $\LL = \OO_{\EE}(2[0])$ on the smooth proper genus-$1$ curve $\EE/\OO_K$, $H^0(\EE, \LL)$ is free of rank $2$ over $\OO_K$. In the local parameter $t = -x/y$ at $O$, $1$ has pole order $0$ and $x$ has pole order $2$ (with leading term $t^{-2}$), whereas $y$ has pole order $3$; thus $\{1, x\}$ is an $\OO_K$-basis of $H^0(\EE, \LL)$. Put $s := -1/y$, so $x = t/s$, $y = -1/s$, and $s = t^3 + a_2 t^2 s + a_4 t s^2 + a_6 s^3$. Because $[-1](x, y) = (x, -y)$ acts by $[-1]^*(t, s) = (-t, -s)$, the unique formal solution $s(t) \in t^3\OO_K[[t^2]]$ is odd in $t$: $s = t^3 + a_2 t^5 + (a_2^2 + a_4)t^7 + O(t^9)$, and
\begin{equation}\label{eq:t2x}
t^2 x = \frac{t^3}{s} = 1 - a_2 t^2 - a_4 t^4 - (a_2 a_4 + a_6)t^6 + O(t^8) \in 1 + t^2\OO_K[[t^2]].
\end{equation}
From $x = t/s$ and $y = -1/s$ we have $dx = (s\,dt - t\,ds)/s^2$ and $\omega = \frac{dx}{2y} = \frac{t\,ds - s\,dt}{2s}$. Differentiating $s - a_2 t^2 s - a_4 t s^2 - a_6 s^3 = t^3$ yields $(1 - a_2 t^2 - 2a_4 t s - 3a_6 s^2)(t\,ds - s\,dt) = (3t^3 + 3a_2 t^2 s + 3a_4 t s^2 + 3a_6 s^3 - s)\,dt = 2s\,dt$, so the factor of $2$ cancels identically:
\[
\omega = \frac{dt}{1 - a_2 t^2 - 2a_4 t s - 3a_6 s^2} = \bigl(1 + a_2 t^2 + O(t^4)\bigr)\,dt \in \bigl(1 + t^2\OO_K[[t^2]]\bigr)\,dt.
\]
Multiplying by $x = t^{-2} - a_2 - a_4 t^2 + O(t^4)$ cancels both the odd powers and the $t^0$-term: $\eta = x\omega = (t^{-2} + O(t^2))\,dt = d(-t^{-1}) + \eta_{\reg}$ with $\eta_{\reg} \in t^2\OO_K[[t^2]]\,dt$. Relative to the covering $\{\EE \setminus \{O\}, \Spf\OO_K[[t]]\}$, the \v{C}ech--de~Rham $1$-cocycle $(-t^{-1};\, \eta, \eta_{\reg})$ defines an integral class $[\eta] \in \HdR$ with Poincar\'e pairing $\langle[\omega], [\eta]\rangle_{\dR} = \Res_{t=0}(t^{-1}\omega) = 1$. Since $\HdR$ is free of rank $2$ over $\OO_K$ with unimodular Poincar\'e pairing, $\{[\eta], [\omega]\}$ is an $\OO_K$-basis.

(2) Write $\OO_c = \Z[\delta]$ of discriminant $c^2 d_F$. Because $p \nmid cd_F$ and $K$ contains the images of all embeddings $F_{\fp} \hookrightarrow \overline{\Q}_p$ ($\fp \mid p$), the roots $\iota(\delta), \bar{\iota}(\delta) \in \OO_K$ satisfy $\iota(\delta) - \bar{\iota}(\delta) \in \OO_K^\times$, so the orthogonal CM idempotents
\[
e_+ := \frac{[\delta]^* - \bar{\iota}(\delta)}{\iota(\delta) - \bar{\iota}(\delta)}, \qquad
e_- := \frac{[\delta]^* - \iota(\delta)}{\bar{\iota}(\delta) - \iota(\delta)}
\]
lie integrally in $\OO_c \otimes_{\Z} \OO_K$. Fixing $\iota$ by $[\delta]^*([\omega]) = \iota(\delta)[\omega]$, we have $[\delta]^*([\eta]) = \mu[\omega] + \bar{\iota}(\delta)[\eta]$ for some $\mu \in \OO_K$. Setting $\lambda := \mu/(\bar{\iota}(\delta) - \iota(\delta)) \in \OO_K$ gives $e_0 := e_-([\eta]) = [\eta] + \lambda[\omega]$ with $\langle e_2, e_0\rangle_{\dR} = 1$.

(3) Under the Berthelot--Ogus comparison isomorphism~\cite[Cor.~7.4, \S7.26]{BO} $\HdR \cong H^1_{\cris}(\EE_{k_K}/\OO_K)$ (for smooth proper $\EE/\OO_K$ over unramified $\OO_K = W(k_K)$ with $p \ge 3$), the $\sigma$-semilinear crystalline Frobenius $\varphi$ commutes with $\OO_c$, satisfies $\varphi(\Fil^1) \subseteq p H^1_{\cris}$, and has $\det(\varphi) \in p\OO_K^\times$. If $p$ splits in $F$, $\sigma$ fixes $\iota(\delta), \bar{\iota}(\delta)$, so $\varphi$ preserves both eigenlines with Newton slopes $\{0, 1\}$ ($h = 1$). If $p$ is inert, $\sigma$ swaps them, so $\varphi$ swaps the eigenlines with Newton slopes $\{1/2, 1/2\}$ ($h = 2$).

(4) Multiplication by $\omega$ followed by the \v{C}ech--de~Rham class map sends $s_0 = x + \lambda \mapsto e_0$ and $s_1 = 1 \mapsto e_2$, hence is a unimodular $\OO_K$-isomorphism $H^0(\EE, \LL) \xrightarrow{\sim} \HdR$ by~(1)--(2). Since $\OO_K = W(k_K)$ is unramified and $p \ge 3$ (so $(p)$ carries a canonical PD-structure), Berthelot--Ogus~\cite[Cor.~7.4, \S7.26]{BO} canonically identifies $\HdR \xrightarrow{\sim} H^1_{\cris}(\EE_{k_K}/\OO_K)$ compatibly with the $\OO_c$-action and Poincar\'e pairing.
\end{proof}

\begin{definition}[De~Rham/crystalline divided-power theta-jet lattice]\label{def:theta-jet}
Relative to the fixed Weierstrass model, parameter $t = -x/y$, differential $\omega = dx/(2y)$, and meromorphic frame $t^{-2}$ of \S\ref{subsec:main-thm}, let $\widehat{\Ga} = \Spf \OO_K[[u]]$ be the formal additive group of $\Lie(\EE) = \OO_K \cdot D$, with integral distribution algebra $\Dist(\widehat{\Ga}) = \bigoplus_{n=0}^{\infty} \OO_K D^{[n]}$ and $\Dist_{\le m}(\widehat{\Ga}) = \bigoplus_{n=0}^{m} \OO_K D^{[n]}$. For a generic section $s = \alpha s_0 + \beta s_1 \in H^0(\EE, \LL)$ ($\alpha, \beta \in K^\times$), write $\theta_0(t) := t^2(\alpha s_0) = \alpha t^2(x + \lambda)$ and $\theta_2(t) := t^2(\beta s_1) = \beta t^2$. Define the $m$-independent map $\iota_\infty : \Dist(\widehat{\Ga}) \to \HdR \otimes_{\OO_K} K$ by
\[
\iota_\infty(D^{[n]}) := \bigl(D^{[n]}\theta_0(0)\bigr)e_0 + \bigl(D^{[n]}\theta_2(0)\bigr)e_2,
\]
and define $\JJ_{\theta,m}^{\dR} := \iota_\infty(\Dist_{\le m}(\widehat{\Ga})) \subset \HdR \otimes_{\OO_K} K$ (which coincides with the crystalline realization $\JJ_{\theta,m}^{\cris} \subset H^1_{\cris}(\EE_{k_K}/\OO_K)[1/p]$ under Berthelot--Ogus).
\end{definition}

\begin{remark}[Model dependence versus basis changes]\label{rem:model-dep}
Definition~\ref{def:theta-jet} is intrinsic once the Weierstrass model, local parameter $t = -x/y$, differential $\omega = dx/(2y)$, period map $\per_{\LL}$, and basis $\{e_0, e_2\}$ are fixed. Changing the Weierstrass model by a nonzero translation $x \mapsto x' = x + c$ ($c \in \OO_K \setminus \{0\}$) leaves $\omega$ and $D$ unchanged, but alters the local parameter to $t' = -x'/y = t + c s(t) = t + c t^3 + O(t^5)$ and rescales the meromorphic frame $t^{-2}$ by the non-constant formal unit $(t'/t)^2 = 1 + 2ct^2 + O(t^4) \in 1 + t^2\OO_K[[t]]$, modifying the jet vectors in an $m$-dependent way. By contrast, a unit Weierstrass rescaling $(x, y) \mapsto (u_0^2 x, u_0^3 y)$ ($u_0 \in \OO_K^\times$) maps $t \mapsto u_0^{-1} t$, $\omega \mapsto u_0^{-1}\omega$, $D \mapsto u_0 D$, $t^2 \mapsto u_0^{-2} t^2$, and $t^2 x \mapsto t^2 x$, rescaling each coordinate of $\iota_\infty(D^{[n]})$ by a $p$-adic unit and leaving $\dist(\JJ_{\theta,m}^{\dR}, \HdR)$ invariant.
\end{remark}

\begin{remark}[Contrast with the Grothendieck PD-envelope]\label{rem:pd-envelope}
The $p$-adically completed divided-power envelope $\OO_K\langle t \rangle$ coincides canonically with $\OO_K\langle u \rangle$, so the ordinary operators $D^n$ preserve integrality: $D^n\theta(0) = n! D^{[n]}\theta(0) \in \OO_K$ (studied systematically in \S\ref{sec:ramp} for $h = 2$). By contrast, the additive distribution operators $D^{[n]} = D^n/n!$ (dual to the polynomial jet ring $\OO_K[u]/(u^{m+1})$) compare $\OO_K[t]/(t^{m+1})$ against $\OO_K[u]/(u^{m+1})$ via $\exp_{\EE,m}^*$, whose failure of integrality is governed by the Lubin--Tate radius $v_p(\pi_1) = 1/(p^h - 1)$.
\end{remark}

\begin{lemma}[Unimodular reduction and $2 \times 2$ determinant formula]\label{lem:det-formula}
Set $a'_{0,n} := D^{[n]}(t^2(x + a_2))(0)$, $a_{2,n} := D^{[n]}(t^2)(0)$, and $\mathbf{w}_n := (a'_{0,n}, a_{2,n})^T \in K^2$.
\begin{enumerate}
    \item If $\alpha, \beta \in \OO_K^\times$, then $\tilde{e}_0 := \alpha e_0$ and $\tilde{e}_2 := \alpha(\lambda - a_2)e_0 + \beta e_2$ form an $\OO_K$-basis of $\HdR$ in which $\JJ_{\theta,m}^{\dR} = \sum_{n=0}^{m} \OO_K (a'_{0,n}\tilde{e}_0 + a_{2,n}\tilde{e}_2)$.
    \item For $\alpha, \beta \in \OO_K^\times$ and $m \ge 2$, $\HdR \subseteq \JJ_{\theta,m}^{\dR}$, and if $p^{-e_1(m)}, p^{-e_2(m)}$ \textup{(}$e_1(m) \ge e_2(m) \ge 0$\textup{)} are the elementary divisors of $\JJ_{\theta,m}^{\dR}$ relative to $\HdR$, then
    \[
    \dist(\JJ_{\theta,m}^{\dR}, \HdR) = e_1(m) + e_2(m) = -\min_{0 \le n_1 < n_2 \le m} v_p\bigl(\det(\mathbf{w}_{n_1}, \mathbf{w}_{n_2})\bigr).
    \]
    \item For arbitrary $\alpha, \beta \in K^\times$, replacing $(\alpha, \beta)$ by $(1, 1)$ shifts $\dist(\JJ_{\theta,m}^{\dR}, \HdR)$ by at most $|v_p(\alpha)| + |v_p(\beta)| = O(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $t^2(x + \lambda) = t^2(x + a_2) + (\lambda - a_2)t^2$, the transition matrix $\bigl(\begin{smallmatrix}\alpha & \alpha(\lambda-a_2)\\ 0 & \beta\end{smallmatrix}\bigr)$ lies in $\GL_2(\OO_K)$. (2) By~\eqref{eq:t2x}, $t^2(x + a_2) = 1 - a_4 t^4 + O(t^6)$ and $t^2 = u^2 + O(u^3)$, so $\mathbf{w}_0 = (1, 0)^T$ and $\mathbf{w}_2 = (0, 1)^T$, giving $\HdR \subseteq \JJ_{\theta,m}^{\dR}$ for $m \ge 2$. Taking $\wedge^2$ and using Smith normal form (equivalently, computing the zeroth Fitting ideal of $\JJ_{\theta,m}^{\dR}/\HdR$) gives the determinant formula. (3) Scaling in $\{e_0, e_2\}$ by $g = \diag(p^{v_p(\alpha)}, p^{v_p(\beta)})$ changes $\dist$ by at most $\dist(g^{-1}\HdR, \HdR) = |v_p(\alpha)| + |v_p(\beta)|$.
\end{proof}

\subsection{Lubin--Tate Isomorphism Over \texorpdfstring{$W(\overline{\F}_p)$}{W(Fp-bar)}: Integrality, CM Compatibility, and Upper Bound}\label{subsec:lt-iso}

Let $\What := W(\overline{\F}_p)$ (unramified over $\OO_K$, preserving $v_p$). Since $p \nmid cd_F$, we have $\OO_c \otimes_{\Z} \Zp = \OO_F \otimes_{\Z} \Zp$, and the action $[a]^*\omega = \iota(a)\omega$ of $\OO_c$ on $H^0(\EE, \Omega^1_{\EE/\OO_K}) \cong \Lie(\EE)^\vee$ induces a $\Zp$-algebra homomorphism $\iota : \OO_F \otimes_{\Z} \Zp \to \OO_K$ (matching $\iota$ in Proposition~\ref{prop:eigenbasis}(2)). We distinguish the two splitting types explicitly:
\begin{itemize}[leftmargin=1.8em]
    \item \emph{Inert case \textup{(}$h = 2$\textup{)}:} $(p) = \fp_0$ is prime in $\OO_F$, so $\OO_F \otimes_{\Z} \Zp = \OO_{F,\fp_0} \cong W(\F_{p^2})$ is already a local DVR, $\EE[p^\infty] = \widehat{\EE}$ is connected, and we set $E_0 := \OO_{F,\fp_0}$ with the Lie embedding $\iota_0 := \iota : E_0 \hookrightarrow \OO_K$.
    \item \emph{Split case \textup{(}$h = 1$\textup{)}:} $(p) = \fp_0\bar{\fp}_0$ splits in $\OO_F$, so $\OO_F \otimes_{\Z} \Zp \cong \OO_{F,\fp_0} \times \OO_{F,\bar{\fp}_0} \cong \Zp \times \Zp$. The Lie-algebra homomorphism $\iota : \OO_F \otimes_{\Z} \Zp \to \OO_K$ factors through projection onto the \emph{unique} local factor $\OO_{F,\fp_0} \cong \Zp$ whose idempotent $e_{\fp_0}$ acts as $1$ on $\Lie(\widehat{\EE}) = \omega_{\EE}^\vee$ \textup{(}corresponding to $e_+$ in Proposition~\ref{prop:eigenbasis}(2)\textup{)}, whereas $e_{\bar{\fp}_0}$ acts as $0$ on $\Lie(\widehat{\EE})$ and cuts out the \'etale factor $\EE[p^\infty]^{\et}$. Accordingly, $\EE[p^\infty] = \EE[p^\infty][\fp_0^\infty] \times \EE[p^\infty][\bar{\fp}_0^\infty] = \widehat{\EE} \times \EE[p^\infty]^{\et}$, and the formal group $\widehat{\EE} = \EE[p^\infty][\fp_0^\infty]$ carries its formal-module action from the \emph{distinguished local factor} $E_0 := \OO_{F,\fp_0} \cong \Zp$ \textup{(}embedded canonically via $\iota_0 : E_0 = \Zp \hookrightarrow \OO_K$\textup{)}, rather than from an embedding of the full product ring $\Zp \times \Zp$ into $\OO_K$.
\end{itemize}
Thus in both heights $h \in \{1, 2\}$, $E_0 = \OO_{F,\fp_0}$ is the ring of integers of the unramified local field $F_{\fp_0}/\Qp$ of degree $h$ with residue field $\F_q$ ($q = p^h$) and uniformizer $\varpi = -p$, embedded into $\OO_K \subset \What$ via $\iota_0 : E_0 \hookrightarrow \OO_K$ (with $[a]_{\widehat{\EE}}'(0) = \iota_0(a)$ for all $a \in E_0$). Let $\FF_h$ be the Lubin--Tate formal $E_0$-module over $E_0$ (base-changed via $\iota_0$ to $\OO_K \subset \What$) associated to the uniformizer $\varpi = -p$ and Lubin--Tate polynomial $f(X) := -pX + X^q$, with formal exponential $e_f(u) = \sum_{r=0}^{\infty} \delta_r u^{1+r(q-1)}$ and logarithm $\lambda_f = e_f^{-1}$. Because $f(X) \equiv -pX \pmod{\deg 2}$ and $f(X) \equiv X^q \pmod{p}$ over the complete DVR $E_0$, Lubin--Tate theory~\cite[Lemma~1, Thm.~1]{LT} shows that $\FF_h$ is a $1$-dimensional formal $E_0$-module of $\Zp$-height $h$ ($E_0$-height $1$) satisfying $[-p]_{\FF_h}(X) = -pX + X^q$, $[\zeta]_{\FF_h}(X) = \iota_0(\zeta) X$ for all $\zeta \in \mu_{q-1}(E_0)$, and $[a]_{\FF_h}'(0) = \iota_0(a)$ for all $a \in E_0$.

\begin{proposition}[Lubin--Tate isomorphism over $\What$: integrality, CM compatibility, and upper bound]\label{prop:lt-iso}
\mbox{}
\begin{enumerate}
    \item \textup{(Integrality and CM compatibility.)} There exists an isomorphism of formal $E_0$-modules $\psi : \FF_h \xrightarrow{\sim} \widehat{\EE}$ over $\What$. In coordinates, $\psi$ is given by an integral power series $\psi(X) = \sum_{j=1}^{\infty} \psi_j X^j \in X\What[[X]]$ with $\psi_1 = \psi'(0) \in \What^\times$, satisfying the CM compatibility
    \[
    \psi\bigl([a]_{\FF_h}(X)\bigr) = [a]_{\widehat{\EE}}\bigl(\psi(X)\bigr) \qquad \text{for all } a \in E_0
    \]
    \textup{(}in particular $\psi(-pX + X^q) = [-p]_{\widehat{\EE}}(\psi(X))$ and $\psi(\iota_0(\zeta)X) = [\zeta]_{\widehat{\EE}}(\psi(X))$ for all $\zeta \in \mu_{q-1}(E_0)$\textup{)}. Setting $\eta := \psi'(0)^{-1} \in \What^\times$, one has $\log_{\EE}(\psi(X)) = \eta^{-1}\lambda_f(X)$ and $\exp_{\EE}(u) = \psi(e_f(\eta u))$.
    \item \textup{(Ramified rescaling and exact upper bound.)} Choose $\pi_1 \in \overline{\Q}_p$ with $\pi_1^{q-1} = p$ \textup{(}lying in the tamely ramified extension $\Qp(\pi_1)/\Qp$ of ramification index $q - 1$, with $v_p(\pi_1) = 1/(q - 1)$\textup{)}, and set $\tilde{e}_f(v) := \pi_1^{-1} e_f(\pi_1 v) \in \Zp[[v]]$. Then for all $n \ge 0$,
    \[
    v_p(a'_{0,n}) \ge -\frac{\max(0, n - 4)}{q - 1}, \qquad
    v_p(a_{2,n}) \ge -\frac{\max(0, n - 2)}{q - 1}.
    \]
    Consequently, Theorem~\ref{thm:main}\textup{(2)} holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) \emph{Step 1: Isomorphism of formal $E_0$-modules over $\overline{\F}_p$.} By Proposition~\ref{prop:eigenbasis}(3), $\widehat{\EE}$ is a $1$-dimensional formal $E_0$-module over $\What$ of $\Zp$-height $h$, on whose Lie algebra $E_0$ acts via $\iota_0$. Let $\DD := \DD(\widehat{\EE}_{\overline{\F}_p})$ and $\DD' := \DD(\FF_{h,\overline{\F}_p})$ be the covariant Dieudonn\'e modules of the special fibres (free $\What$-modules of rank $h$, equipped with $\sigma$-semilinear $F$ and $\sigma^{-1}$-semilinear $V$ satisfying $FV = VF = p$, commuting with $E_0$, and satisfying $\Lie(\widehat{\EE}_{\overline{\F}_p}) \cong \DD/V\DD$). Since $E_0 \otimes_{\Zp} \What \cong \prod_{j \in \Z/h\Z} \What$ (where the $j$-th factor corresponds to $\sigma^j \circ \iota_0 : E_0 \hookrightarrow \What$), we obtain eigenspace decompositions $\DD = \bigoplus_{j \in \Z/h\Z} \DD_j$ and $\DD' = \bigoplus_{j \in \Z/h\Z} \DD'_j$. Because $V$ is $\sigma^{-1}$-semilinear, $E_0$-linear, and injective ($FV = p$ on torsion-free $\DD$), $V$ maps $\DD_j$ injectively into $\DD_{j-1}$ for every $j \in \Z/h\Z$; hence all $\DD_j$ have the same $\What$-rank $h/h = 1$, and likewise $\rk_{\What} \DD'_j = 1$.

Now compute the image of $V$ on each eigenspace. Since $\Lie(\widehat{\EE}_{\overline{\F}_p}) \cong \DD/V\DD$ is $1$-dimensional over $\overline{\F}_p$ and $E_0$ acts on it through $\iota_0$ (the $j = 0$ factor):
\begin{itemize}[leftmargin=1.8em]
    \item When $h = 1$: $\DD = \DD_0$ has rank $1$ and $\DD_0 / V(\DD_0) \cong \overline{\F}_p$, so $V(\DD_0) = p\DD_0$. Choosing a basis $e_0 \in \DD_0$, we have $V(e_0) = p u e_0$ for some $u \in \What^\times$.
    \item When $h = 2$: $\DD = \DD_0 \oplus \DD_1$, with $\DD_0 / V(\DD_1) \cong \overline{\F}_p$ and $\DD_1 / V(\DD_0) = 0$. Therefore $V(\DD_0) = \DD_1$ (valuation $0$, an isomorphism) while $V(\DD_1) = p\DD_0$ (valuation $1$). Choosing a basis $e_0 \in \DD_0$ and setting $e_1 := V(e_0)$ gives a $\What$-basis $\{e_0, e_1\}$ of $\DD$ with $V(e_0) = e_1$ and $V(e_1) = V^2(e_0) = p u e_0$ for some $u \in \What^\times$.
\end{itemize}
The exact same description holds for $\DD'$, with basis $e'_0 \in \DD'_0$ (and $e'_1 := V(e'_0) \in \DD'_1$ if $h = 2$) satisfying $V^h(e'_0) = p u' e'_0$ for some $u' \in \What^\times$. An $E_0$-equivariant $\What$-linear map $\alpha : \DD' \to \DD$ mapping $e'_0 \mapsto \gamma e_0$ ($\gamma \in \What^\times$) and (when $h = 2$) $e'_1 \mapsto V(\gamma e_0) = \sigma^{-1}(\gamma) e_1$ commutes with $V$ if and only if
\[
V^h(\gamma e_0) = \sigma^{-h}(\gamma) p u e_0 = p u' \gamma e_0 \iff \frac{\sigma^{-h}(\gamma)}{\gamma} = \frac{u'}{u} =: w \in \What^\times.
\]
Such a unit $\gamma \in \What^\times$ always exists because $\overline{\F}_p$ is algebraically closed: first pick $\bar{\gamma}_0 \in \overline{\F}_p^\times$ solving $\bar{\gamma}_0^{p^h - 1} = \bar{w}^{-p^h}$ and lift to $\gamma_0 \in \What^\times$; inductively, if $\sigma^{-h}(\gamma_r)/\gamma_r = w(1 + p^r a_r)$ with $a_r \in \What$, setting $\gamma_{r+1} := \gamma_r(1 + p^r x_r)$ reduces the next congruence to $\sigma^{-h}(x_r) - x_r \equiv -a_r \pmod p$, i.e.\ $\bar{x}_r - \bar{x}_r^{p^h} = \bar{a}_r^{p^h}$, which is an Artin--Schreier equation over $\overline{\F}_p$ and hence solvable. Passing to the $p$-adic limit $\gamma = \lim_{r \to \infty} \gamma_r \in \What^\times$ solves $\sigma^{-h}(\gamma)/\gamma = w$. Since $F = pV^{-1}$ on the $p$-torsion-free modules $\DD', \DD$, $\alpha$ automatically commutes with $F$ as well. By Dieudonn\'e equivalence over $\overline{\F}_p$, $\alpha$ induces an isomorphism of formal $E_0$-modules $\bar{\psi} : \FF_{h,\overline{\F}_p} \xrightarrow{\sim} \widehat{\EE}_{\overline{\F}_p}$.

\emph{Step 2: Unique $E_0$-equivariant lifting to $\What$.} We verify each hypothesis of Grothendieck--Messing deformation theory~\cite[Ch.~V, Thm.~1.6]{Messing} explicitly:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
    \item \emph{Connected $p$-divisible groups:} Both $\widehat{\EE} = \EE[p^\infty]^{\circ}$ and $\FF_h$ are connected $p$-divisible \textup{(}Barsotti--Tate\textup{)} groups over $\What$ of $\Zp$-height $h$ and dimension~$1$, equipped with $E_0$-actions inducing $\iota_0 : E_0 \hookrightarrow \What$ on their Lie algebras.
    \item \emph{Nilpotent PD-thickening:} For every integer $N \ge 1$, $p$ is nilpotent on $S_N := \Spec(\What/p^N\What)$ \textup{(}since $p^N = 0$\textup{)}, and the kernel $(p) \subset \What/p^N \What$ of $\What/p^N \What \twoheadrightarrow \overline{\F}_p$ carries its canonical divided-power structure $\gamma_k(p) = p^k/k!$. Because $p \ge 3$, $v_p(p^k/k!) = k - \frac{k - s_p(k)}{p-1} \ge \frac{p-2}{p-1}k \to \infty$, so $\gamma_k(p) \in p^N \What$ for all $k \ge \frac{p-1}{p-2}N$; thus $(\What/p^N \What \twoheadrightarrow \overline{\F}_p, \gamma)$ is a nilpotent PD-thickening, and the covariant Dieudonn\'e crystals evaluated on $\What/p^N \What$ coincide canonically with $\DD_N := \DD \otimes_{\What} (\What/p^N\What)$ and $\DD'_N := \DD' \otimes_{\What} (\What/p^N\What)$.
    \item \emph{Special-fibre Hodge filtration:} By Step~1, $V\DD = p\DD_0$ when $h = 1$ and $V\DD = p\DD_0 \oplus \DD_1$ when $h = 2$, so in both heights the special-fibre Hodge filtration $\Fil^1_{\overline{\F}_p} = \ker(\DD/p\DD \to \Lie(\widehat{\EE}_{\overline{\F}_p})) = V\DD/p\DD$ equals $\bigoplus_{j \ne 0} \DD_j/p\DD_j$ \textup{(}$0$ for $h = 1$, $\DD_1/p\DD_1$ for $h = 2$\textup{)}, and identically for $\DD'$.
    \item \emph{Admissibility and uniqueness of the $E_0$-stable lift:} By~\cite[Ch.~V, Thm.~1.6]{Messing}, deformations of $\widehat{\EE}_{\overline{\F}_p}$ over $\What/p^N \What$ correspond bijectively to locally free direct summands $\Fil^1_N \subset \DD_N$ of rank $h - 1$ lifting $\Fil^1_{\overline{\F}_p}$ \textup{(}with locally free rank-$1$ quotient $\Lie$\textup{)}, and an endomorphism $[a]_{\overline{\F}_p}$ \textup{(}$a \in E_0$\textup{)} lifts to a deformation if and only if the induced endomorphism on $\DD_N$ preserves $\Fil^1_N$. Because $\widehat{\EE}_{\What/p^N\What}$ and $\FF_{h,\What/p^N\What}$ already carry $E_0$-actions acting on their rank-$1$ Lie algebras via $\iota_0$, their Hodge filtrations are $E_0$-stable direct summands whose quotients are annihilated by the $j \ne 0$ orthogonal idempotents of $E_0 \otimes_{\Zp} (\What/p^N\What) \cong \prod_{j \in \Z/h\Z} (\What/p^N\What)$. Decomposing any such summand $M = \bigoplus_j e_j M$ forces $e_0 M = 0$ and $e_j M = \DD_j/p^N\DD_j$ for every $j \ne 0$; thus $\Fil^1(\widehat{\EE}_{\What/p^N\What}) = \bigoplus_{j \ne 0} \DD_j/p^N\DD_j$ is the \emph{unique} admissible $E_0$-stable Hodge filtration, and likewise $\Fil^1(\FF_{h,\What/p^N\What}) = \bigoplus_{j \ne 0} \DD'_j/p^N\DD'_j$.
    \item \emph{Unique $E_0$-equivariant morphism lifting and passage to the limit:} Since $\alpha : \DD' \xrightarrow{\sim} \DD$ from Step~1 is $E_0$-equivariant, $\alpha \otimes \id_{\What/p^N\What}$ maps $\DD'_j/p^N\DD'_j \xrightarrow{\sim} \DD_j/p^N\DD_j$ for every $j$, hence carries $\Fil^1(\FF_{h,\What/p^N\What})$ isomorphically onto $\Fil^1(\widehat{\EE}_{\What/p^N\What})$ at every level $N \ge 1$. By the morphism-lifting theorem of Grothendieck--Messing~\cite[Ch.~V, Thm.~1.6]{Messing}, $\bar{\psi}$ lifts uniquely to an isomorphism $\psi_N : \FF_{h,\What/p^N\What} \xrightarrow{\sim} \widehat{\EE}_{\What/p^N\What}$; uniqueness of lifted morphisms guarantees both compatibility across $N$ and $E_0$-equivariance $\psi_N \circ [a]_{\FF_{h,N}} = [a]_{\widehat{\EE}_N} \circ \psi_N$ \textup{(}since both sides lift the same morphism over $\overline{\F}_p$\textup{)}. Passing to the inverse limit $N \to \infty$ over the $p$-adically complete ring $\What$ yields the formal $E_0$-module isomorphism $\psi : \FF_h \xrightarrow{\sim} \widehat{\EE}$ over $\What$ \textup{(}cf.~\cite[\S21.7]{Hazewinkel}\textup{)}.
\end{enumerate}

\emph{Step 3: Coordinate integrality, CM compatibility, and exponential relation.} Since $\psi$ is an isomorphism of $1$-dimensional formal groups over $\What$, in the coordinates $X$ on $\FF_h$ and $t$ on $\widehat{\EE}$ it is represented by a power series $\psi(X) = \sum_{j=1}^{\infty} \psi_j X^j \in X\What[[X]]$ with $\psi_1 = \psi'(0) \in \What^\times$. Its $E_0$-equivariance gives $\psi([a]_{\FF_h}(X)) = [a]_{\widehat{\EE}}(\psi(X))$ for all $a \in E_0$. Finally, set $\eta := \psi'(0)^{-1} \in \What^\times$. Over the $\Q$-algebra $\What[1/p]$, $\log_{\EE} \circ \psi$ is a formal-group homomorphism $\FF_h \to \widehat{\Ga}$ with leading term $\psi'(0) X = \eta^{-1} X$, whereas $\lambda_f = e_f^{-1}$ is the unique such homomorphism with leading term $X$; hence $\log_{\EE}(\psi(X)) = \eta^{-1}\lambda_f(X)$, and inverting gives $\exp_{\EE}(u) = \psi(e_f(\eta u))$.

(2) By Theorem~\ref{thm:fc-cong} (for $\varpi = -p$, so $-\varpi = p = \pi_1^{q-1}$), $\tilde{e}_f(v) \in \Zp[[v]]$. Working over the ring of integers $\What[\pi_1]$ of the ramified extension $\What[1/p](\pi_1)$, we obtain
\[
\tilde{t}(v) := \pi_1^{-1}\exp_{\EE}(\eta^{-1}\pi_1 v) = \sum_{j=1}^{\infty} \psi_j \pi_1^{j-1}\tilde{e}_f(v)^j \in \What[\pi_1][[v]].
\]
Since $\pi_1^{-2} t(\eta^{-1}\pi_1 v)^2 = \tilde{t}(v)^2 \in \What[\pi_1][[v]]$ and $t^2(x + a_2) - 1 \in t^4\OO_K[[t]]$ (by~\eqref{eq:t2x}), we have $\pi_1^{-4}(t^2(x+a_2) - 1)(\exp_{\EE}(\eta^{-1}\pi_1 v)) \in \What[\pi_1][[v]]$. Extracting $[v^n]$ (and noting that $\eta \in \What^\times$ and $v_p(\pi_1) = 1/(q - 1)$) yields both valuation lower bounds; combining them with Lemma~\ref{lem:det-formula}(2) proves Theorem~\ref{thm:main}(2).
\end{proof}

\subsection{Generic Non-Cancellation of the \texorpdfstring{$2 \times 2$}{2 x 2} Determinant}\label{subsec:generic-noncancel}

\begin{proposition}[Generic non-cancellation for $d_0 \in \{4, 6\}$]\label{prop:generic}
Assume $\EE : y^2 = x^3 + Ax + B$ is a fixed smooth short Weierstrass model over $\OO_K$ \textup{(}valid whenever $p \ge 5$, or $p = 3$ with $h = 2$\textup{)}, and set $d_0 := 4$ if $p \nmid A$ and $d_0 := 6$ if $p \mid A$. Notice that $d_0 = 6$ forces $p \ge 5$ and $p \nmid B$ \textup{(}at $p = 3$, $\Delta_{\EE} = -16(4A^3 + 27B^2) \equiv -A^3 \pmod 3$, so $3 \mid A$ contradicts $\Delta_{\EE} \in \OO_K^\times$\textup{)}. Assume $d_0 \not\equiv 2 \pmod{q - 1}$ \textup{(}equivalently $d_0 < q$, i.e., every case except $(p, h) = (5, 1)$ with $5 \mid A$\textup{)}. For all integers $r_1, r_2 \ge 0$, put $n_1 := d_0 + r_1(q - 1)$ and $n_2 := 2 + r_2(q - 1)$. Then:
\begin{enumerate}
    \item $v_p(a'_{0,n_1}) = -r_1 + \dfrac{s_p(n_1) - s_p(d_0)}{p - 1}$ and $v_p(a_{2,n_2}) = -r_2 + \dfrac{s_p(n_2) - 2}{p - 1}$.
    \item $v_p(a_{2,n_1}) \ge v_p(a'_{0,n_1})$ and $v_p(a'_{0,n_2}) \ge v_p(a_{2,n_2}) + 1$.
    \item Consequently,
    \[
    v_p\bigl(\det(\mathbf{w}_{n_1}, \mathbf{w}_{n_2})\bigr) = -r_1 - r_2 + \frac{s_p(n_1) - s_p(d_0)}{p - 1} + \frac{s_p(n_2) - 2}{p - 1}.
    \]
    \item For $\alpha, \beta \in \OO_K^\times$ and every integer $m \ge 2$,
    \[
    \frac{2m}{p^h - 1} - 2\lfloor \log_p m \rfloor - 6 \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \frac{2m}{p^h - 1}.
    \]
\end{enumerate}
\end{proposition}

\begin{proof}
Write $(t^2)(\psi(X)) = \sum_{M=2}^{\infty} \rho_M^{(2)} X^M \in X^2\What[[X]]$ ($\rho_2^{(2)} = \eta^{-2} \in \What^\times$) and $(t^2 x - 1)(\psi(X)) = \sum_{M=4}^{\infty} \rho_M^{(0)} X^M \in X^4\What[[X]]$. If $p \nmid A$ ($d_0 = 4$), $\rho_4^{(0)} = -A\eta^{-4} \in \What^\times$; if $p \mid A$ ($d_0 = 6$, $p \ge 5$, $p \nmid B$), $t^2 x - 1 = -At^4 - Bt^6 + O(t^7)$ gives $\rho_4^{(0)}, \rho_5^{(0)} \in p\What$ and $\rho_6^{(0)} \equiv -B\eta^{-6} \pmod p$, so $\rho_{d_0}^{(0)} \in \What^\times$ in both cases. Moreover, because $d_0 = 6$ forces $p \ge 5$, the exceptional case $(p, h, d, s) = (3, 2, 6, 1)$ of Lemma~\ref{lem:multinomial}(2) never occurs here; thus $\Delta_{h,d}(s) \ge 1$ for all $s \ge 1$ and $d \in \{2, d_0\}$.

Because $\tilde{e}_f(v)^M$ is supported strictly on exponents $\equiv M \pmod{q - 1}$, extracting coefficients at $n_1 \equiv d_0$ and $n_2 \equiv 2 \pmod{q - 1}$ filters out all other $M$, and Corollary~\ref{cor:noncancel-1d} separates the exact non-cancellation assertions of~(1) from the valuation lower bounds of~(2):
\begin{itemize}[leftmargin=1.8em]
    \item At $n_2$ in $t^2(\psi(X))$: since $\rho_2^{(2)} \in \What^\times$ and $\Delta_{h,2}(s) \ge 1$ for all $s \ge 1$, Corollary~\ref{cor:noncancel-1d}(3) (unique-minimum non-cancellation with $d = 2$) yields $v_p(a_{2,n_2}) = -r_2 + (s_p(n_2) - 2)/(p - 1)$.
    \item At $n_1$ in $(t^2 x - 1)(\psi(X))$: since $d_0 < q$, no $M \in \{4, 5\}$ satisfies $M \equiv d_0 \pmod{q - 1}$ when $d_0 = 6$; since $\rho_{d_0}^{(0)} \in \What^\times$ and $\Delta_{h,d_0}(s) \ge 1$ for all $s \ge 1$, Corollary~\ref{cor:noncancel-1d}(3) ($d = d_0$) yields $v_p(a'_{0,n_1}) = -r_1 + (s_p(n_1) - s_p(d_0))/(p - 1)$.
    \item At $n_1$ in $t^2(\psi(X))$: since $2 < d_0 < q$, no $2 \le M < d_0$ satisfies $M \equiv d_0 \pmod{q - 1}$, so Corollary~\ref{cor:noncancel-1d}(1) (lower bound with $d = d_0$) gives $v_p(a_{2,n_1}) \ge v_p(a'_{0,n_1})$.
    \item At $n_2$ in $(t^2 x - 1)(\psi(X))$: since $(t^2 x - 1)(\psi(X))$ starts at $M = 4 > 2$, the $s = 0$ ($M = 2$) term is absent and every contributing $M \equiv 2 \pmod{q - 1}$ has $M = 2 + s(q - 1)$ with $s \ge 1$ and $\Delta_{h,2}(s) \ge 1$, so Corollary~\ref{cor:noncancel-1d}(1) ($d = 2$) gives $v_p(a'_{0,n_2}) \ge v_p(a_{2,n_2}) + 1$.
\end{itemize}
Hence $v_p(a'_{0,n_2} a_{2,n_1}) > v_p(a'_{0,n_1} a_{2,n_2})$, proving~(3). For~(4), if $2 \le m < d_0$ then $2m/(q - 1) < 2 < 6$; for $m \ge d_0$, taking $r_1 = \lfloor (m - d_0)/(q - 1)\rfloor$ and $r_2 = \lfloor (m - 2)/(q - 1)\rfloor$ in Lemma~\ref{lem:det-formula}(2) gives
\[
\dist(\JJ_{\theta,m}^{\dR}, \HdR) > \frac{2m}{q - 1} - 2\lfloor \log_p m \rfloor - 4 - \frac{d_0 + 2}{q - 1} \ge \frac{2m}{q - 1} - 2\lfloor \log_p m \rfloor - 6,
\]
as $(d_0 + 2)/(q - 1) \le \max(6/4, 8/6) = 3/2 < 2$.
\end{proof}

\subsection{Small-Prime Coincidences via Height-\texorpdfstring{$1$}{1} \texorpdfstring{$p$}{p}-Torsion Non-Invariance}\label{subsec:small-prime}

Notice that on a short Weierstrass model $y^2 = x^3 + Ax + B$ at $p = 5$, $\omega = (1 + 2At^4 + O(t^6))\,dt$ has Hasse invariant $A(\bar{E}) = [t^4]\bar{\omega} = 2\bar{A}$, so $h = 1$ automatically forces $5 \nmid A$ ($d_0 = 4$); however, on a general global completed-square model $y^2 = x^3 + a_2 x^2 + a_4 x + a_6$ with $5 \nmid a_2$ and $5 \mid a_4$ (where $A(\bar{E}) = \bar{a}_2^2 + 2\bar{a}_4 \ne 0$), $d_0 = 6 \equiv 2 \pmod 4$ can occur alongside $(p, h) = (3, 1)$. Both omitted cases have height $h = 1$. Denote Euler's totient by $\phi(n)$.

\begin{theorem}[Non-degeneracy of the $2 \times 2$ determinant in height $h = 1$]\label{thm:h1-nondeg}
Let $p \ge 3$ be an odd prime and $\EE/\OO_K$ any ordinary \textup{(}$h = 1$\textup{)} elliptic curve with a fixed smooth Weierstrass model $y^2 = x^3 + a_2 x^2 + a_4 x + a_6$ \textup{(}$\Delta_{\EE} \in \OO_K^\times$\textup{)}. Over $\What = W(\overline{\F}_p)$, let $\phi_{\LT} : \widehat{\EE} \xrightarrow{\sim} \widehat{\Gm}$ be a formal-group isomorphism \textup{(}$\phi_{\LT}(t) \in \eta t + t^2\What[[t]]$, $\eta \in \What^\times$, $T := e^{\eta u} - 1$\textup{)}, and set
\[
F_0(n) := \frac{n!}{\eta^n}[u^n](t^2 x) \in \What, \qquad
F_2(n) := \frac{n!}{\eta^n}[u^n](t^2) \in \What,
\]
\[
D(n_1, n_2) := F_0(n_1) F_2(n_2) - F_0(n_2) F_2(n_1).
\]
Then:
\begin{enumerate}
    \item There exist integers $n_1^*, n_2^* \ge 1$ such that $\kappa := v_p(D(n_1^*, n_2^*)) + 1 \le \min(n_1^*, n_2^*)$.
    \item For all integers $N_1 \ge n_1^*$ and $N_2 \ge n_2^*$ with $N_i \equiv n_i^* \pmod{\phi(p^\kappa)}$,
    \[
    v_p(D(N_1, N_2)) = \kappa - 1, \qquad
    v_p(\det(\mathbf{w}_{N_1}, \mathbf{w}_{N_2})) = -v_p(N_1!) - v_p(N_2!) + (\kappa - 1).
    \]
    \item Consequently, for $\alpha, \beta \in \OO_K^\times$ and all $m \ge \max(n_1^*, n_2^*) + \phi(p^\kappa)$,
    \[
    \frac{2m}{p - 1} - 2\lfloor \log_p m \rfloor - C_{\EE,p} \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \frac{2m}{p - 1}, \qquad
    C_{\EE,p} := 2 + \frac{2\phi(p^\kappa)}{p - 1} + (\kappa - 1).
    \]
    \item \textup{(Explicit small-prime bounds.)}
    \begin{itemize}[leftmargin=1.6em]
        \item For $(p, h) = (5, 1)$ with $5 \mid a_4$ \textup{(}hence $5 \nmid a_2$, or algebraically if $a_2 = 0$ and $5 \nmid B$\textup{)}, taking $(n_1^*, n_2^*) = (6, 2)$ and $\kappa = 2$ \textup{(}$\phi(25) = 20$\textup{)} gives $v_5(D(N_1, N_2)) = 1$ for all $N_1 \equiv 6, N_2 \equiv 2 \pmod{20}$.
        \item For $(p, h) = (3, 1)$ with $3 \nmid a_4$, one may take $(n_1^*, n_2^*) = (4, 2)$ and $\kappa = 2$ \textup{(}$\phi(9) = 6$\textup{)}, giving $v_3(D(N_1, N_2)) = 1$ for all $N_1 \equiv 4, N_2 \equiv 2 \pmod 6$.
        \item For $(p, h) = (3, 1)$ with $9 \mid a_4$ \textup{(}hence $3 \nmid a_6$\textup{)}, one may take $(n_1^*, n_2^*) = (6, 4)$ and $\kappa = 3$ \textup{(}$\phi(27) = 18$\textup{)}, giving $v_3(D(N_1, N_2)) = 2$ for all $N_1 \equiv 6, N_2 \equiv 4 \pmod{18}$. \textup{(}When $v_3(a_4) = 1$, the same parameters hold whenever $F'_0(6) \not\equiv 0 \pmod{27}$, and part~\textup{(1)} covers any residual congruence.\textup{)}
    \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Write $g_0(T) := (t^2 x)(\phi_{\LT}^{-1}(T)) = 1 + \sum_{j=2}^{\infty} \gamma_j T^j$ and $g_2(T) := t^2(\phi_{\LT}^{-1}(T)) = \sum_{j=2}^{\infty} \alpha_j T^j$ in $\What[[T]]$ ($\alpha_2 = \eta^{-2} \in \What^\times$). Since $[u^n](e^{\eta u} - 1)^j = \frac{\eta^n}{n!} j! S(n, j)$ with $j! S(n, j) = \sum_{r=1}^j (-1)^{j-r}\binom{j}{r} r^n \in \Z$, we have $F_0(n) = \sum_{j=2}^n \gamma_j j! S(n, j)$, $F_2(n) = \sum_{j=2}^n \alpha_j j! S(n, j)$, and $\det(\mathbf{w}_{N_1}, \mathbf{w}_{N_2}) = \frac{\eta^{N_1+N_2}}{N_1! N_2!} D(N_1, N_2)$.

(1) For $n \equiv 2 \pmod{p - 1}$ ($n \ge 2$), $p \mid j!$ for $j \ge p$ while Fermat's little theorem gives $j! S(n, j) \equiv j! S(2, j) \pmod p$ for $2 \le j \le p - 1$, so $F_2(n) \equiv 2\eta^{-2} \not\equiv 0 \pmod p$, i.e., $v_p(F_2(n)) = 0$. Suppose for contradiction that $v_p(D(n_1, n_2)) \ge \min(n_1, n_2)$ for all $n_1, n_2 \ge 1$. Then $c_k := F_0(2 + k(p - 1))/F_2(2 + k(p - 1)) \in \What$ is Cauchy and converges to some $c \in \What$, yielding $v_p(F_h(n)) \ge n$ for all $n \ge 1$, where $h(T) := g_0(T) - c g_2(T) = (t^2(x - c))(\phi_{\LT}^{-1}(T))$ and $F_h(n) := F_0(n) - c F_2(n)$.

Set $H(u) := h(e^{\eta u} - 1) = \sum_{n=0}^{\infty} b_n u^n$ with $b_n = F_h(n)\eta^n/n!$. Fix an isometric embedding $\What[1/p] \hookrightarrow \Cp$ (so $K \subset \What[1/p] \subset \Cp$ and the $p$-adic limit $c \in \What$ lies in $\OO_{\Cp} \subset \Cp$). Since $p \ge 3$, $v_p(b_n) \ge n - \frac{n - s_p(n)}{p - 1} \ge \frac{n}{p - 1}$. On the closed disk $D := \{T \in \Cp : v_p(T) \ge 1/(p - 1)\}$ with Tate algebra $\mathcal{A}_D$ over $\Cp$ and Gauss norm $\|\cdot\|_D$, Bernoulli's inequality $k \ge 1 + v_p(k)(p - 1)$ implies $w(T) := \eta^{-1}\log(1 + T) \in \mathcal{A}_D$ has $\|w\|_D \le p^{-1/(p-1)}$, so $\|b_n w^n\|_D \le p^{-2n/(p-1)} \to 0$. Hence $h(T) = H(\eta^{-1}\log(1 + T))$ on $D$. Fixing a primitive $p$-th root of unity $\zeta \in \mu_p(\Cp) \setminus \{1\}$ and the nontrivial $p$-torsion point $P_\zeta \in \widehat{\EE}[p](\Cp)$ with $t(P_\zeta) = \phi_{\LT}^{-1}(\zeta - 1)$, for every $T \in \Cp$ with $v_p(T) > \frac{1}{p - 1}$ we have $\zeta(1 + T) - 1 \in D$ and $\log(\zeta(1 + T)) = \log(1 + T)$, whence $h(\zeta(1 + T) - 1) = h(T)$. Let $Q_T \in \widehat{\EE}(\Cp)$ be the unique point with $t(Q_T) = \phi_{\LT}^{-1}(T)$. Because $\phi_{\LT} : \widehat{\EE} \xrightarrow{\sim} \widehat{\Gm}$ is a formal-group isomorphism over $\What \subset \OO_{\Cp}$, we have $t(Q_T + P_\zeta) = \phi_{\LT}^{-1}(\zeta(1 + T) - 1)$, so the rational function $f := t^2(x - c) = x^2(x - c)/y^2 \in \Cp(\EE_{\Cp})$ satisfies $f(Q_T + P_\zeta) = h(\zeta(1 + T) - 1) = h(T) = f(Q_T)$ at infinitely many points $Q_T \in \EE(\Cp)$. Since $\EE_{\Cp}$ is smooth and irreducible, $\tau_{P_\zeta}^*(f) - f \in \Cp(\EE_{\Cp})$ vanishes identically, i.e.\ $\tau_{P_\zeta}^*(f) = f$ in $\Cp(\EE_{\Cp})$. However, over the algebraically closed field $\Cp$, $x^3 + a_2 x^2 + a_4 x + a_6$ has three distinct roots $e_1, e_2, e_3 \in \Cp$, so at least one $2$-torsion point $T_j = (e_j, 0) \in \EE[2](\Cp)$ satisfies $e_j \notin \{0, c\}$ and is a pole of $f$ of order $2$ (while all poles of $f$ lie in $\EE[2](\Cp) \setminus \{O\}$); because $P_\zeta \in \EE[p](\Cp)$ has odd order $p \ge 3$, $T_j - P_\zeta \notin \EE[2](\Cp)$ is not a pole of $f$, contradicting $\tau_{P_\zeta}^*(f) = f$.

(2)--(3) For $N_i \ge n_i^* \ge \kappa$ with $N_i \equiv n_i^* \pmod{\phi(p^\kappa)}$, Euler's theorem gives $r^{N_i} \equiv r^{n_i^*} \pmod{p^\kappa}$ for $p \nmid r$ and $r^{N_i} \equiv 0 \equiv r^{n_i^*} \pmod{p^\kappa}$ for $p \mid r$, so $D(N_1, N_2) \equiv D(n_1^*, n_2^*) \not\equiv 0 \pmod{p^\kappa}$. Choosing $N_i \le m$ maximal in these residue classes gives $N_i > m - \phi(p^\kappa)$ and yields~(3) via Lemma~\ref{lem:det-formula}(2).

(4) Put $F'_0(n) := F_0(n) + a_2 F_2(n)$ and expand $t^2(x + a_2) - 1 = -a_4 t^4 - (a_2 a_4 + a_6)t^6 + O(t^8) = \sum_{j=4}^{\infty} \gamma'_j T^j$.
\begin{itemize}[leftmargin=1.8em]
    \item For $(p, h) = (5, 1)$, $5 \mid a_4$, $5 \nmid a_6$: $\gamma'_4, \gamma'_5 \in 5\What$, $\gamma'_6 \equiv -a_6\eta^{-6} \in \What^\times$, $v_5(4! S(6, 4)) = v_5(1560) = 1$ (so $25 \mid \gamma'_4 \cdot 4! S(6, 4)$), $v_5(\gamma'_5 \cdot 5!) \ge 2$, and $6! S(6, 6) = 720 \equiv -5 \pmod{25}$, so $v_5(F'_0(6)) = 1$. Since $F'_0(2) = 0$ and $v_5(F_2(2)) = 0$, $v_5(D(6, 2)) = 1$ and $\kappa = 2$.
    \item For $(p, h) = (3, 1)$, $3 \nmid a_4$: $\gamma'_4 = -a_4 \eta^{-4} \in \What^\times$ and $4! S(4, 4) = 24 \equiv 6 \pmod 9$, so $v_3(F'_0(4)) = 1$, $F'_0(2) = 0$, $v_3(F_2(2)) = 0$, giving $v_3(D(4, 2)) = 1$ and $\kappa = 2$.
    \item For $(p, h) = (3, 1)$, $9 \mid a_4$: smoothness forces $3 \nmid a_2 a_6$, so $\gamma'_4, \gamma'_5 \in 9\What$ and $\gamma'_6 \equiv -a_6\eta^{-6} \in \What^\times$. At $n_1^* = 6$, $v_3(4! S(6, 4)) = 1$, $v_3(5! S(6, 5)) = 2$, and $v_3(6! S(6, 6)) = v_3(720) = 2$, so $v_3(F'_0(6)) = 2$. At $n_2^* = 4$, $v_3(F'_0(4)) = v_3(\gamma'_4 \cdot 24) \ge 3$ and $v_3(F_2(4)) = 0$ (as $4 \equiv 2 \pmod 2$), whence $v_3(D(6, 4)) = 2$ and $\kappa = 3 \le \min(6, 4)$.\qedhere
\end{itemize}
\end{proof}

\subsection{The Breuil--Kisin and Prismatic Comparison Boundary}\label{subsec:bk-boundary}

All statements in \S\S\ref{subsec:eigenbasis}--\ref{subsec:small-prime} (and \S\S\ref{sec:ramp}--\ref{sec:proto}) hold unconditionally relative to $\HdR = H^1_{\dR}(\EE/\OO_K) \cong H^1_{\cris}(\EE_{k_K}/\OO_K)$. Over $(\fS, (E(u_{\mathrm{BK}})))$ with $\fS = W(k_K)[[u_{\mathrm{BK}}]]$, $\varphi_{\fS}(u_{\mathrm{BK}}) = u_{\mathrm{BK}}^p$, and $E(u_{\mathrm{BK}}) = u_{\mathrm{BK}} - p$, transferring exact lattice constants to a Tate-module Breuil--Kisin lattice $\BK \subset \Dcris(V_p(E)) \otimes_{\Qp} K$ via prismatic Dieudonn\'e theory~\cite{BMS,BS1,BS2,ALB23,ALB25,CGM} requires fixing: \textup{(i)}~a covariant or contravariant convention for the Breuil--Kisin module $\fM$ of $\EE[p^\infty]$; \textup{(ii)}~its de~Rham ($\varphi_{\fS}^*\fM/(u_{\mathrm{BK}} - p)$), crystalline ($\varphi_{\fS}^*\fM/u_{\mathrm{BK}}$), and un-pulled-back ($\fM/u_{\mathrm{BK}}$) specializations; and \textup{(iii)}~the Weil-pairing dual and Tate twist $H^1_{\et}(E_{\overline{K}}, \Zp) \cong T_p(E)^\vee \cong T_p(E)(-1)$.

\begin{hypothesis}[Integral comparison hypothesis]\label{hyp:bk-comp}
Under a fixed prismatic Dieudonn\'e convention, specialization choice, and Weil-pairing identification as above, the specified integral Breuil--Kisin lattice $\BK \subset \Dcris(V_p(E)) \otimes_{\Qp} K$ maps isomorphically onto $\HdR = H^1_{\dR}(\EE/\OO_K) \cong H^1_{\cris}(\EE_{k_K}/\OO_K)$ compatibly with CM eigenspaces and polarization pairing.
\end{hypothesis}

\begin{proposition}[Conditional transfer to the Breuil--Kisin lattice]\label{prop:bk-transfer}
Under Hypothesis~\ref{hyp:bk-comp}, every assertion of Theorems~\ref{thm:intro-contact} and~\ref{thm:main}\textup{(1)--(4)} and \S\S\ref{sec:ramp}--\ref{sec:proto} transfers verbatim from $\HdR$ to $\BK$. If the comparison differs by a fixed diagonal factor $g = \diag(p^{a_0}, p^{a_2})$ in $\{e_0, e_2\}$, the slope $2/(p^h - 1)$ and $O(\log m)$ renormalization error are unchanged and exact distances shift by at most $|a_0| + |a_2|$.
\end{proposition}

\begin{proof}
An integral $\OO_K$-isomorphism preserves all elementary divisors and contact data, while $g = \diag(p^{a_0}, p^{a_2})$ shifts $\dist$ by at most $\dist(g^{-1}\HdR, \HdR) = |a_0| + |a_2|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(1) follows from Proposition~\ref{prop:eigenbasis}(4) and Definition~\ref{def:theta-jet}, as $\per_{\LL}$, the frame $t^{-2}$ on the fixed Weierstrass model, and the CM idempotents $e_+, e_-$ on $\HdR$ are all $p$-integral and independent of $m$. Part~(2) is Proposition~\ref{prop:lt-iso}(2). Part~(3) combines Lemma~\ref{lem:det-formula}(3) with Proposition~\ref{prop:generic}(4) (when $d_0 \not\equiv 2 \pmod{q - 1}$) and Theorem~\ref{thm:h1-nondeg}(3)--(4) (for the two remaining height-$1$ cases); for $\alpha, \beta \in \OO_K^\times$, $p^{a_m}\JJ_{\theta,m}^{\dR} \subseteq \HdR$ gives $\dist(p^{a_m}\JJ_{\theta,m}^{\dR}, \HdR) = 2a_m - \dist(\JJ_{\theta,m}^{\dR}, \HdR) = O(\log m)$. Part~(4) follows immediately from Proposition~\ref{prop:frob-depth}(1)--(2) below applied to $\Lambda_1 = p^{a_m}\JJ_{\theta,m}^{\dR}$ and $\Lambda_2 = \HdR \cong H^1_{\cris}(\EE_{k_K}/\OO_K)$. Part~(5) is Proposition~\ref{prop:bk-transfer}.
\end{proof}

\section{Ordinary-Derivative Normalization, Ramp Exponents, and Gaussian Bookkeeping}\label{sec:ramp}

Passing from divided powers $D^{[n]} = D^n/n!$ to ordinary derivatives $D^n$---which preserve $\OO_K[[t]]$---cancels the base-$p$ digit sums identically at every inert CM prime ($h = 2$, $q = p^2$). Throughout this section, $p \ge 3$ is inert in $F$ ($h = 2$, $q = p^2$), and we keep the fixed smooth short Weierstrass model and Lubin--Tate parameterization $\exp_{\EE}(u) = \psi(e_f(\eta u))$ ($f(X) = -pX + X^q$) of \S\S\ref{subsec:main-thm}--\ref{sec:general-ec}. For $F \in \What[[t]]$, write $F(u) := F(\exp_{\EE}(u))$ and $D^n F(0) = n!\,[u^n]F(u) \in \What$.

\subsection{Ramp Exponents and the Defect Function}\label{subsec:ramp-defect}

\begin{definition}[Ramp exponent and defect]\label{def:ramp}
For an odd prime $p$ and an integer $n \ge 0$, put
\[
\rho_p(n) := \left\lfloor \frac{np}{p^2 - 1} \right\rfloor, \qquad
\kappa_p(n) := v_p(n!) - \rho_p(n) = \frac{n - s_p(n)}{p - 1} - \rho_p(n).
\]
\end{definition}

The exponent $\rho_p(n)$ is the floor of $n\bigl(\frac{1}{p} + \frac{1}{p^3} + \frac{1}{p^5} + \cdots\bigr)$: it collects the odd powers of $p$, rounded \emph{once}. By contrast, $v_p(n!)$ collects all powers of $p$ and is rounded once per power of $p$. The defect $\kappa_p(n)$ is the amount by which the divided-power valuation and the ramp-normalized valuation differ.

\begin{lemma}[Elementary properties]\label{lem:ramp-elem}
Let $p \ge 3$ and $q = p^2$.
\begin{enumerate}
    \item For $0 \le d \le q - 2$ one has $\rho_p(d) = v_p(d!)$, and for all $d, r \ge 0$, $\rho_p(d + r(q - 1)) = rp + \rho_p(d)$.
    \item For all $n \ge 0$,
    \[
    \kappa_p(n) = \frac{n}{q - 1} - \frac{s_p(n)}{p - 1} + \left\{\frac{np}{q - 1}\right\},
    \]
    and for $0 \le d \le q - 2$ and $n = d + r(q - 1)$,
    \[
    \kappa_p(n) = r - \frac{s_p(n) - s_p(d)}{p - 1}.
    \]
    \item For $M \ge 1$ put $\varphi_p(M) := M - (p + 1)s_p(M)$. Then $\varphi_p(M) \ge -(q - 1)$, with equality if and only if $M = q - 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $d = d_0 + d_1 p$ with $0 \le d_0, d_1 \le p - 1$, not both equal to $p - 1$. Then $v_p(d!) = d_1$ and $dp/(q - 1) = d_1 + (d_0 p + d_1)/(q - 1)$ with $0 \le d_0 p + d_1 < q - 1$, so $\rho_p(d) = d_1$. The second identity holds because $rp$ is an integer.

(2) The first formula follows from $\frac{n}{p - 1} - \frac{np}{q - 1} = \frac{n}{q - 1}$. For the second, Legendre's formula gives $v_p(n!) = r(p + 1) + (d - s_p(n))/(p - 1)$. Subtracting $\rho_p(n) = rp + v_p(d!) = rp + (d - s_p(d))/(p - 1)$ (by~(1)) gives the claim.

(3) Write $M = \sum_i c_i p^i$ in base $p$. Then $\varphi_p(M) = -pc_0 - c_1 + \sum_{i \ge 2} c_i(p^i - p - 1)$, and $p^i - p - 1 > 0$ for $i \ge 2$. Hence $\varphi_p(M) \ge -p(p - 1) - (p - 1) = -(q - 1)$, with equality exactly when $c_0 = c_1 = p - 1$ and $c_i = 0$ for $i \ge 2$.
\end{proof}

\subsection{The Ordinary Multinomial Bound and Uniform Ramp Divisibility}\label{subsec:ramp-div}

\begin{proposition}[Ordinary multinomial bound]\label{prop:ord-multinom}
Let $h \ge 1$ be arbitrary, $q = p^h$, and let $M \ge 1$ and $n \ge M$ with $n \equiv M \pmod{q - 1}$. Then
\[
v_p\!\bigl(n!\,[u^n]\,e_f(u)^M\bigr) \ge \frac{n - s_p(M)}{p - 1} - \frac{n - M}{q - 1}.
\]
For $h = 2$ the right-hand side equals $\bigl(np + \varphi_p(M)\bigr)/(q - 1)$. For $h = 1$ it equals $v_p(M!) \ge 0$.
\end{proposition}

\begin{proof}
Expanding the power, $[u^n]e_f(u)^M = \sum_{\{c_k\}} \frac{M!}{\prod_k c_k!}\prod_k \delta_k^{c_k}$, where the sum is over multiplicities with $\sum_k c_k = M$ and $\sum_k c_k n_k = n$, $n_k = 1 + k(q - 1)$. By Theorem~\ref{thm:fc-cong}, $v_p(\delta_k) = -k + (s_p(n_k) - 1)/(p - 1)$. Also $\sum_k k c_k = (n - M)/(q - 1)$. Legendre's formula therefore gives, for each summand,
\[
v_p\!\left(\frac{M!}{\prod c_k!}\prod \delta_k^{c_k}\right)
= \frac{\sum_k s_p(c_k) + \sum_k c_k\bigl(s_p(n_k) - 1\bigr) - s_p(M)}{p - 1} - \frac{n - M}{q - 1}.
\]
Since $(c_k - s_p(c_k))(s_p(n_k) - 1) \ge 0$, subadditivity and submultiplicativity of $s_p$ give
\[
\sum_k \bigl(s_p(c_k) + c_k s_p(n_k) - c_k\bigr) \ge \sum_k s_p(c_k) s_p(n_k) \ge \sum_k s_p(c_k n_k) \ge s_p(n).
\]
Hence every summand has valuation at least $(s_p(n) - s_p(M))/(p - 1) - (n - M)/(q - 1)$. Adding $v_p(n!) = (n - s_p(n))/(p - 1)$ gives the bound; note that the digit sum $s_p(n)$ cancels. The two specializations are direct computations: for $h = 1$ the bound is $(M - s_p(M))/(p - 1) = v_p(M!)$, and for $h = 2$ it is $\bigl[(p + 1)(n - s_p(M)) - (n - M)\bigr]/(q - 1)$.
\end{proof}

\begin{remark}[Height one]\label{rem:height-one}
For $h = 1$ the bound of Proposition~\ref{prop:ord-multinom} is only $v_p(M!) \ge 0$, so in the ordinary normalization split primes force no divisibility. This is the dichotomy behind the factor $1 - \chi_F(p^k)$ in prime sums attached to $F$. Split primes can still divide ordinary jets sporadically; cf.\ Theorem~\ref{thm:h1-nondeg}, which in the present normalization reads $v_p\det(\widehat{\mathbf{w}}_{N_1}, \widehat{\mathbf{w}}_{N_2}) = \kappa - 1$, where $\widehat{\mathbf{w}}_n := n!\,\mathbf{w}_n$.
\end{remark}

\begin{theorem}[Uniform ramp divisibility]\label{thm:ramp-div}
Let $F \in \What[[t]]$, write $G := F \circ \psi = \sum_{M \ge 0} g_M X^M \in \What[[X]]$, and let $n \ge 1$.
\begin{enumerate}
    \item If $(q - 1) \nmid n$, then $v_p(D^n F(0)) \ge \rho_p(n)$.
    \item If $(q - 1) \mid n$, then $v_p(D^n F(0)) \ge \rho_p(n) - 1 + \min\{1, v_p(g_{q-1})\}$.
    \item At $n = q - 1$ one has $D^{q-1} F(0) = (q - 1)!\,\eta^{q-1} g_{q-1}$, hence $v_p(D^{q-1} F(0)) = p - 1 + v_p(g_{q-1})$. Moreover
    \[
    \eta^{q-1} g_{q-1} \equiv c_p(F) := [t^{q-1}]\bigl(F\,\omega\bigr) \pmod{p\What},
    \]
    where $[t^{q-1}](F\,\omega)$ denotes the coefficient of $t^{q-1}\,dt$. In particular, $v_p(D^{q-1} F(0)) \ge \rho_p(q - 1) = p$ if and only if $c_p(F) \in p\What$.
\end{enumerate}
The loss in~\textup{(2)} occurs: for $F = t^{q-1}$ one has $v_p(D^{q-1} F(0)) = v_p((q - 1)!) = p - 1 = \rho_p(q - 1) - 1$.
\end{theorem}

\begin{proof}
Since $F(\exp_{\EE}(u)) = G(e_f(\eta u))$ with $\eta \in \What^\times$, we have
\begin{equation}\label{eq:Dn-expand}
D^n F(0) = \sum_{\substack{1 \le M \le n \\ M \equiv n \pmod{q-1}}} g_M\,\eta^n\,n!\,[u^n]e_f(u)^M;
\end{equation}
the congruence condition comes from the lacunarity of $e_f$. Each summand lies in $\What[1/p]$, so it has an integral valuation, and by Proposition~\ref{prop:ord-multinom} that valuation is at least $\bigl\lceil (np + \varphi_p(M))/(q - 1)\bigr\rceil + v_p(g_M)$. Write $np = Q(q - 1) + R$ with $0 \le R < q - 1$, so that $\rho_p(n) = Q$.

If $M \ne q - 1$, Lemma~\ref{lem:ramp-elem}(3) gives $\varphi_p(M) \ge -(q - 2)$, so $(np + \varphi_p(M))/(q - 1) \ge Q - 1 + (R + 1)/(q - 1) > Q - 1$ and the ceiling is at least $Q$.

If $M = q - 1$ (which forces $(q - 1) \mid n$), the bound is $np/(q - 1) - 1 = \rho_p(n) - 1$, an integer. This proves~(1) and~(2).

For~(3), only $M = q - 1$ contributes at $n = q - 1$, and $[u^{q-1}]e_f(u)^{q-1} = 1$ because $e_f(u) \equiv u \pmod{u^q}$. Also $v_p((q - 1)!) = (q - 1 - 2(p - 1))/(p - 1) = p - 1$. The congruence for $\eta^{q-1} g_{q-1} = [u^{q-1}]F(u)$ is Lemma~\ref{lem:lagrange-modp} below. The example $F = t^{q-1}$ has $c_p(F) = [t^0]\omega = 1$.
\end{proof}

\begin{lemma}[Lagrange inversion modulo $p$]\label{lem:lagrange-modp}
For every $F \in \What[[t]]$, $[u^{q-1}]F(u) \equiv [t^{q-1}](F\omega) \pmod{p\What}$.
\end{lemma}

\begin{proof}
Write $\omega = \sum_{j \ge 1} a_j t^{j-1}\,dt$ and $\log_{\EE}(t) = \sum_j (a_j/j)t^j$. Since the reduction of $\EE$ is supersingular, the Cartier operator kills $\bar{\omega}$. Its expansion formula $\CC\bigl(\sum b_j t^j\,dt\bigr) = \sum_k b_{kp-1}^{1/p} t^{k-1}\,dt$ then gives $a_{kp} \equiv 0 \pmod p$ for all $k \ge 1$. Hence $a_j/j \in \What$ for $j < q$, so the truncation $L(t) := \sum_{j < q} (a_j/j)t^j$ lies in $t + t^2\What[[t]]$, and $\exp_{\EE}(u) \equiv L^{-1}(u) \pmod{u^q}$.

Lagrange inversion over $\What$ (with $q - 1 \in \Zp^\times$) gives
\[
[u^{q-1}]F(u) = \frac{1}{q - 1}[t^{q-2}]\!\left(F'(t)\!\left(\frac{t}{L}\right)^{q-1}\right)
= \frac{1}{q - 1}[t^{q-2}]\!\left(F'(t)\frac{L}{t}\left(\frac{t}{L}\right)^q\right).
\]
Modulo $p$, $(t/L)^q \equiv 1 \pmod{t^q}$, because the $q$-th power of a series with constant term $1$ is congruent mod $p$ to a series in $t^q$. Since $q - 1 \equiv -1$,
\[
[u^{q-1}]F(u) \equiv -[t^{q-1}](F' L) = -[t^{q-1}](FL)' + [t^{q-1}](FL') \equiv [t^{q-1}](F\omega) \pmod p.
\]
Here $[t^{q-1}](FL)' = q\,[t^q](FL) \equiv 0$, and $L' \equiv \omega/dt$ in degrees $\le q - 2$. The remaining coefficient $a_q = [t^{q-1}]\omega$ also vanishes mod $p$, because $p \mid q$.
\end{proof}

\subsection{No Exceptional Loss for Theta Components: a Rigorous Cartier Argument}\label{subsec:cartier}

\begin{theorem}[Cartier vanishing for theta components]\label{thm:cartier-vanishing}
Assume $\EE/\OO_K$ is given by a fixed smooth Weierstrass model $y^2 = x^3 + a_2 x^2 + a_4 x + a_6$ \textup{(}$\Delta_{\EE} \in \OO_K^\times$\textup{)} at the odd prime $p \ge 3$, inert in $F$. For every $s \in H^0(\EE, \OO_{\EE}(2[0]))$ put $F_s := t^2 s \in \OO_K[[t]]$. Then, on the special fibre $\bar{E} := \EE_{k_K}$, the Cartier image $\CC(\overline{F_s\omega})$ is a regular differential $\lambda_s\bar{\omega}$ \textup{(}$\lambda_s \in k_K$\textup{)}, and
\[
\CC^2\bigl(\overline{F_s\,\omega}\bigr) = 0.
\]
In particular $[t^{kq-1}](F_s\omega) \in p\OO_K$ for all $k \ge 1$, and $c_p(F_s) \in p\OO_K$. Consequently, for every $n \ge 1$,
\[
v_p\bigl(D^n F_s(0)\bigr) \ge \rho_p(n) = \left\lfloor \frac{np}{p^2 - 1} \right\rfloor,
\]
with no exceptional orders. This applies to $\theta_0 = \alpha t^2(x + \lambda)$, $\theta_2 = \beta t^2$, and $t^2(x + a_2)$.
\end{theorem}

\begin{proof}
Let $\nu := \overline{F_s\omega} \in \Omega^1_{k_K(\bar{E})/k_K}$. By $k_K$-linearity in $s$ and Proposition~\ref{prop:eigenbasis}(1), it suffices to prove the result for $s \in \{1, x\}$. Base-change to an algebraic closure $\bar{k} := \overline{\F}_p$ of the finite (hence perfect) field $k_K$. Since $\bar{E}_{\bar{k}}$ is a smooth projective curve, every meromorphic $1$-form on $\bar{E}_{\bar{k}}$ is closed, so the Cartier operator $\CC : \Omega^1_{\bar{k}(\bar{E})/\bar{k}} \to \Omega^1_{\bar{k}(\bar{E})/\bar{k}}$ is defined on all meromorphic differentials (cf.~\cite[\S10]{Serre}, \cite[\S7.2]{Katz}). It is additive, $p^{-1}$-linear, kills exact differentials, is local (commutes with completion at every closed point $P \in \bar{E}(\bar{k})$), and in any local uniformizer $z$ at $P$ acts on $\widehat{\Omega}^1_{\bar{E}_{\bar{k}}, P}[z^{-1}] = \bar{k}((z))\,dz$ by
\begin{equation}\label{eq:cartier-local}
\CC\!\left(\sum_{n \ge -N} c_n z^n\,dz\right) = \sum_{k \in \Z} c_{kp - 1}^{1/p} z^{k-1}\,dz,
\end{equation}
independently of the choice of uniformizer $z$.

\emph{Step 1: Exact divisor of poles on $\bar{E}_{\bar{k}}$.} Write $f(x) := x^3 + \bar{a}_2 x^2 + \bar{a}_4 x + \bar{a}_6 \in k_K[x]$. Because $\Delta_{\EE} \in \OO_K^\times$ and $p \ge 3$, $f(x)$ is separable with three distinct roots $e_1, e_2, e_3 \in \bar{k}$, giving the three distinct nontrivial $2$-torsion points $T_i := (e_i, 0) \in \bar{E}(\bar{k})$, and $\bar{\omega} = dx/(2y) = dy/f'(x)$ is regular and nowhere vanishing everywhere on $\bar{E}_{\bar{k}}$.
\begin{itemize}[leftmargin=1.8em]
    \item At $O$: $t = -x/y$ is a uniformizer with $\ord_O(x) = -2$ and $\ord_O(y) = -3$, so $\ord_O(t^2) = 2$ and $\ord_O(t^2 x) = 0$. Hence $\nu$ is regular at $O$.
    \item At any $P \in \bar{E}(\bar{k}) \setminus \{O, T_1, T_2, T_3\}$: $x$ is regular and $y(P) \ne 0$, so $t = -x/y$ and $F_s = t^2 s$ are regular at $P$; hence $\nu$ is regular at $P$.
    \item At each nontrivial $2$-torsion point $T_i = (e_i, 0)$ ($i = 1, 2, 3$): since $f'(e_i) \ne 0$ and $2y\,dy = f'(x)\,dx$, the coordinate $z := y$ is a local uniformizer at $T_i$ with $\ord_{T_i}(x - e_i) = 2$. If $e_i \ne 0$, then $x \in \widehat{\OO}_{\bar{E}, T_i}^\times$, so $\ord_{T_i}(t) = -1$ and $\ord_{T_i}(t^2) = \ord_{T_i}(t^2 x) = -2$. If $e_i = 0$, then $\ord_{T_i}(x) = 2$, so $\ord_{T_i}(t) = 1$, $\ord_{T_i}(t^2) = 2$, and $\ord_{T_i}(t^2 x) = 4$, meaning $\nu$ is actually regular at $T_i$.
\end{itemize}
In all cases, $\nu$ is regular outside $\{T_1, T_2, T_3\}$ and has $\ord_{T_i}(\nu) \ge -2$ at each $T_i$.

\emph{Step 2: Local Laurent expansion, residues, and regularity of $\CC(\nu)$ at each $T_i$.} Fix $i \in \{1, 2, 3\}$ and work in the completion $\widehat{\OO}_{\bar{E}_{\bar{k}}, T_i} = \bar{k}[[z]]$ with uniformizer $z = y$. Consider the equation $f(x) - z^2 = 0$ over $\bar{k}[[z^2]]$. Since $f(e_i) = 0$ and $f'(e_i) \ne 0$, Hensel's lemma gives a unique formal solution $x(z) \in e_i + z^2\bar{k}[[z^2]]$ (equivalently, $[-1]^*(z) = -z$ and $[-1]^*(x) = x$ with $p \ne 2$ force $x(z)$ to be an even power series in $z$). Hence $f'(x(z)) \in f'(e_i) + z^2\bar{k}[[z^2]] \subset \bar{k}[[z^2]]^\times$, so
\[
\bar{\omega} = \frac{dz}{f'(x(z))} \in \bar{k}[[z^2]]\,dz, \qquad
t^2 = \frac{x(z)^2}{z^2} \in z^{-2}\bar{k}[[z^2]], \qquad
t^2 x = \frac{x(z)^3}{z^2} \in z^{-2}\bar{k}[[z^2]].
\]
Consequently, for both $s = 1$ and $s = x$, the Laurent expansion of $\nu = \overline{F_s\omega}$ at $T_i$ contains only even powers of $z$:
\[
\nu = \left(c_{-2} z^{-2} + \sum_{m=0}^{\infty} c_{2m} z^{2m}\right)\,dz \in z^{-2}\bar{k}[[z^2]]\,dz.
\]
Two properties follow immediately:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The residue vanishes: $c_{-1} = \res_{T_i}(\nu) = 0$ (matching $[-1]^*\nu = -\nu$ at the $[-1]$-fixed point $T_i$ for $p \ne 2$).
    \item For every integer $k \le 0$ in~\eqref{eq:cartier-local}: when $k = 0$, $kp - 1 = -1$ and $c_{-1} = 0$; when $k \le -1$, $kp - 1 \le -p - 1 \le -4 < -2$ (as $p \ge 3$), so $c_{kp-1} = 0$. (Equivalently, the entire principal part $c_{-2} z^{-2}\,dz = d(-c_{-2} z^{-1})$ is exact for $p \ge 3$ and hence annihilated by $\CC$.)
\end{enumerate}
Thus~\eqref{eq:cartier-local} yields $\CC(\nu) = \sum_{k \ge 1} c_{kp-1}^{1/p} z^{k-1}\,dz \in \bar{k}[[z]]\,dz$, which is regular at $T_i$. Since $\nu$ is regular outside $\{T_1, T_2, T_3\}$ and $\CC$ preserves regularity at regular points, $\CC(\nu)$ is regular everywhere on $\bar{E}_{\bar{k}}$: $\CC(\nu) \in H^0(\bar{E}_{\bar{k}}, \Omega^1_{\bar{E}_{\bar{k}}/\bar{k}}) = \bar{k}\cdot\bar{\omega}$. Because $\nu$ and $\bar{\omega}$ are defined over the perfect field $k_K$ and $\CC$ commutes with base change to $\bar{k}$, we have $\CC(\nu) = \lambda_s\bar{\omega}$ with $\lambda_s \in k_K$.

\emph{Step 3: Second iterate and ramp divisibility.} Because $\bar{E}$ is supersingular ($h = 2$), its Hasse invariant vanishes, i.e., $\CC(\bar{\omega}) = 0$. Therefore $\CC^2(\nu) = \lambda_s^{1/p}\CC(\bar{\omega}) = 0$. In the local uniformizer $t$ at $O$, iterating~\eqref{eq:cartier-local} twice gives $\CC^2\bigl(\sum_{j \ge 0} b_j t^j\,dt\bigr) = \sum_{k \ge 1} b_{kq-1}^{1/q} t^{k-1}\,dt = 0$, so $b_{kq-1} = 0$ in $k_K$ for all $k \ge 1$. Thus $[t^{kq-1}](F_s\omega) \in p\OO_K$ for all $k \ge 1$ and $c_p(F_s) \in p\OO_K$. By Lemma~\ref{lem:lagrange-modp} and Theorem~\ref{thm:ramp-div}(3), $g_{q-1} \in p\What$, and Theorem~\ref{thm:ramp-div}(1),(2) yield $v_p(D^n F_s(0)) \ge \rho_p(n)$ for all $n \ge 1$.
\end{proof}

\begin{remark}[Odd series and the lemniscate]\label{rem:lemniscate}
If $F(-t) = -F(t)$, then $[-1]$-equivariance of $\psi$ forces $G = F \circ \psi$ to be odd, so $g_{q-1} = 0$ and $v_p(D^n F(0)) \ge \rho_p(n)$ for all $n \ge 1$ directly from Theorem~\ref{thm:ramp-div}. Applied to the formal group of $y^2 = 1 - x^4$ at $(0, 1)$ ($\CM$ by $\Z[i]$), this yields $p^{\lfloor ap/(p^2-1)\rfloor} \mid \operatorname{sl}^{(a)}(0)$ for all $p \equiv 3 \pmod 4$~\cite{Alpoge} (verified numerically in \S\ref{subsec:contact-num}).
\end{remark}

\subsection{Exact Ramp Valuations and the \texorpdfstring{$p$}{p}-Uniform Slope Theorem}\label{subsec:p-uniform}

Assume now that $\EE : y^2 = x^3 + Ax + B$ ($\Delta_{\EE} \in \OO_K^\times$) is our fixed smooth short Weierstrass model, as in Proposition~\ref{prop:generic} (always available for $h = 2$). Let $d_0 \in \{4, 6\}$ be as there, and put $\bar{\theta}_0 := t^2 x$ (note $a_2 = 0$) and $\bar{\theta}_2 := t^2$. Define the \emph{ordinary jet vectors}
\[
\widehat{\mathbf{w}}_n := \bigl(D^n\bar{\theta}_0(0),\, D^n\bar{\theta}_2(0)\bigr) = n!\,\mathbf{w}_n \in \OO_K^2,
\]
which are the coordinates of $\iota_\infty(D^n)$ in the basis $\{\tilde{e}_0, \tilde{e}_2\}$ of $\HdR$ from Lemma~\ref{lem:det-formula}(1), for $\alpha, \beta \in \OO_K^\times$.

\begin{proposition}[Exact ramp valuations on two residue classes]\label{prop:exact-ramp}
For all $r_1, r_2 \ge 0$, with $n_1 = d_0 + r_1(q - 1)$ and $n_2 = 2 + r_2(q - 1)$:
\begin{enumerate}
    \item $v_p\bigl(D^{n_1}\bar{\theta}_0(0)\bigr) = \rho_p(n_1) = r_1 p + v_p(d_0!)$ and $v_p\bigl(D^{n_2}\bar{\theta}_2(0)\bigr) = \rho_p(n_2) = r_2 p$;
    \item $v_p\bigl(D^{n_1}\bar{\theta}_2(0)\bigr) \ge \rho_p(n_1)$ and $v_p\bigl(D^{n_2}\bar{\theta}_0(0)\bigr) \ge \rho_p(n_2) + 1$;
    \item $v_p\det(\widehat{\mathbf{w}}_{n_1}, \widehat{\mathbf{w}}_{n_2}) = \rho_p(n_1) + \rho_p(n_2)$.
\end{enumerate}
All three statements are exact and contain no digit sums. Here $v_p(d_0!) = 1$ for $(p, d_0) \in \{(3, 4), (5, 6)\}$, and $v_p(d_0!) = 0$ otherwise. The case $d_0 = 6$ forces $p \ge 5$: at $p = 3$, $3 \mid A$ together with good reduction is impossible.
\end{proposition}

\begin{proof}
Add $v_p(n_i!)$ to the divided-power valuations of Proposition~\ref{prop:generic}(1)--(3). By Lemma~\ref{lem:ramp-elem}(2) with $d \in \{2, d_0\}$ (note $d_0 \le 6 \le q - 2$),
\[
v_p(n!) - r + \frac{s_p(n) - s_p(d)}{p - 1} = v_p(n!) - \kappa_p(n) = \rho_p(n) \qquad \bigl(n = d + r(q - 1)\bigr),
\]
so Proposition~\ref{prop:generic}(1) becomes~(1), and adding the same quantities to both sides of Proposition~\ref{prop:generic}(2),(3) gives~(2),(3). The values of $v_p(d_0!)$ are elementary.
\end{proof}

\begin{definition}[Ramp-normalized jet lattice]\label{def:ramp-lattice}
For a set $\NN \subseteq \Z_{\ge 0}$ of orders, put
\[
\widehat{\JJ}_{\NN}^{\natural} := \sum_{n \in \NN} \OO_K \cdot p^{-\rho_p(n)}\,\iota_\infty(D^n) \subset \HdR \otimes_{\OO_K} K.
\]
\end{definition}

\begin{theorem}[$p$-uniform slope theorem in ordinary normalization]\label{thm:p-uniform}
Let $h = 2$ and $\alpha, \beta \in \OO_K^\times$.
\begin{enumerate}
    \item \textup{(Integrality.)} $\widehat{\JJ}_{\NN}^{\natural} \subseteq \HdR$ for every $\NN$.
    \item \textup{(Exact spanning on windows.)} If $\NN$ contains an order $\equiv d_0$ and an order $\equiv 2 \pmod{q - 1}$, then $\widehat{\JJ}_{\NN}^{\natural} = \HdR$. In particular $\dist(\widehat{\JJ}_{\NN}^{\natural}, \HdR) = 0$ for $\NN = \{0, \dots, m\}$ with $m \ge d_0$, and for every window $\NN$ of $q - 1$ consecutive non-negative orders, however large.
    \item \textup{(Universal sandwich for the divided-power distance.)} For $m \ge d_0$,
    \[
    \dist(\JJ_{\theta,m}^{\dR}, \HdR) = \max_{0 \le n_1 < n_2 \le m} \Bigl(\kappa_p(n_1) + \kappa_p(n_2) - \epsilon_p(n_1, n_2)\Bigr),
    \]
    where $\epsilon_p(n_1, n_2) := v_p\det\bigl(p^{-\rho_p(n_1)}\widehat{\mathbf{w}}_{n_1},\, p^{-\rho_p(n_2)}\widehat{\mathbf{w}}_{n_2}\bigr) \in \Z_{\ge 0} \cup \{\infty\}$, and $\epsilon_p = 0$ on all pairs $(n_1, n_2) \equiv (d_0, 2) \pmod{q - 1}$. Hence
    \[
    \Lp(m) \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \Up(m), \qquad
    \begin{aligned}
    \Up(m) &:= \max_{0 \le n_1 < n_2 \le m} \bigl(\kappa_p(n_1) + \kappa_p(n_2)\bigr), \\
    \Lp(m) &:= \max_{\substack{n_1 \equiv d_0,\, n_2 \equiv 2 \pmod{q-1} \\ n_1, n_2 \le m}} \bigl(\kappa_p(n_1) + \kappa_p(n_2)\bigr).
    \end{aligned}
    \]
    Both bounds depend only on $(p, m, d_0)$, not on $\EE, \lambda, \alpha$ or $\beta$.
    \item \textup{(Recovery of Theorem~\ref{thm:main}(3).)} By Lemma~\ref{lem:ramp-elem}\textup{(2)}, $\Up(m) < \frac{2m}{q - 1} + 2$, and $\Lp(m)$ is exactly the quantity bounded below in the proof of Proposition~\ref{prop:generic}\textup{(4)}. Hence
    \[
    \frac{2m}{q - 1} - 2\lfloor \log_p m \rfloor - 6 \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \min\!\left(\Up(m),\, \frac{2m}{q - 1}\right).
    \]
    The entire $O(\log m)$ term of Theorem~\ref{thm:main}\textup{(3)} is the universal digit-sum function $\kappa_p$; the curve enters only through $\epsilon_p \ge 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Both coordinates of $p^{-\rho_p(n)}\widehat{\mathbf{w}}_n$ lie in $\OO_K$ by Theorem~\ref{thm:cartier-vanishing}, and $\{\tilde{e}_0, \tilde{e}_2\}$ is an $\OO_K$-basis of $\HdR$ (Lemma~\ref{lem:det-formula}(1)).

(2) By Proposition~\ref{prop:exact-ramp}(3), the two normalized vectors at orders $n_1 \equiv d_0$, $n_2 \equiv 2$ have unit determinant, so they span $\HdR$, and~(1) gives the reverse inclusion. Any $q - 1$ consecutive non-negative integers contain one representative of each class mod $q - 1$. A non-negative representative of the class of $d \in \{2, d_0\}$ is $\ge d$, because $d < q - 1$, so it has the form $d + r(q - 1)$ with $r \ge 0$.

(3) By Lemma~\ref{lem:det-formula}(2) and $\widehat{\mathbf{w}}_n = n!\,\mathbf{w}_n$,
\[
\dist(\JJ_{\theta,m}^{\dR}, \HdR) = -\min_{n_1 < n_2} v_p\det(\mathbf{w}_{n_1}, \mathbf{w}_{n_2}) = \max_{n_1 < n_2} \Bigl(v_p(n_1!) + v_p(n_2!) - v_p\det(\widehat{\mathbf{w}}_{n_1}, \widehat{\mathbf{w}}_{n_2})\Bigr).
\]
Now insert $v_p\det(\widehat{\mathbf{w}}_{n_1}, \widehat{\mathbf{w}}_{n_2}) = \rho_p(n_1) + \rho_p(n_2) + \epsilon_p(n_1, n_2)$. We have $\epsilon_p \ge 0$ by~(1), and $\epsilon_p = 0$ on class pairs by Proposition~\ref{prop:exact-ramp}(3). Dropping $\epsilon_p$ gives $\Up$, and restricting to class pairs gives $\Lp$.

(4) From $s_p(n) \ge 1$ and $\{\cdot\} < 1$ we get $\kappa_p(n) < n/(q - 1) + 1 - 1/(p - 1)$. On class pairs, Lemma~\ref{lem:ramp-elem}(2) gives $\kappa_p(n_1) + \kappa_p(n_2) = r_1 + r_2 - \frac{s_p(n_1) - s_p(d_0)}{p - 1} - \frac{s_p(n_2) - 2}{p - 1}$, which is the right-hand side of Proposition~\ref{prop:generic}(3) with the sign reversed; its lower bound is the computation in the proof of Proposition~\ref{prop:generic}(4). The bound $2m/(q - 1)$ is Theorem~\ref{thm:main}(2).
\end{proof}

\begin{remark}[Why the ordinary structure, and not a $p$-adic Gaussian weight]\label{rem:gaussian-weight}
One could give $D^{[n]}$ a $p$-adic weight $|n!|_p^{-1/2}$, the $p$-adic analogue of the archimedean Gaussian norm $\|z^n\|^2 = n!$. The corresponding defect would be $\frac{1}{2}v_p(n!) - \rho_p(n) = -\frac{n}{2(p+1)} - \frac{s_p(n)}{2(p-1)} + O(1)$, which still contains half of the digit sum. The integral structure for which the per-prime error is $O(1)$ is therefore the ordinary one, $\bigoplus \OO_K D^n$: the algebraic integers $D^n\theta(0)$ themselves. The Gaussian norm belongs at the archimedean places, as in \S\ref{subsec:global-ramp}. This is the convention of size-versus-divisibility arguments: integrality at finite places, Gaussian length at infinite places.
\end{remark}

\subsection{The Global Ramp Integer and Gaussian Bookkeeping}\label{subsec:global-ramp}

Let $K$ be a number field containing $F$, and let $E/K$ have complex multiplication by $\OO_c$ and a fixed integral short Weierstrass model $y^2 = x^3 + Ax + B$, $A, B \in \OO_K$. Let $\PP_E$ be the set of primes $p \ge 3$ that are inert in $F$, unramified in $K$, prime to $c\,d_F$, and such that the model has good reduction at every $v \mid p$. Put
\[
N_n := \prod_{p \in \PP_E} p^{\rho_p(n)} \in \Z_{\ge 1} \qquad \bigl(\rho_p(n) \ge 1 \Longleftrightarrow p \le n\bigr),
\]
\[
\widehat{\mathbf{w}}_n := \bigl(D^n(t^2 x)(0),\, D^n(t^2)(0)\bigr) \in \OO_K^2, \qquad
\Delta(n_1, n_2) := \det(\widehat{\mathbf{w}}_{n_1}, \widehat{\mathbf{w}}_{n_2}) \in \OO_K.
\]
(The derivation $D$ preserves $\OO_K[[t]]$, so these are integral.)

\begin{theorem}[Global ramp divisibility]\label{thm:global-ramp}
For every $n \ge 1$, the rational integer $N_n$ divides both coordinates of $\widehat{\mathbf{w}}_n$ in $\OO_K$, and $N_{n_1} N_{n_2} \mid \Delta(n_1, n_2)$. The $\OO_K$-module $\widehat{J}_m^{\glob} := \sum_{n \le m} \OO_K\, N_n^{-1}\widehat{\mathbf{w}}_n$ satisfies
\[
\OO_K \oplus 2\OO_K \subseteq \widehat{J}_m^{\glob} \subseteq \OO_K^2 \qquad (m \ge 2),
\]
so $\widehat{J}_m^{\glob} \otimes \OO_{K,v} = \OO_{K,v}^2$ at every place $v \nmid 2$, simultaneously for all inert, split and bad primes.
\end{theorem}

\begin{proof}
At $v \mid p \in \PP_E$ apply Theorem~\ref{thm:cartier-vanishing} over the completion. At all other finite places $N_n$ is a unit and $\widehat{\mathbf{w}}_n$ is integral. For the lower inclusion, $N_0 = N_2 = 1$ (since $\rho_p(2) = 0$ for $p \ge 3$), $\widehat{\mathbf{w}}_0 = (1, 0)$, and $\widehat{\mathbf{w}}_2 = (0, 2)$, because $t^2 x = 1 + O(t^4)$, $t^2 = u^2 + O(u^4)$ and $t$ is odd in $u$.
\end{proof}

\begin{proposition}[Ramp integer versus Gaussian normalization]\label{prop:ramp-gaussian}
Put
\[
S_E(n) := \sum_{\substack{p \in \PP_E \\ p \le n}} \frac{p\log p}{p^2 - 1}, \qquad
\vartheta_E(n) := \sum_{\substack{p \in \PP_E \\ p \le n}} \log p.
\]
Then for all $n \ge 1$,
\[
n\,S_E(n) - \vartheta_E(n) \le \log N_n \le n\,S_E(n),
\]
so the error is at most $\log p$ per prime and at most $\vartheta(n) < 1.01624\,n$ in total. Moreover $S_E(n) = \frac{1}{2}\log n + O_E(1)$, and therefore
\[
\log N_n = \frac{1}{2}\log n! + O_E(n).
\]
\end{proposition}

\begin{proof}
For $p \le n$ we have $np/(p^2 - 1) - 1 < \rho_p(n) \le np/(p^2 - 1)$, and $\rho_p(n) = 0$ for $p > n$. Summing gives the two-sided bound, and Rosser--Schoenfeld~\cite[Theorem~9]{RS62} gives $\vartheta(n) < 1.01624\,n$. For the asymptotic, note that $\frac{p\log p}{p^2 - 1} - \frac{\log p}{p} = \frac{\log p}{p(p^2 - 1)}$ is summable and $\PP_E$ differs from the set of primes inert in $F$ ($\chi_F(p) = -1$) by a finite set, where $\chi_F$ is the primitive quadratic Dirichlet character of modulus $q_F := |d_F|$. We prove $\sum_{p \le n} \chi_F(p)\frac{\log p}{p} = O_F(1)$ directly from $L(1, \chi_F) \ne 0$, periodicity of $\chi_F$, and Chebyshev's bound $\psi(n) := \sum_{d \le n}\Lambda(d) = O(n)$: put $S(t) := \sum_{m \le t}\chi_F(m)$, so $|S(t)| \le q_F$ for all $t \ge 0$. By Abel summation, for every $y \ge 1$,
\[
\left|\sum_{k > y}\frac{\chi_F(k)}{k}\right| = \left|-\frac{S(y)}{y} + \int_y^{\infty}\frac{S(t)}{t^2}\,dt\right| \le \frac{2q_F}{y},
\qquad\text{so}\qquad
\sum_{k \le y}\frac{\chi_F(k)}{k} = L(1, \chi_F) + O_F\!\left(\frac{1}{y}\right).
\]
Likewise, since $(\log t)/t$ has integrable derivative $(1 - \log t)/t^2$ on $[3, \infty)$, partial summation gives $\sum_{m \le n} \frac{\chi_F(m)\log m}{m} = O_F(1)$ uniformly in $n \ge 1$. Substituting $\log m = \sum_{d \mid m}\Lambda(d)$ and using complete multiplicativity of $\chi_F$,
\[
\sum_{m \le n}\frac{\chi_F(m)\log m}{m}
= \sum_{d \le n}\frac{\chi_F(d)\Lambda(d)}{d}\sum_{k \le n/d}\frac{\chi_F(k)}{k}
= L(1, \chi_F)\sum_{d \le n}\frac{\chi_F(d)\Lambda(d)}{d} + O_F\!\left(\frac{1}{n}\sum_{d \le n}\Lambda(d)\right).
\]
By Chebyshev's bound $\psi(n) = O(n)$, the error term is $O_F(1)$. Because the left-hand side is $O_F(1)$ and $L(1, \chi_F) \ne 0$ (Dirichlet's theorem), dividing by $L(1, \chi_F)$ gives $\sum_{d \le n} \frac{\chi_F(d)\Lambda(d)}{d} = O_F(1)$. Subtracting the convergent prime-power sum $\sum_{p, k \ge 2}\frac{\log p}{p^k} = \sum_p \frac{\log p}{p(p - 1)} < \infty$ yields $\sum_{p \le n}\chi_F(p)\frac{\log p}{p} = O_F(1)$. Combining this with Mertens's first theorem $\sum_{p \le n}\frac{\log p}{p} = \log n + O(1)$ via $\mathbf{1}_{\chi_F(p)=-1} = \frac{1 - \chi_F(p)}{2}$ (for $p \nmid d_F$) gives
\[
\sum_{\substack{p \le n \\ \chi_F(p)=-1}}\frac{\log p}{p} = \frac{1}{2}\log n + O_F(1).
\]
Hence $S_E(n) = \frac{1}{2}\log n + O_E(1)$, and Stirling's formula $\frac{1}{2}\log n! = \frac{n}{2}\log n + O(n)$ yields $\log N_n = \frac{1}{2}\log n! + O_E(n)$.
\end{proof}

\begin{corollary}[Chebyshev-type inequality in Gaussian normalization]\label{cor:chebyshev-gaussian}
For each embedding $\sigma : K \hookrightarrow \C$, let $\|\sigma\widehat{\mathbf{w}}_n\|_G := |\sigma\widehat{\mathbf{w}}_n|/\sqrt{n!}$ be the Gaussian length \textup{(}Euclidean norm of the coordinate pair divided by $\sqrt{n!}$\textup{)}, and put $\bar{g}(n) := \frac{1}{[K:\Q]}\sum_\sigma \log \|\sigma\widehat{\mathbf{w}}_n\|_G$. If $\Delta(n_1, n_2) \ne 0$, then
\[
\log N_{n_1} + \log N_{n_2} \le \frac{\log |N_{K/\Q}\Delta(n_1, n_2)|}{[K : \Q]} \le \frac{1}{2}\log(n_1!\,n_2!) + \bar{g}(n_1) + \bar{g}(n_2).
\]
Consequently $\bar{g}(n_1) + \bar{g}(n_2) \ge -O_E(n_1 + n_2)$. Pairs with $\Delta \ne 0$ exist in every residue configuration of Proposition~\ref{prop:exact-ramp}, for any single $p \in \PP_E$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:global-ramp}, $\Delta/(N_{n_1} N_{n_2}) \in \OO_K \setminus \{0\}$, so its norm is a nonzero integer, and $\log |N_{K/\Q}\Delta| = \sum_\sigma \log |\sigma\Delta|$. Hadamard's inequality gives
\[
|\sigma\Delta| \le |\sigma\widehat{\mathbf{w}}_{n_1}|\,|\sigma\widehat{\mathbf{w}}_{n_2}| = \sqrt{n_1!\,n_2!}\,\|\sigma\widehat{\mathbf{w}}_{n_1}\|_G\,\|\sigma\widehat{\mathbf{w}}_{n_2}\|_G.
\]
The consequence follows from Proposition~\ref{prop:ramp-gaussian}. Non-vanishing holds because Proposition~\ref{prop:exact-ramp}(3) gives $v_p(\Delta) < \infty$.
\end{proof}

\begin{remark}[Finite-versus-archimedean Gaussian gap]\label{rem:ramp-scope}
Proposition~\ref{prop:ramp-gaussian} shows that $\log N_n$ matches the Gaussian normalization $\frac{1}{2}\log n!$ at leading order $\frac{n}{2}\log n$, whereas Cauchy's archimedean estimate on $F_s = t^2 s$ (which has poles at $E[2] \setminus \{O\}$) gives $\bar{g}(n) \le \frac{1}{2}\log n! + O(n)$, leaving a $\frac{1}{2}\log n!$ gap for a single $2 \times 2$ determinant (closed in~\cite{Alpoge,RZhang} only via growing multi-vector Gram determinants and theta-lift chains; see \S\ref{subsec:gaussian-gap}).
\end{remark}

\section{Frobenius-Contact Geometry, Ordinary--Supersingular Symmetry, and Adelic Evaluation}\label{sec:contact}

Theorem~\ref{thm:p-uniform}(3) splits $\dist(\JJ_{\theta,m}^{\dR}, \HdR)$ at inert primes into $\kappa_p(n_1) + \kappa_p(n_2) - \epsilon_p(n_1, n_2)$ while controlling $\epsilon_p$ only on $(d_0, 2) \pmod{q - 1}$. We now prove the full \emph{Unified Frobenius-Contact Theorem} (Theorem~\ref{thm:intro-contact}) across both heights $h = 2$ (\S\S\ref{subsec:proj-contact}--\ref{subsec:theta-no-drift}, via Frobenius-adapted Lubin--Tate coordinates) and $h = 1$ (\S\ref{subsec:h1-contact}, via Serre--Tate coordinates and Katz's $\theta$-operator~\cite{Katz73}; cf.~\cite{LeBlanc} for heuristic motivation regarding Frobenius monomial weights), and then extend the framework to higher-rank Fitting-ideal contact and an adelic evaluation determinant criterion (\S\ref{subsec:gaussian-gap}).

\medskip
\noindent\textbf{Standing assumptions ($h = 2$).} Keep the inert-prime setup of \S\ref{sec:ramp} ($p \ge 3$ inert in $F$, $q = p^2$, $\OO_K = W(k_K)$, $\EE : y^2 = x^3 + Ax + B$, $\bar{\theta}_0 = t^2 x$, $\bar{\theta}_2 = t^2$, $\widehat{\mathbf{w}}_n = (D^n\bar{\theta}_0(0), D^n\bar{\theta}_2(0)) \in \OO_K^2$, $\widehat{\mathbf{w}}_n = 0$ for odd $n$). For $N \ge 0$, set $u(N) := N!\, p^{-v_p(N!)} \bmod p \in \Fp^\times$, $\mathbf{v}_n := p^{-\rho_p(n)}\widehat{\mathbf{w}}_n \in \OO_K^2$ (Theorem~\ref{thm:cartier-vanishing}), and $\overline{\mathbf{v}}_n := \mathbf{v}_n \bmod p \in k_K^2$ ($\overline{\mathbf{v}}_0 = (1, 0)$).

\subsection{Projective Contact Reformulation}\label{subsec:proj-contact}

\begin{definition}[Content and projective section]\label{def:proj-section}
For $n \ge 0$ with $\widehat{\mathbf{w}}_n \ne 0$, put $c_{p,n} := \min_i v_p(\mathbf{v}_{n,i}) \ge 0$ and $\mathbf{u}_n := p^{-c_{p,n}}\mathbf{v}_n \in \OO_K^2$. Then $\mathbf{u}_n$ is primitive over $\OO_K$, and defines a section
\[
s_n = [u_{n,1} : u_{n,2}] \in \PPproj^1(\OO_K) = \PPproj^1_{\OO_K}(\Spec \OO_K)
\]
with reduction $\bar{s}_n \in \PPproj^1(k_K)$. For two sections $s, s'$ of $\PPproj^1_{\OO_K} \to \Spec \OO_K$ given by primitive vectors $\mathbf{u}, \mathbf{u}' \in \OO_K^2$, the local intersection number is $i_p(s, s') := \length_{\OO_K}\bigl(\OO_K/(\det(\mathbf{u}, \mathbf{u}'))\bigr) = v_p\det(\mathbf{u}, \mathbf{u}')$, the length of the scheme-theoretic intersection of the two sections. It does not depend on the choice of primitive representatives.
\end{definition}

\begin{proposition}[Determinant valuation as projective contact]\label{prop:proj-contact}
For $n_1, n_2$ with $\widehat{\mathbf{w}}_{n_1}, \widehat{\mathbf{w}}_{n_2} \ne 0$,
\[
\epsilon_p(n_1, n_2) = c_{p,n_1} + c_{p,n_2} + i_p(s_{n_1}, s_{n_2}),
\]
and $i_p(s_{n_1}, s_{n_2}) = 0$ if and only if $\bar{s}_{n_1} \ne \bar{s}_{n_2}$ in $\PPproj^1(k_K)$. Consequently, for $\alpha, \beta \in \OO_K^\times$ and $m \ge d_0$,
\[
\dist(\JJ_{\theta,m}^{\dR}, \HdR) = \max_{0 \le n_1 < n_2 \le m}\!\Bigl(\underbrace{\kappa_p(n_1) + \kappa_p(n_2)}_{\text{digit-sum defect}} - \underbrace{\bigl(c_{p,n_1} + c_{p,n_2} + i_p(s_{n_1}, s_{n_2})\bigr)}_{\text{projective contact penalty}}\Bigr),
\]
with the convention that a zero determinant contributes $+\infty$ to the contact penalty.
\end{proposition}

\begin{proof}
By bilinearity, $\det(\mathbf{v}_{n_1}, \mathbf{v}_{n_2}) = p^{c_{p,n_1}+c_{p,n_2}}\det(\mathbf{u}_{n_1}, \mathbf{u}_{n_2})$. The intersection of the sections $[u_1 : u_2]$ and $[u'_1 : u'_2]$ is cut out in an affine chart containing both reductions by the single equation $u_1 u'_2 - u_2 u'_1 = 0$ (up to a unit in $\OO_K^\times$), so its length is $v_p\det(\mathbf{u}, \mathbf{u}')$; this vanishes precisely when $\det(\overline{\mathbf{u}}, \overline{\mathbf{u}}') \ne 0$ in $k_K$, i.e.\ when $\bar{s}_{n_1} \ne \bar{s}_{n_2}$ in $\PPproj^1(k_K)$. The distance formula is Theorem~\ref{thm:p-uniform}(3).
\end{proof}

In this language Proposition~\ref{prop:exact-ramp}(3) says: for $n_1 \equiv d_0$, $n_2 \equiv 2 \pmod{q - 1}$ the sections have content zero and do not meet on the special fibre. The question is which other pairs avoid contact. As it stands, Proposition~\ref{prop:proj-contact} is only a reformulation; the content of this section is the exact computation of $\overline{\mathbf{v}}_n \in k_K^2$ and $\bar{s}_n \in \PPproj^1(k_K)$ for every $n$.

\subsection{The Frobenius-Adapted Coordinate, \texorpdfstring{$\mu_{q-1}$}{mu(q-1)}-Weights, and Contact Weights}\label{subsec:frob-coord}

\begin{lemma}[Frobenius-adapted coordinate]\label{lem:frob-coord}
Let $X$ be the coordinate of the Lubin--Tate formal $E_0$-module $\FF_2$ attached to $f(X) = -pX + X^q$ \textup{(}$E_0 = W(\F_{p^2})$\textup{)}, with logarithm $\lambda_f = e_f^{-1}$.
\begin{enumerate}
    \item $[-p]_{\FF_2}(X) = -pX + X^q$, and $[\zeta]_{\FF_2}(X) = \iota_0(\zeta)X$ for every Teichm\"uller root of unity $\zeta \in \mu_{q-1}(E_0)$. Consequently, pullback under $\Delta := \mu_{q-1}(E_0)$ decomposes $\What[[X]]$ into character-weight spaces indexed by $\Z/(q - 1)$:
    \[
    \What[[X]] = \widehat{\bigoplus_{k \in \Z/(q-1)}} \What[[X]]_k, \qquad
    \What[[X]]_k = \left\{\sum_{M \equiv k \pmod{q-1}} g_M X^M\right\}.
    \]
    \textup{(}This is a representation of the finite group of local CM units on the formal coordinate algebra; it is not, by itself, the full Galois representation $T_p(E)$.\textup{)}
    \item $\lambda'_f(X) \equiv 1 \pmod p$. Hence $\psi^*\omega = \eta^{-1}\lambda'_f(X)\,dX \equiv \eta^{-1}\,dX \pmod{p\What[[X]]\,dX}$.
    \item Let $\bar{c} \in k_K^\times$ be the leading coefficient of $[-p]$ on the formal group of the special fibre $\bar{E}/k_K$,
    \[
    [-p]_{\bar{E}}(t) = \bar{c}\,t^q + O(t^{q+1}) \in k_K[[t]].
    \]
    Then $\bar{\eta}^{q-1} = \bar{c} \in k_K^\times \subset \overline{\F}_p^\times$. If $\EE$ is the base change of a curve $E_0$ over $\Zp$ whose reduction has trace of Frobenius $a_p = 0$ \textup{(}automatic for $p \ge 5$ by the Hasse bound, and for curves over $\Q$ with CM by Deuring's theorem\textup{)}, then $\bar{c} = 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first two formulas are the defining properties of the Lubin--Tate module $\FF_2$ attached to $f(X) = -pX + X^q$~\cite{LT}; since $f(\iota_0(\zeta)X) = \iota_0(\zeta)f(X)$ for $\zeta^{q-1} = 1$, uniqueness in Lubin--Tate theory gives $[\zeta]_{\FF_2}(X) = \iota_0(\zeta)X$, and the weight decomposition follows immediately from $[\zeta]^* X^M = \iota_0(\zeta)^M X^M$.

(2) Put $f^{(0)} = X$ and $f^{(i+1)} = f \circ f^{(i)}$. Then $\lambda_f = \lim_i (-p)^{-i} f^{(i)}$, and by the chain rule
\[
\frac{d}{dX}\frac{f^{(i)}(X)}{(-p)^i} = \prod_{j < i} \frac{f'(f^{(j)}(X))}{-p} = \prod_{j < i}\left(1 + \frac{q}{-p} f^{(j)}(X)^{q-1}\right) = \prod_{j < i}\bigl(1 - p\, f^{(j)}(X)^{q-1}\bigr) \equiv 1 \pmod p.
\]
Passing to the limit gives $\lambda'_f \equiv 1 \pmod p$. From Proposition~\ref{prop:lt-iso}(1), $\log_{\EE}(\psi(X)) = \eta^{-1}\lambda_f(X)$, whence $\psi^*\omega = \eta^{-1}\lambda'_f(X)\,dX$.

(3) Since $\EE$ and $t = -x/y$ are defined over $\OO_K$, $[-p]_{\bar{E}}(t)$ lies in $k_K[[t]]$, and height $2$ implies $[-p]_{\bar{E}}(t) = \bar{c}\,t^q + O(t^{q+1})$ with $\bar{c} \in k_K^\times$. By CM compatibility of $\psi$ (Proposition~\ref{prop:lt-iso}(1)), $\psi \circ [-p]_{\FF_2} = [-p]_{\widehat{\EE}} \circ \psi$. Reducing modulo $p$ and using~(1) gives $\bar{\psi}(X^q) = [-p]_{\bar{E}}(\bar{\psi}(X))$. The left side is $\bar{\psi}_1 X^q + O(X^{q+1})$ and the right side is $\bar{c}\,\bar{\psi}_1^q X^q + O(X^{q+1})$. Hence $\bar{c} = \bar{\psi}_1^{1-q} = \bar{\eta}^{q-1}$ in $\overline{\F}_p^\times$. If $\EE$ comes from $E_0/\Zp$ with $a_p = 0$, its reduction has Frobenius endomorphism $\pi$ with $\pi(t) = t^p$ in the $\Fp$-rational parameter $t$ and $\pi^2 - a_p \pi + p = 0$, i.e.\ $\pi^2 = -p$, so $[-p]_{\bar{E}}(t) = t^q$ and $\bar{c} = 1$.
\end{proof}

\begin{definition}[Contact weight]\label{def:contact-weight}
For $n \ge 1$ write $np = \rho_p(n)(q - 1) + R_n$ with $0 \le R_n < q - 1$. For $M \ge 1$ with $M \equiv n \pmod{q - 1}$ put
\[
\tau_n(M) := \frac{\varphi_p(M) + R_n}{q - 1} = \frac{np + \varphi_p(M)}{q - 1} - \rho_p(n), \qquad \varphi_p(M) = M - (p + 1)s_p(M).
\]
We call $\tau_n(M)$ the \emph{contact weight} of the monomial $X^M$ at order $n$: it is the guaranteed excess of $v_p$ of the $X^M$-contribution to $D^n F(0)$ over the ramp $\rho_p(n)$.
\end{definition}

Write $n \equiv k \pmod{q - 1}$ with $k \in \{1, \dots, q - 1\}$ and $k = a + bp$ ($0 \le a, b \le p - 1$) when $k \le q - 2$. Then $R_n$ depends only on $k$: $R_n = ap + b$ for $k \le q - 2$ (proof of Lemma~\ref{lem:ramp-elem}(1)) and $R_n = 0$ for $k = q - 1$.

\begin{lemma}[Contact weights and the active set]\label{lem:active-set}
Let $n \equiv k \pmod{q - 1}$ as above and $M \equiv n \pmod{q - 1}$.
\begin{enumerate}
    \item $\tau_n(M) \in \Z$, $\tau_n(M) \ge -1$, and $\tau_n(M) = -1$ if and only if $k = q - 1$ and $M = q - 1$.
    \item $v_p\bigl(n!\,[u^n]e_f(u)^M\bigr) \ge \rho_p(n) + \tau_n(M)$.
    \item The \emph{active set} $\mathcal{A}(k) := \{M : \tau_n(M) = 0\}$ is
    \[
    \mathcal{A}(k) =
    \begin{cases}
    \{k\}, & 2 \le k \le q - 2,\; p \nmid k, \\
    \{k,\, k + q - 1\}, & k = bp,\; 1 \le b \le p - 1, \\
    \{1,\, 2q - 1\}, & k = 1, \\
    \{2q - 2\}, & k = q - 1.
    \end{cases}
    \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $M = \sum_i c_i p^i$ and let $E_M := \sum_{i\text{ even}} c_i$, $O_M := \sum_{i\text{ odd}} c_i$. As $p^2 \equiv 1 \pmod{q - 1}$, $M \equiv E_M + pO_M$, and $\varphi_p(M) = M - (p + 1)(E_M + O_M) \equiv -pE_M - O_M \equiv -p(E_M + pO_M) \equiv -pM \equiv -pn \equiv -R_n \pmod{q - 1}$. So $\tau_n(M) \in \Z$. By Lemma~\ref{lem:ramp-elem}(3), $\varphi_p(M) \ge -(q - 1)$ with equality only for $M = q - 1$; since $0 \le R_n < q - 1$, $\tau_n(M) > -1$ unless $M = q - 1$ and $R_n = 0$, i.e.\ $k = q - 1$.

(2) This is Proposition~\ref{prop:ord-multinom} for $h = 2$: its bound is $(np + \varphi_p(M))/(q - 1) = \rho_p(n) + \tau_n(M)$.

(3) We need $\varphi_p(M) = -R_n \le 0$. From $\varphi_p(M) = -pc_0 - c_1 + \sum_{i \ge 2} c_i(p^i - p - 1)$ and $pc_0 + c_1 \le q - 1$: if $c_i \ge 1$ for some $i \ge 3$, or $c_2 \ge 2$, then $\varphi_p(M) \ge -(q - 1) + \min(p^3 - p - 1, 2(p^2 - p - 1)) > 0$ for $p \ge 3$. So either $M < p^2$, or $M = p^2 + c_1 p + c_0$.

If $M < p^2$, then $1 \le M \le q - 1$ and $M \equiv k$ force $M = k$; for $k \le q - 2$, $\varphi_p(k) = -pa - b = -R_n$, so $\tau_n(k) = 0$; for $k = q - 1$, $\tau_n(q - 1) = -1$.

If $M = p^2 + c_1 p + c_0$, the condition is $pc_0 + c_1 = p^2 - p - 1 + R_n$. As $pc_0 + c_1 \le p^2 - 1$, this forces $R_n \le p$, i.e.\ ($a = 0$) or ($a = 1, b = 0$). If $a = 0, b \ge 1$ ($k = bp$): $pc_0 + c_1 = (p - 1)p + (b - 1)$, so $c_0 = p - 1$, $c_1 = b - 1$ and $M = p^2 + bp - 1 = k + q - 1$. If $a = b = 0$ ($k = q - 1, R_n = 0$): $pc_0 + c_1 = (p - 2)p + (p - 1)$, so $M = p^2 + (p - 1)p + (p - 2) = 2q - 2$. If $k = 1$ ($R_n = p$): $pc_0 + c_1 = p^2 - 1$, so $c_0 = c_1 = p - 1$ and $M = 2q - 1$. In each case $M \equiv k \pmod{q - 1}$, as required.
\end{proof}

\begin{remark}[Unified explanation of the exceptions in Lemma~\ref{lem:multinomial}(2)]\label{rem:active-exceptions}
For $h = 2$, $1 \le d \le q - 2$, $n = d + r(q - 1)$, and $M = d + s(q - 1)$, direct calculation via Lemma~\ref{lem:ramp-elem}(1) gives the exact identity
\[
\tau_n(d + s(q - 1)) = s - \frac{s_p(d + s(q - 1)) - s_p(d)}{p - 1} = \Delta_{2,d}(s).
\]
Consequently, \emph{all three} exceptions in Lemma~\ref{lem:multinomial}(2) are simply the secondary active monomials in Lemma~\ref{lem:active-set}(3): $(h, d, s) = (2, 1, 2)$ is $2q - 1 \in \mathcal{A}(1)$, $(p, h, d, s) = (3, 2, 3, 1)$ is $11 = 3 + (9 - 1) \in \mathcal{A}(1\cdot 3)$, and $(p, h, d, s) = (3, 2, 6, 1)$ is $14 = 6 + (9 - 1) \in \mathcal{A}(2\cdot 3)$ (the classes $k = bp$ with $b \in \{1, 2\}$ and $p = 3$). Together with $\tau_n(q - 1) = -1$ (Theorem~\ref{thm:ramp-div}(2)), the contact weight explains every exceptional index in one formula.
\end{remark}

\subsection{Leading Coefficients and the Frobenius-Contact Normal Form}\label{subsec:normal-form}

\begin{lemma}[Factorial congruence]\label{lem:fact-cong}
For all integers $N' \ge 0$ \textup{(}whether or not $p \mid N'$\textup{)} and $0 \le j < q$,
\[
\frac{(N' q + j)!}{N'!} = p^{N'(p+1) + v_p(j!)}\, U \qquad \text{with } U \in \Z_{(p)}^\times,\quad U \equiv u(j) \pmod p.
\]
\end{lemma}

\begin{proof}
For any integer $N = p N_1 + c$ ($N_1 \ge 0$, $0 \le c < p$), grouping multiples of $p$ yields the exact identity $N! = p^{N_1} N_1! \prod_{i \le N,\, p \nmid i} i$. Grouping the $p$-free product into $N_1$ complete residue blocks $\{1, \dots, p - 1\} \pmod p$ plus $\{1, \dots, c\}$ and applying Wilson's theorem $(p - 1)! \equiv -1 \pmod p$ yields $\prod_{i \le N,\, p \nmid i} i \equiv (-1)^{N_1} c! \pmod p$.

Write $j = j_0 + j_1 p$ with $0 \le j_0, j_1 < p$ (so $v_p(j!) = j_1$). Apply the identity first to $N = N' q + j = p(N' p + j_1) + j_0$ (with $N_1 = N' p + j_1$), and then to $N_1 = p N' + j_1$:
\[
\frac{(N' q + j)!}{N'!} = p^{N' p + j_1 + N'} \left(\prod_{\substack{i \le N \\ p \nmid i}} i\right)\left(\prod_{\substack{i \le N_1 \\ p \nmid i}} i\right) = p^{N'(p+1) + j_1}\, U,
\]
where $N'!$ cancels identically before reducing modulo $p$, so $U \in \Z$ is coprime to $p$ for every $N' \ge 0$. Modulo $p$,
\[
U \equiv (-1)^{N' p + j_1} j_0!\, (-1)^{N'} j_1! = (-1)^{N'(p+1) + j_1} j_0!\, j_1! = (-1)^{j_1} j_0!\, j_1! \pmod p,
\]
since $p$ is odd so $p + 1$ is even. Setting $N' = 0$ shows $u(j) \equiv (-1)^{j_1} j_0!\, j_1! \pmod p$, completing the proof.
\end{proof}

\begin{lemma}[Leading coefficients]\label{lem:leading-coeff}
Let $n = k + r(q - 1)$ with $1 \le k \le q - 1$, $r \ge 0$, and put $H_n(M) := n!\,[u^n]e_f(u)^M$. Modulo $p$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item if $1 \le k \le q - 2$: $p^{-\rho_p(n)} H_n(k) \equiv u(k)$;
    \item if $k = bp$ with $1 \le b \le p - 1$ and $r \ge 1$: $p^{-\rho_p(n)} H_n(k + q - 1) \equiv \dfrac{r}{b}\, u(k)$;
    \item if $k = 1$ and $r \ge 2$: $p^{-\rho_p(n)} H_n(2q - 1) \equiv r - 1$;
    \item if $k = q - 1$ \textup{(}so $n = (r + 1)(q - 1)$\textup{)} and $r \ge 0$: $p^{1 - \rho_p(n)} H_n(q - 1) \equiv 1$, and if $r \ge 1$: $p^{-\rho_p(n)} H_n(2q - 2) \equiv -r$.
\end{enumerate}
\textup{(}In~\textup{(d)} we have indexed $n = (r + 1)(q - 1)$; in Theorem~\ref{thm:normal-form}\textup{(iv)} below we revert to $n = r'(q - 1)$ with $r' = r + 1$.\textup{)}
\end{lemma}

\begin{proof}
\emph{Step 1: Reduction to $Y_0$.} Write $n = M + r'(q - 1)$ with $r' \ge 0$. Fix $\pi_1 \in \overline{\Q}_p$ with $\pi_1^{q-1} = p$ (as in Proposition~\ref{prop:lt-iso}(2)) and $\tilde{e}_f(v) = \pi_1^{-1} e_f(\pi_1 v) \in \Zp[[v]]$. Then $[v^n]\tilde{e}_f(v)^M = \pi_1^{n - M}[u^n]e_f(u)^M = p^{r'}[u^n]e_f(u)^M$, so $H_n(M) = n!\, p^{-r'} [v^n]\tilde{e}_f(v)^M$. Expanding $[v^n]\tilde{e}_f(v)^M$ and $[v^n]Y_0(v)^M$ multinomially as in Proposition~\ref{prop:ord-multinom}, their difference is a sum of multinomial terms in which at least one factor $\tilde{\delta}_j$ is replaced by $\varepsilon_j := \tilde{\delta}_j - \beta_j$, which satisfies $v_p(\varepsilon_j) \ge v_p(\beta_j) + (q - 1)$ by Theorem~\ref{thm:fc-cong}. Since the proof of Proposition~\ref{prop:ord-multinom} bounds each summand using only $v_p(\tilde{\delta}_j) = v_p(\beta_j)$, every summand of $H_n(M) - n!\, p^{-r'}[v^n]Y_0(v)^M$ has $p$-adic valuation at least $\rho_p(n) + \tau_n(M) + (q - 1)$. Using Lemma~\ref{lem:Y0}(1) (noting $n + r' - 1 = r' q + M - 1$) therefore yields
\[
H_n(M) \equiv \Lambda(M, r') := n!\, p^{-r'} [w^n] Y_0(w)^M = \frac{M\,(r' q + M - 1)!}{r'!\, p^{r'}} \pmod{p^{\rho_p(n) + \tau_n(M) + q - 1}}.
\]
Because $q - 1 = p^2 - 1 \ge 8$ and $\tau_n(M) \ge -1$, we have $\rho_p(n) + \tau_n(M) + q - 1 \ge \rho_p(n) + 7 > \rho_p(n)$ in every case (and strictly larger than $\rho_p(n) - 1$ even when $\tau_n(M) = -1$). Hence it suffices to evaluate $\Lambda(M, r')$ modulo $p^{\rho_p(n)+1}$ (resp.\ $p^{\rho_p(n)}$ for $M = q - 1$).

\emph{Step 2: Exact term-by-term evaluation via Lemma~\ref{lem:fact-cong}.} Recall from Lemma~\ref{lem:ramp-elem}(1) that $\rho_p(k + r(q - 1)) = rp + v_p(k!)$ for $1 \le k \le q - 2$, and $\rho_p((r + 1)(q - 1)) = (r + 1)p$. Note also that Wilson's theorem $(p - 1)! \equiv -1 \pmod p$ implies $(p - 2)! \equiv (-1)/(p - 1) \equiv 1 \pmod p$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item $M = k$ ($1 \le k \le q - 2$), $r' = r$: then $r' q + M - 1 = rq + j$ with $j = k - 1 \in [0, q - 3]$. Lemma~\ref{lem:fact-cong} gives $(rq + k - 1)!/r! = p^{r(p+1) + v_p((k-1)!)} U$ with $U \equiv u(k - 1) \pmod p$. Hence
    \[
    \Lambda(k, r) = k\, p^{rp + v_p((k-1)!)} U = p^{rp + v_p(k!)} \cdot \frac{k}{p^{v_p(k)}}\, U.
    \]
    Since $\rho_p(n) = rp + v_p(k!)$ and the exact $p$-unit identity $\frac{k!}{p^{v_p(k!)}} = \frac{k}{p^{v_p(k)}} \frac{(k-1)!}{p^{v_p((k-1)!)}}$ reduces modulo $p$ to $\bigl(\frac{k}{p^{v_p(k)}} \bmod p\bigr) u(k - 1) = u(k)$ (valid both when $p \nmid k$ and when $p \mid k$), we obtain $p^{-\rho_p(n)}\Lambda(k, r) \equiv u(k) \pmod p$.

    \item $k = bp$ ($1 \le b \le p - 1$), $r \ge 1$, $M = k + q - 1 = p^2 + bp - 1$, $r' = r - 1$: here $r' q + M - 1 = (r - 1)q + (q + bp - 2) = rq + j$ where $j := (b - 1)p + (p - 2)$ satisfies $0 \le j < q$ (with base-$p$ digits $j_0 = p - 2$, $j_1 = b - 1$, and $v_p(j!) = b - 1$). Writing $\frac{(rq + j)!}{(r - 1)!} = r \cdot \frac{(rq + j)!}{r!}$ and applying Lemma~\ref{lem:fact-cong} with $N' = r$ gives
    \[
    \Lambda(M, r - 1) = \frac{M \cdot r \cdot p^{r(p+1) + (b - 1)} U}{p^{r - 1}} = p^{rp + b} \cdot M r U,
    \]
    with $U \equiv u(j) \equiv (-1)^{b-1} (p - 2)!\, (b - 1)! \equiv (-1)^{b-1} (b - 1)! \pmod p$. Since $\rho_p(n) = rp + \rho_p(bp) = rp + b$ and $M = p^2 + bp - 1 \equiv -1 \pmod p$, we get
    \begin{align*}
    p^{-\rho_p(n)}\Lambda(M, r - 1) &\equiv (-1)\, r\, (-1)^{b-1}(b - 1)! = (-1)^b r (b - 1)! \\
    &= \frac{r}{b}\cdot (-1)^b b! = \frac{r}{b}\, u(bp) = \frac{r}{b}\, u(k) \pmod p,
    \end{align*}
    where the penultimate step uses $u(bp) \equiv (-1)^b 0!\, b! = (-1)^b b! \pmod p$ (Lemma~\ref{lem:fact-cong} with $N' = 0$).

    \item $k = 1$, $r \ge 2$, $M = 2q - 1$, $r' = r - 2$: here $r' q + M - 1 = (r - 2)q + (2q - 2) = (r - 1)q + (q - 2)$, so $j = q - 2 = (p - 1)p + (p - 2)$ ($j_0 = p - 2$, $j_1 = p - 1$, $v_p(j!) = p - 1$). Writing $\frac{((r-1)q + q - 2)!}{(r-2)!} = (r - 1)\frac{((r-1)q + q - 2)!}{(r-1)!}$ and applying Lemma~\ref{lem:fact-cong} with $N' = r - 1$ gives
    \[
    \Lambda(2q - 1, r - 2) = \frac{(2q - 1)(r - 1) p^{(r-1)(p+1) + (p-1)} U}{p^{r-2}} = p^{rp} (2q - 1)(r - 1) U,
    \]
    with $U \equiv u(q - 2) \equiv (-1)^{p-1}(p - 2)!(p - 1)! \equiv (+1)(+1)(-1) = -1 \pmod p$. Since $\rho_p(n) = rp + \rho_p(1) = rp$ and $2q - 1 \equiv -1 \pmod p$, we obtain $p^{-\rho_p(n)}\Lambda(2q - 1, r - 2) \equiv (-1)(r - 1)(-1) = r - 1 \pmod p$.

    \item $k = q - 1$, $n = (r + 1)(q - 1)$, $\rho_p(n) = (r + 1)p$:
    \begin{itemize}[leftmargin=1.6em]
        \item For $M = q - 1$, $r' = r \ge 0$: $r' q + M - 1 = rq + (q - 2)$, so Lemma~\ref{lem:fact-cong} gives $(rq + q - 2)!/r! = p^{r(p+1) + (p-1)} U$ with $U \equiv u(q - 2) \equiv -1 \pmod p$. Thus $\Lambda(q - 1, r) = p^{rp + p - 1}(q - 1) U = p^{\rho_p(n) - 1}(q - 1) U$, whence $p^{1 - \rho_p(n)}\Lambda(q - 1, r) \equiv (-1)(-1) = 1 \pmod p$.
        \item For $M = 2q - 2$, $r \ge 1$, $r' = r - 1$: $r' q + M - 1 = (r - 1)q + (2q - 3) = rq + (q - 3)$. Since $p \ge 3$, $q - 3 = (p - 1)p + (p - 3)$ has base-$p$ digits $j_0 = p - 3 \ge 0$ and $j_1 = p - 1$, with $v_p((q - 3)!) = p - 1$. Writing $\frac{(rq + q - 3)!}{(r - 1)!} = r\frac{(rq + q - 3)!}{r!}$ and applying Lemma~\ref{lem:fact-cong} gives
        \[
        \Lambda(2q - 2, r - 1) = \frac{(2q - 2)\, r\, p^{r(p+1) + (p-1)} U'}{p^{r-1}} = p^{(r+1)p}(2q - 2)\, r\, U',
        \]
        with $U' \equiv u(q - 3) \equiv (-1)^{p-1}(p - 3)!(p - 1)! \equiv -(p - 3)! \pmod p$. Because $(p - 2)(p - 3)! = (p - 2)! \equiv 1 \pmod p$ and $p - 2 \equiv -2 \pmod p$ (which also holds at $p = 3$, where $0! = 1 \equiv -1/2 \pmod 3$), we have $(p - 3)! \equiv -1/2 \pmod p$ and $U' \equiv 1/2 \pmod p$. Since $2q - 2 \equiv -2 \pmod p$, we conclude $p^{-\rho_p(n)}\Lambda(2q - 2, r - 1) \equiv (-2)\, r\, \frac{1}{2} = -r \pmod p$.\qedhere
    \end{itemize}
\end{enumerate}
\end{proof}

\begin{theorem}[Frobenius-contact normal form]\label{thm:normal-form}
Let $F \in \What[[t]]$, $G := F \circ \psi = \sum_{M \ge 0} g_M X^M \in \What[[X]]$, and $n = k + r(q - 1) \ge 1$ with $1 \le k \le q - 1$, $r \ge 0$. Then, modulo $p\What$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
    \item if $2 \le k \le q - 2$ and $p \nmid k$: $p^{-\rho_p(n)} D^n F(0) \equiv \eta^n\, u(k)\, g_k$;
    \item if $k = bp$ \textup{(}$1 \le b \le p - 1$\textup{)}: $p^{-\rho_p(n)} D^n F(0) \equiv \eta^n\, u(k)\!\left(g_k + \dfrac{r}{b}\, g_{k+q-1}\right)$;
    \item if $k = 1$: $p^{-\rho_p(n)} D^n F(0) \equiv \eta^n\!\bigl(g_1 + \max(r - 1, 0)\, g_{2q-1}\bigr)$;
    \item if $k = q - 1$ \textup{(}so $n = r'(q - 1)$ with $r' = r + 1 \ge 1$\textup{)} and $g_{q-1} \in p\What$: $p^{-\rho_p(n)} D^n F(0) \equiv \eta^n\!\bigl(g_{q-1}/p - (r' - 1)\, g_{2q-2}\bigr)$.
\end{enumerate}
In words: modulo $p$, the ramp-normalized jet of order $n$ sees at most two Lubin--Tate coefficients of $F$, namely those of the active monomials, with universal leading coefficients.
\end{theorem}

\begin{proof}
Insert Lemma~\ref{lem:active-set} into~\eqref{eq:Dn-expand}:
\[
p^{-\rho_p(n)} D^n F(0) = \eta^n \sum_{\substack{1 \le M \le n \\ M \equiv k \pmod{q-1}}} g_M\, p^{-\rho_p(n)} H_n(M).
\]
By Lemma~\ref{lem:active-set}(2), every summand with $\tau_n(M) \ge 1$ has valuation at least $1$ and vanishes modulo $p\What$. Thus only monomials $M \le n$ with $\tau_n(M) \le 0$---namely the members of $\mathcal{A}(k)$ together with $M = q - 1$ when $k = q - 1$---survive modulo $p\What$:
\begin{itemize}[leftmargin=1.8em]
    \item In~(i), $\mathcal{A}(k) = \{k\}$ and $k \le n$ for all $r \ge 0$; Lemma~\ref{lem:leading-coeff}(a) yields $\eta^n u(k) g_k$.
    \item In~(ii), $\mathcal{A}(bp) = \{bp, bp + q - 1\}$. The term $M = bp$ contributes $\eta^n u(k) g_k$ by Lemma~\ref{lem:leading-coeff}(a). The second term $M = bp + q - 1$ satisfies $M \le n$ if and only if $r \ge 1$, in which case Lemma~\ref{lem:leading-coeff}(b) gives $\eta^n \frac{r}{b} u(k) g_{k+q-1}$; for $r = 0$, the formula gives $\frac{0}{b} = 0$ and still holds.
    \item In~(iii), $\mathcal{A}(1) = \{1, 2q - 1\}$. The term $M = 1$ contributes $\eta^n u(1) g_1 = \eta^n g_1$ by Lemma~\ref{lem:leading-coeff}(a). The term $M = 2q - 1 = 1 + 2(q - 1)$ satisfies $M \le n$ if and only if $r \ge 2$, where Lemma~\ref{lem:leading-coeff}(c) gives $\eta^n (r - 1) g_{2q-1}$; for $r \in \{0, 1\}$, $M > n$ is absent and $\max(r - 1, 0) = 0$ matches identically.
    \item In~(iv), $n = r'(q - 1)$ with $r' = r + 1 \ge 1$. The term $M = q - 1$ has $\tau_n(q - 1) = -1$, but $g_{q-1} = p(g_{q-1}/p)$ with $g_{q-1}/p \in \What$, so Lemma~\ref{lem:leading-coeff}(d) gives $p^{-\rho_p(n)} g_{q-1} H_n(q - 1) = (g_{q-1}/p) p^{1-\rho_p(n)} H_n(q - 1) \equiv g_{q-1}/p \pmod{p\What}$. The sole remaining active monomial $M = 2q - 2 \in \mathcal{A}(q - 1)$ satisfies $M \le n$ if and only if $r' \ge 2$ (i.e.\ $r = r' - 1 \ge 1$), where Lemma~\ref{lem:leading-coeff}(d) gives coefficient $-r = -(r' - 1)$; for $r' = 1$, $-(r' - 1) = 0$ matches the absence of $M = 2q - 2$.\qedhere
\end{itemize}
\end{proof}

\begin{corollary}[Ramp periodicity and Frobenius drift]\label{cor:ramp-periodicity}
For every $F \in \What[[t]]$ and every residue $k \in \{1, \dots, q - 2\}$, the sequence $r \mapsto \bar{c}^{-r}\, p^{-\rho_p(k+r(q-1))} D^{k+r(q-1)} F(0) \pmod{p\What}$ is constant if $2 \le k \le q - 2$, $p \nmid k$; it is an affine function of $r \bmod p$ if $k = bp$ \textup{(}for $r \ge 0$\textup{)} or $k = 1$ \textup{(}for $r \ge 1$; its value at $r = 0$ equals its value at $r = 1$\textup{)}. In particular the reduced ramp-normalized jets of an arbitrary $F$ are periodic of period $p(q - 1)$ up to the scalar cocycle $\bar{c}^r$, and of period $q - 1$ off the classes $k \in p\Z \cup \{1, q - 1\}$.
\end{corollary}

\begin{proof}
$\eta^n = \eta^k (\eta^{q-1})^r$ and $\bar{\eta}^{q-1} = \bar{c}$ by Lemma~\ref{lem:frob-coord}(3); apply Theorem~\ref{thm:normal-form}.
\end{proof}

The drift is genuinely present for general $F$: for a random integral polynomial $F$, at least one of the affine functions in Corollary~\ref{cor:ramp-periodicity} has nonzero slope for every curve and prime tested (\S\ref{subsec:contact-num}).

\subsection{Theta Components: No Drift Off the Class \texorpdfstring{$(q - 1) \mid n$}{(q - 1) | n}}\label{subsec:theta-no-drift}

\begin{proposition}[Second Cartier vanishing]\label{prop:second-cartier}
Let $F_s = t^2 s$ with $s \in H^0(\EE, \OO_{\EE}(2[0]))$, and write $G_s = F_s \circ \psi = \sum_{M \ge 0} g_M X^M \in \What[[X]]$. Then $g_{jp-1} \in p\What$ for every $j \ge 2$. In particular $g_{q-1}$, $g_{2q-1}$ and $g_{bp+q-1}$ \textup{(}$1 \le b \le p - 1$\textup{)} all lie in $p\What$.
\end{proposition}

\begin{proof}
In Step~2 of the proof of Theorem~\ref{thm:cartier-vanishing}, our explicit local Laurent analysis at the three nontrivial $2$-torsion points $T_i = (e_i, 0)$ proved that $\nu = \overline{F_s\omega}$ has regular Cartier image $\CC(\nu) = \lambda_s \bar{\omega}$ on $\bar{E}_{\bar{k}}$ ($\lambda_s \in k_K$). Pass to the formal completion at $O$ over $\bar{k} = \overline{\F}_p$ and pull back along the integral formal coordinate isomorphism $\bar{\psi} : \Spf \bar{k}[[X]] \xrightarrow{\sim} \Spf \bar{k}[[t]]$ of Proposition~\ref{prop:lt-iso}(1). By Lemma~\ref{lem:frob-coord}(2), $\bar{\psi}^*(\bar{\omega}) = \bar{\eta}^{-1}\,dX$, so
\[
\nu = \bar{\eta}^{-1}\bar{G}_s(X)\,dX = \bar{\eta}^{-1}\sum_{M \ge 0} \bar{g}_M X^M\,dX, \qquad
\lambda_s\bar{\omega} = \lambda_s \bar{\eta}^{-1}\,dX
\]
in $\widehat{\Omega}^1_{\bar{E}_{\bar{k}}, O} = \bar{k}[[X]]\,dX$. By coordinate independence of the Cartier operator~\eqref{eq:cartier-local},
\[
\sum_{j \ge 1} (\bar{\eta}^{-1}\bar{g}_{jp-1})^{1/p} X^{j-1}\,dX = \CC(\nu) = \lambda_s\bar{\eta}^{-1}\,dX.
\]
Comparing coefficients of $X^{j-1}\,dX$ for every $j \ge 2$ yields $\bar{g}_{jp-1} = 0$ in $\overline{\F}_p$, i.e.\ $g_{jp-1} \in p\What$. Finally, $q - 1 = p\cdot p - 1$, $2q - 1 = 2p\cdot p - 1$, and $bp + q - 1 = (p + b)p - 1$ all have the form $jp - 1$ with $j \ge p \ge 3 \ge 2$.
\end{proof}

\begin{theorem}[Frobenius-contact theorem for theta components]\label{thm:theta-contact}
Let $F_s = t^2 s$ be as above and $n \ge 1$.
\begin{enumerate}
    \item If $(q - 1) \nmid n$ and $n \equiv k \pmod{q - 1}$, $1 \le k \le q - 2$, then
    \[
    p^{-\rho_p(n)} D^n F_s(0) \equiv \eta^n\, u(k)\, g_k \equiv \bar{c}^{(n-k)/(q-1)}\, p^{-\rho_p(k)} D^k F_s(0) \pmod{p\What};
    \]
    in particular, for the theta-jet vectors $\overline{\mathbf{v}}_n \in k_K^2$,
    \[
    \overline{\mathbf{v}}_n = \bar{c}^{(n-k)/(q-1)}\,\overline{\mathbf{v}}_k \qquad \text{in } k_K^2.
    \]
    \item If $n = r(q - 1)$ with $r \ge 1$, then $p^{-\rho_p(n)} D^n F_s(0) \equiv \eta^n\bigl(g_{q-1}/p - (r - 1)g_{2q-2}\bigr) \pmod{p\What}$, and for the theta-jet vectors in $k_K^2$,
    \[
    \overline{\mathbf{v}}_{r(q-1)} = \bar{c}^r\Bigl((2 - r)\,\bar{c}^{-1}\overline{\mathbf{v}}_{q-1} + (r - 1)\,\bar{c}^{-2}\overline{\mathbf{v}}_{2(q-1)}\Bigr) \qquad \text{in } k_K^2.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Proposition~\ref{prop:second-cartier} the drift coefficients $g_{k+q-1}$ ($k = bp$) and $g_{2q-1}$ ($k = 1$) vanish modulo $p\What$, so Theorem~\ref{thm:normal-form}(i)--(iii) all reduce to $p^{-\rho_p(n)} D^n F_s(0) \equiv \eta^n u(k) g_k \pmod{p\What}$. The case $r = 0$ ($n = k$) identifies $\eta^k u(k) g_k \equiv p^{-\rho_p(k)} D^k F_s(0)$, and $\bar{\eta}^{n-k} = \bar{c}^{(n-k)/(q-1)}$ by Lemma~\ref{lem:frob-coord}(3). Since $\mathbf{v}_n, \mathbf{v}_k \in \OO_K^2$, $\bar{c} \in k_K^\times$, and $p\What \cap \OO_K = p\OO_K$ (as $\OO_K \hookrightarrow \What$ is unramified), the resulting equality holds directly in $k_K^2$.

(2) Theorem~\ref{thm:normal-form}(iv) applies because $g_{q-1} \in p\What$ by Theorem~\ref{thm:cartier-vanishing} (and Proposition~\ref{prop:second-cartier}). Writing $\mathbf{A}, \mathbf{B} \in \overline{\F}_p^2$ for the reductions of $(g_{q-1}/p, g_{2q-2})$ applied to $(\bar{\theta}_0, \bar{\theta}_2)$, we obtain $\overline{\mathbf{v}}_{r(q-1)} = \bar{c}^r(\mathbf{A} - (r - 1)\mathbf{B})$ in $\overline{\F}_p^2$. Setting $r = 1$ and $r = 2$ eliminates $\mathbf{A} = \bar{c}^{-1}\overline{\mathbf{v}}_{q-1}$ and $\mathbf{B} = \mathbf{A} - \bar{c}^{-2}\overline{\mathbf{v}}_{2(q-1)}$, yielding the displayed formula. Because every term in the final formula belongs to $k_K^2$ and $k_K \hookrightarrow \overline{\F}_p$ is injective, the identity holds in $k_K^2$.
\end{proof}

\begin{remark}[Scalar cocycle versus unipotent drift]\label{rem:unipotent-drift}
In Theorem~\ref{thm:theta-contact}(2), the phrase ``unipotent drift'' is appropriate only after dividing out the scalar cocycle $\bar{c}^r \in k_K^\times$: the normalized sequence $\bar{c}^{-r}\overline{\mathbf{v}}_{r(q-1)} = \mathbf{A} - (r - 1)\mathbf{B}$ is affine in $r \bmod p$, which is the orbit of a unipotent Jordan block acting on the $2$-dimensional span of the class-zero data. This is a representation of the additive quotient index $r \in \Fp$ on this reduced coefficient space; it is not an identification with a Jordan block on $T_p(\EE)$ or a $(\varphi, \Gamma)$-module.
\end{remark}

\begin{definition}[Residual contact configuration over $k_K$]\label{def:contact-config}
For even $k \in \{2, 4, \dots, q - 3\}$ let $Z_p := \{k : \overline{\mathbf{v}}_k = \mathbf{0}\}$ and, for $k \notin Z_p$, let $P_k := [\overline{\mathbf{v}}_k] \in \PPproj^1(k_K)$. The \emph{residual contact configuration} of $(\EE, p)$ over $k_K$ consists of $(Z_p, \{P_k\}_{k \notin Z_p})$ together with the class-zero data $(\overline{\mathbf{v}}_{q-1}, \overline{\mathbf{v}}_{2(q-1)}, \bar{c} \in k_K^\times)$. The nonzero-class data $(Z_p, \{P_k\})$ are computed from the even jets $\widehat{\mathbf{w}}_2, \widehat{\mathbf{w}}_4, \dots, \widehat{\mathbf{w}}_{q-3}$.
\end{definition}

\begin{theorem}[Contact profile and finite determinacy over $k_K$]\label{thm:contact-profile}
Let $m, n$ be even with $(q - 1) \nmid m, n$ and residues $a, b \in \{2, 4, \dots, q - 3\}$.
\begin{enumerate}
    \item $c_{p,n} = 0$ if and only if $b \notin Z_p$, and then $\bar{s}_n = P_b \in \PPproj^1(k_K)$.
    \item $\epsilon_p(m, n) = 0$ if and only if $a, b \notin Z_p$ and $P_a \ne P_b$ in $\PPproj^1(k_K)$, i.e.\ if and only if $\det(\overline{\mathbf{v}}_a, \overline{\mathbf{v}}_b) \ne 0$.
    \item If $a = b$ then $\epsilon_p(m, n) \ge 1$ \textup{(}self-contact\textup{)}: two theta-jet sections in the same residue class always meet on the special fibre.
    \item For $n = r(q - 1)$ \textup{(}$r \ge 1$\textup{)}, the reduced point $\bar{s}_n \in \PPproj^1(k_K)$ moves along the $\Fp$-affine pencil spanned by $\bar{c}^{-1}\overline{\mathbf{v}}_{q-1}$ and $\bar{c}^{-2}\overline{\mathbf{v}}_{2(q-1)}$ as a function of $r \bmod p$. If these two vectors are $k_K$-linearly independent, then $\bar{s}_n$ runs through $p$ distinct points of $\PPproj^1(k_K)$ and $c_{p,n} = 0$ for all $r$; otherwise $\overline{\mathbf{v}}_{r(q-1)} = \mathbf{0}$ for at most one residue of $r \bmod p$, or for all $r$.
\end{enumerate}
In particular, the full vanishing locus of $\epsilon_p$ is periodic modulo $q - 1$ in each variable off the class $0$, periodic modulo $p(q - 1)$ on it, and determined by the even jets $\widehat{\mathbf{w}}_2, \widehat{\mathbf{w}}_4, \dots, \widehat{\mathbf{w}}_{2(q-1)}$ of order $\le 2(q - 1)$ together with the scalar $\bar{c} \in k_K^\times$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:theta-contact}(1), $\overline{\mathbf{v}}_n = \bar{c}^{(n-b)/(q-1)}\overline{\mathbf{v}}_b$ is a nonzero $k_K$-scalar multiple of $\overline{\mathbf{v}}_b$; combine with Proposition~\ref{prop:proj-contact} to obtain~(1) and~(2). Part~(3) follows from $\det(\overline{\mathbf{v}}_a, \overline{\mathbf{v}}_a) = 0$. Part~(4) follows directly from Theorem~\ref{thm:theta-contact}(2): writing $\mathbf{A} = \bar{c}^{-1}\overline{\mathbf{v}}_{q-1}$ and $\mathbf{B}' = \bar{c}^{-2}\overline{\mathbf{v}}_{2(q-1)}$, we have $\bar{c}^{-r}\overline{\mathbf{v}}_{r(q-1)} = (2 - r)\mathbf{A} + (r - 1)\mathbf{B}'$. If $\mathbf{A}, \mathbf{B}'$ are $k_K$-linearly independent, this vector is nonzero for all $r \in \Fp$ and yields $p$ distinct points in $\PPproj^1(k_K)$; if $\mathbf{B}' = \alpha\mathbf{A}$ ($\alpha \in k_K$) with $\mathbf{A} \ne \mathbf{0}$, then $(2 - r) + (r - 1)\alpha = (2 - \alpha) + r(\alpha - 1)$ vanishes for at most one $r \in \Fp$ (namely none if $\alpha \notin \Fp$ or $\alpha = 1$, and a unique $r \bmod p$ if $\alpha \in \Fp \setminus \{1\}$); if $\mathbf{A} = \mathbf{0}$ and $\mathbf{B}' \ne \mathbf{0}$, it vanishes only for $r \equiv 1 \pmod p$; if both vanish, it vanishes for all $r$. The formula depends on $\bar{c} \in k_K^\times$, which is therefore included in the finite determinacy data.
\end{proof}

\begin{remark}[Recovery of $\bar{c}$ on fixed short Weierstrass models]\label{rem:c-recovery}
Retaining $\bar{c} \in k_K^\times$ explicitly in Theorem~\ref{thm:contact-profile} makes the dependence of the class-zero pencil transparent and applies to arbitrary formal normalizations. We note, however, that on our fixed smooth short Weierstrass model with $p \ge 3$, $\bar{c}$ is in fact already recoverable from the even jets of order $\le 2(q - 1)$: since $q = p^2 \ge 9$, the even order $q + 1 = 2 + (q - 1)$ satisfies $q + 1 \le 2(q - 1)$, while $\bar{\theta}_0 = 1 + O(u^4)$, $\bar{\theta}_2 = u^2 + O(u^4)$, and $\rho_p(2) = 0$ give $\overline{\mathbf{v}}_2 = (0, 2) \in k_K^2$. Theorem~\ref{thm:theta-contact}(1) therefore yields $\overline{\mathbf{v}}_{q+1} = \bar{c}\,\overline{\mathbf{v}}_2 = (0, 2\bar{c})$, whence $\bar{c} = 2^{-1}\bigl(p^{-p} D^{q+1}(t^2)(0) \bmod p\bigr) \in k_K^\times$ (using $2 \in k_K^\times$).
\end{remark}

\begin{theorem}[Contact sandwich]\label{thm:contact-sandwich}
For $m \ge 2(q - 1)$ and $\alpha, \beta \in \OO_K^\times$, define
\[
\Lp^{\cont}(m) := \max\Bigl\{\kappa_p(n_1) + \kappa_p(n_2) : 0 \le n_1 < n_2 \le m,\; \det(\overline{\mathbf{v}}_{n_1}, \overline{\mathbf{v}}_{n_2}) \ne 0\Bigr\},
\]
where the vectors $\overline{\mathbf{v}}_n \in k_K^2$ are generated by Theorem~\ref{thm:theta-contact} from $\widehat{\mathbf{w}}_2, \dots, \widehat{\mathbf{w}}_{2(q-1)}$ and $\bar{c}$. Then
\[
\Lp(m) \le \Lp^{\cont}(m) \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \Up(m).
\]
\end{theorem}

\begin{proof}
Pairs with $\det(\overline{\mathbf{v}}_{n_1}, \overline{\mathbf{v}}_{n_2}) \ne 0$ have $\epsilon_p(n_1, n_2) = 0$; inserting this into Theorem~\ref{thm:p-uniform}(3) gives $\Lp^{\cont}(m) \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \Up(m)$. The residue-class pairs $(n_1, n_2) \equiv (d_0, 2) \pmod{q - 1}$ are among the contact-free pairs by Proposition~\ref{prop:exact-ramp}(3), which gives $\Lp(m) \le \Lp^{\cont}(m)$.
\end{proof}

\begin{conjecture}[Contact sharpness]\label{conj:contact-sharp}
For every CM elliptic curve $\EE$ and inert prime $p$ as above, there exists $m_0(\EE, p)$ such that
\[
\dist(\JJ_{\theta,m}^{\dR}, \HdR) = \Lp^{\cont}(m) \qquad \text{for all } m \ge m_0(\EE, p).
\]
Equivalently, the maximum in Proposition~\ref{prop:proj-contact} is always attained at a contact-free pair for all sufficiently large $m$.
\end{conjecture}

\begin{remark}[Automorphisms and second-order contact]\label{rem:extra-aut}\label{rem:second-order}
Conjecture~\ref{conj:contact-sharp} holds in all $13$ configurations of Table~\ref{tab:contact-sandwich}. If $\mu_4 \subset \Aut(\EE)$ ($j = 1728$), $[i]^*$ forces $D^n(t^2 x)(0) = 0$ unless $4 \mid n$ and $D^n(t^2)(0) = 0$ unless $n \equiv 2 \pmod 4$, restricting $\{P_k\}$ to at most two points (with $\epsilon_p = \infty$ on same-class pairs); similarly for $\mu_6 \subset \Aut(\EE)$ ($j = 0$) modulo~$3$. Without extra automorphisms ($j \in \{8000, -3375\}$), $\{P_k\}$ is much larger (Table~\ref{tab:contact-config}), and same-class values $\epsilon_p(m, n) \in [1, 8]$ vary irregularly, governed by $\tau_n(M) = 1$ terms and higher $p$-adic layers of Lemma~\ref{lem:leading-coeff} (Open Problem~\textup{(c)}).
\end{remark}

\subsection{Ordinary Primes (\texorpdfstring{$h = 1$}{h = 1}): Serre--Tate Coordinate, Katz's \texorpdfstring{$\theta$}{theta}-Operator, and Symmetric Contact}\label{subsec:h1-contact}

Throughout this subsection, $\EE/\OO_K$ ($\OO_K = W(k_K)$) is any ordinary elliptic curve of good reduction at an odd prime $p \ge 3$ (no CM required) on our fixed Weierstrass model $y^2 = x^3 + a_2 x^2 + a_4 x + a_6$ ($a_2 = 0$ for $p \ge 5$). With $\bar{\theta}_0 = t^2(x + a_2) = 1 - a_4 t^4 - (a_2 a_4 + a_6)t^6 + O(t^7)$, $\bar{\theta}_2 = t^2$, and $\overline{\mathbf{v}}_n^{(1)} := \widehat{\mathbf{w}}_n \bmod p \in k_K^2$, let $A(\bar{E}) := [t^{p-1}](\bar{\omega}) \in k_K^\times$ be the Hasse invariant ($\CC(\bar{\omega}) = A(\bar{E})^{1/p}\bar{\omega}$) and $\bar{c} \in k_K^\times$ the leading coefficient of $[p]_{\bar{E}}(t) = \bar{c}\,t^p + O(t^{p+1})$.

\begin{lemma}[Serre--Tate coordinate, Katz's $\theta$-operator, and Hasse-invariant cocycle]\label{lem:serre-tate-katz}
Over $\What := W(\overline{\F}_p)$, let $\phi_{\mathrm{ST}} : \widehat{\EE} \xrightarrow{\sim} \widehat{\Gm}$ be a formal-group isomorphism with Serre--Tate multiplicative coordinate $T = \phi_{\mathrm{ST}}(t) \in \eta t + t^2\What[[t]]$ \textup{(}$\eta \in \What^\times$\textup{)} and inverse $\psi := \phi_{\mathrm{ST}}^{-1}$.
\begin{enumerate}
    \item One has $\log_{\EE}(\psi(T)) = \eta^{-1}\log(1 + T)$, $1 + T = \exp(\eta u)$, $\psi^*\omega = \eta^{-1}\frac{dT}{1 + T}$, and for every $F \in \What[[t]]$,
    \[
    \psi^*(D F) = \eta\,\theta_{\mathrm{Katz}}(\psi^* F), \qquad \theta_{\mathrm{Katz}} := (1 + T)\frac{d}{dT}.
    \]
    \item In $\overline{\F}_p^\times$, $\bar{\eta}^{p-1} = \bar{c} = A(\bar{E}) \in k_K^\times$. If $\EE$ is the base change of an elliptic curve $E_0/\Zp$ with trace of Frobenius $a_p$, then $A(\bar{E}) = \bar{c} = a_p \bmod p$.
    \item On $\overline{\F}_p[[T]]$, $\theta_{\mathrm{Katz}}^p = \theta_{\mathrm{Katz}}$ identically \textup{(}proved directly below; cf.~\cite[\S2.0--\S2.1]{Katz73}\textup{)}, and hence on $\OO_K[[t]]$ one has the $p$-curvature congruence
    \[
    D^p F \equiv A(\bar{E})\, D F \pmod{p\OO_K[[t]]} \qquad (\forall\, F \in \OO_K[[t]]).
    \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The formal logarithm $\log_{\EE} \circ \psi : \widehat{\Gm} \to \widehat{\Ga}$ has linear term $\eta^{-1}T$, so $\log_{\EE}(\psi(T)) = \eta^{-1}\log(1 + T)$ and $1 + T = \exp(\eta u)$. Differentiating gives $\psi^*\omega = \eta^{-1}\frac{dT}{1 + T}$, and duality with $D = d/du$ gives $\psi^*(D F) = \eta(1 + T)\frac{d}{dT}(\psi^* F) = \eta\,\theta_{\mathrm{Katz}}(\psi^* F)$.

(2) Comparing $\phi_{\mathrm{ST}} \circ [p]_{\widehat{\EE}} = [p]_{\widehat{\Gm}} \circ \phi_{\mathrm{ST}}$ modulo $p$ at degree $t^p$ (since $[p]_{\widehat{\Gm}}(T) = (1 + T)^p - 1 \equiv T^p \pmod p$) yields $\bar{\eta}\bar{c}\,t^p = (\bar{\eta}t)^p$, hence $\bar{\eta}^{p-1} = \bar{c}$. Next, expanding $\frac{dT}{1 + T} = \sum_{m \ge 0}(-1)^m T^m\,dT$ and using that $p$ is odd (so $(-1)^{kp-1} = (-1)^{k-1}$) gives $\CC(\frac{dT}{1 + T}) = \sum_{k \ge 1}((-1)^{kp-1})^{1/p} T^{k-1}\,dT = \frac{dT}{1 + T}$. Applying the coordinate-independent Cartier operator to $\bar{\psi}^*\bar{\omega} = \bar{\eta}^{-1}\frac{dT}{1 + T}$ gives
\[
A(\bar{E})^{1/p}\bar{\eta}^{-1}\frac{dT}{1 + T} = \CC(\bar{\psi}^*\bar{\omega}) = \bar{\eta}^{-1/p}\frac{dT}{1 + T},
\]
so $A(\bar{E})^{1/p} = \bar{\eta}^{1 - 1/p}$ and raising to the $p$-th power yields $A(\bar{E}) = \bar{\eta}^{p-1} = \bar{c} \in k_K^\times$. If $\EE$ descends to $E_0/\Zp$, then on $\bar{E}_0/\Fp$ the Frobenius $\pi(t) = t^p$ and Verschiebung $\hat{\pi}$ satisfy $\pi + \hat{\pi} = [a_p]$ with $\pi'(0) = 0$, so $\hat{\pi}'(0) = a_p \bmod p$ and $[p]_{\bar{E}_0}(t) = \hat{\pi}(t^p) = (a_p \bmod p)t^p + O(t^{p+1})$, whence $\bar{c} = a_p \bmod p$.

(3) On $\overline{\F}_p[T]$, $\theta_{\mathrm{Katz}}^p((1 + T)^m) = m^p(1 + T)^m = m(1 + T)^m = \theta_{\mathrm{Katz}}((1 + T)^m)$ for every $m \ge 0$; by $T$-adic continuity, $\theta_{\mathrm{Katz}}^p = \theta_{\mathrm{Katz}}$ on $\overline{\F}_p[[T]]$. By~(1)--(2), $\psi^*(D^p F) = \eta^p \theta_{\mathrm{Katz}}^p(\psi^* F) \equiv \bar{\eta}^{p-1}\psi^*(DF) = A(\bar{E})\psi^*(DF) \pmod{p\What[[T]]}$. Since $\psi^*$ is an isomorphism on $\What[[t]]$ and $p\What \cap \OO_K = p\OO_K$, we conclude $D^p F \equiv A(\bar{E}) DF \pmod{p\OO_K[[t]]}$.
\end{proof}

\begin{remark}[Model and differential normalization of the Hasse-invariant cocycle $A(\bar{E})$]\label{rem:hasse-norm}
The scalar $A(\bar{E}) := [t^{p-1}](\bar{\omega}) \in k_K^\times$ in Lemma~\ref{lem:serre-tate-katz} is the value $A(\bar{E}, \bar{\omega})$ of the modular Hasse invariant~\cite[\S2.0]{Katz73} (a section of $\omega_{\bar{E}/k_K}^{\otimes(p-1)}$) trivialized relative to our fixed smooth Weierstrass model and invariant differential $\omega = dx/(2y)$. Under a unit Weierstrass rescaling $(x, y) \mapsto (u_0^2 x, u_0^3 y)$ ($u_0 \in \OO_K^\times$), one has $\omega \mapsto u_0^{-1}\omega$, $D \mapsto u_0 D$, $D^p \mapsto u_0^p D^p$, and $A(\bar{E}) \mapsto \bar{u}_0^{p-1} A(\bar{E})$, preserving the congruence $D^p F \equiv A(\bar{E}) DF \pmod p$. Accordingly, $A(\bar{E})$ transforms covariantly as a $(p - 1)$-cocycle attached to the differential normalization $(\omega, D)$.
\end{remark}

In height $h = 1$, Proposition~\ref{prop:ord-multinom} gives trivial ramp $\rho_p^{(1)}(n) = 0$ and universal defect $\kappa_p^{(1)}(n) = v_p(n!) = \frac{n - s_p(n)}{p - 1}$. Set $\epsilon_p^{(1)}(n_1, n_2) := v_p\det(\widehat{\mathbf{w}}_{n_1}, \widehat{\mathbf{w}}_{n_2})$, and for nonzero $\widehat{\mathbf{w}}_n$ put $c_{p,n}^{(1)} := \min_i v_p(\widehat{\mathbf{w}}_{n,i})$, $\mathbf{u}_n^{(1)} := p^{-c_{p,n}^{(1)}}\widehat{\mathbf{w}}_n \in \OO_K^2$, and $s_n^{(1)} := [\mathbf{u}_n^{(1)}] \in \PPproj^1(\OO_K)$. Put $d_0 := 4$ if $p \nmid a_4$ and $d_0 := 6$ if $p \mid a_4$.

\begin{theorem}[Ordinary / height-$1$ Frobenius-contact theorem]\label{thm:h1-contact}
Under the standing hypotheses of \S\ref{subsec:h1-contact} \textup{(}for any ordinary $\EE/\OO_K$ at an odd prime $p \ge 3$\textup{)}:
\begin{enumerate}
    \item \textup{(Katz--Stirling normal form and drift-free periodicity.)} For every $F \in \What[[t]]$ with $G(T) := F(\psi(T)) = \sum_{j \ge 0}\gamma_j T^j$ and every $n \ge 1$ with $n \equiv k \pmod{p - 1}$ \textup{(}$1 \le k \le p - 1$, including $k = p - 1$\textup{)},
    \[
    D^n F(0) \equiv \eta^n \sum_{j=1}^k \gamma_j\, j!\, S(k, j) \equiv A(\bar{E})^{(n-k)/(p-1)} D^k F(0) \pmod{p\What},
    \]
    where $S(k, j)$ is the Stirling number of the second kind. In particular, for all $n \ge 1$ with $n \equiv k \pmod{p - 1}$ \textup{(}$1 \le k \le p - 1$\textup{)},
    \[
    \overline{\mathbf{v}}_n^{(1)} = A(\bar{E})^{(n-k)/(p-1)}\,\overline{\mathbf{v}}_k^{(1)} \qquad \text{in } k_K^2,
    \]
    with no affine Frobenius drift on any residue class \textup{(}including $(p - 1) \mid n$, $n \ge 1$\textup{)}.

    \item \textup{(Projective contact decomposition and distance formula.)} For $\alpha, \beta \in \OO_K^\times$ and $m \ge 2$,
    \[
    \dist(\JJ_{\theta,m}^{\dR}, \HdR) = \max_{0 \le n_1 < n_2 \le m}\!\Bigl(v_p(n_1!) + v_p(n_2!) - \epsilon_p^{(1)}(n_1, n_2)\Bigr),
    \]
    where $\epsilon_p^{(1)}(n_1, n_2) = c_{p,n_1}^{(1)} + c_{p,n_2}^{(1)} + i_p(s_{n_1}^{(1)}, s_{n_2}^{(1)})$ for nonzero $\widehat{\mathbf{w}}_{n_1}, \widehat{\mathbf{w}}_{n_2}$. For even $m, n \ge 2$ with residues $a, b \in \{2, 4, \dots, p - 1\} \pmod{p - 1}$, $\epsilon_p^{(1)}(m, n) = 0$ if and only if $\det(\overline{\mathbf{v}}_a^{(1)}, \overline{\mathbf{v}}_b^{(1)}) \ne 0$ \textup{(}equivalently $\overline{\mathbf{v}}_a^{(1)}, \overline{\mathbf{v}}_b^{(1)} \ne \mathbf{0}$ and $[\overline{\mathbf{v}}_a^{(1)}] \ne [\overline{\mathbf{v}}_b^{(1)}]$ in $\PPproj^1(k_K)$\textup{)}; if $a = b$ then $\epsilon_p^{(1)}(m, n) \ge 1$ \textup{(}self-contact\textup{)}.

    \item \textup{(Finite determinacy, coincidence dichotomy, and level-$\kappa$ periodicity.)} The vanishing locus of $\epsilon_p^{(1)}$ on $m, n \ge 1$ is periodic modulo $p - 1$ in each variable and determined by $\widehat{\mathbf{w}}_2, \widehat{\mathbf{w}}_4, \dots, \widehat{\mathbf{w}}_{p-1}$. Its restriction to $m, n \ge 2$ is nonempty except when $(p, h) = (3, 1)$ \textup{(}or $(p, h) = (5, 1)$ with $5 \mid a_4$ on a non-short model $5 \nmid a_2$; on a short model $a_2 = 0$, $A(\bar{E}) = 2\bar{A} \ne 0$ rules out $5 \mid A$\textup{)}, where every even jet $\widehat{\mathbf{w}}_n$ \textup{(}$n \ge 2$\textup{)} reduces modulo $p$ to $k_K(0, 1)$, forcing $\epsilon_p^{(1)}(m, n) \ge 1$. For every $\kappa \ge 1$, $\min(\epsilon_p^{(1)}(m, n), \kappa)$ is periodic modulo $\phi(p^\kappa)$ on $m, n \ge \kappa$ \textup{(}recovering Theorem~\ref{thm:h1-nondeg}\textup{)}.

    \item \textup{(Height-$1$ contact sandwich.)} Whenever $d_0 \not\equiv 2 \pmod{p - 1}$ \textup{(}all $p \ge 5$ on short models\textup{)}, for every $m \ge p - 1$ and $\alpha, \beta \in \OO_K^\times$, setting
    \[
    L_p^{(1)}(m) := \max_{\substack{n_1 \equiv d_0,\; n_2 \equiv 2 \pmod{p-1} \\ d_0 \le n_1 \le m,\; 2 \le n_2 \le m}}\bigl(v_p(n_1!) + v_p(n_2!)\bigr), \qquad
    L_p^{(1),\cont}(m) := \max_{\substack{0 \le n_1 < n_2 \le m \\ \det(\overline{\mathbf{v}}_{n_1}^{(1)}, \overline{\mathbf{v}}_{n_2}^{(1)}) \ne 0}}\bigl(v_p(n_1!) + v_p(n_2!)\bigr),
    \]
    \[
    U_p^{(1)}(m) := \max_{\substack{0 \le n_1 < n_2 \le m \\ n_1, n_2 \text{ even}}}\bigl(v_p(n_1!) + v_p(n_2!)\bigr),
    \]
    one has $L_p^{(1)}(m) \le L_p^{(1),\cont}(m) \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le U_p^{(1)}(m) \le \frac{2m}{p - 1}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Iterating Lemma~\ref{lem:serre-tate-katz}(3) $(n - k)/(p - 1)$ times yields $D^n F(0) \equiv A(\bar{E})^{(n-k)/(p-1)} D^k F(0) \pmod{p\What}$ for every $n \ge 1$ with $n \equiv k \pmod{p - 1}$ ($1 \le k \le p - 1$). Setting $1 + T = e^z$ ($\theta_{\mathrm{Katz}} = d/dz$), we have $(\theta_{\mathrm{Katz}}^n(T^j))(0) = \left.\frac{d^n}{dz^n}\right|_{z=0}(e^z - 1)^j = \sum_{r=1}^j (-1)^{j-r}\binom{j}{r} r^n = j!\, S(n, j)$ for all $n \ge 1$. For $j \ge p$, $p \mid j!$ kills the term mod $p$; for $1 \le j \le p - 1$, Fermat's little theorem gives $r^n \equiv r^k \pmod p$ for all $1 \le r \le j$, whence $j! S(n, j) \equiv j! S(k, j) \pmod p$ (vanishing for $j > k$), yielding the Katz--Stirling normal form. Evaluating on $(\bar{\theta}_0, \bar{\theta}_2)$ and using $p\What \cap \OO_K = p\OO_K$ gives $\overline{\mathbf{v}}_n^{(1)} = A(\bar{E})^{(n-k)/(p-1)}\overline{\mathbf{v}}_k^{(1)}$ in $k_K^2$.

(2) By Lemma~\ref{lem:det-formula}(2) and $\widehat{\mathbf{w}}_n = n!\,\mathbf{w}_n$, $\dist(\JJ_{\theta,m}^{\dR}, \HdR) = \max_{0 \le n_1 < n_2 \le m}(-v_p\det(\mathbf{w}_{n_1}, \mathbf{w}_{n_2})) = \max_{0 \le n_1 < n_2 \le m}(v_p(n_1!) + v_p(n_2!) - \epsilon_p^{(1)}(n_1, n_2))$, and the projective contact decomposition follows exactly as in Proposition~\ref{prop:proj-contact}. Part~(1) and $A(\bar{E}) \in k_K^\times$ yield the characterization of $\epsilon_p^{(1)}(m, n) = 0$ and self-contact for $a = b$.

(3) Periodicity mod $p - 1$ and finite determinacy from $\widehat{\mathbf{w}}_2, \dots, \widehat{\mathbf{w}}_{p-1}$ follow from~(2). For $m, n \ge 2$:
\begin{itemize}[leftmargin=1.8em]
    \item If $(p, h) = (3, 1)$, $k = 2$ is the sole even residue class mod $2$, so $\overline{\mathbf{v}}_n^{(1)} = A(\bar{E})^{(n-2)/2}(0, 2) \in k_K(0, 1)$ for all even $n \ge 2$, forcing $\epsilon_3^{(1)}(m, n) \ge 1$.
    \item If $(p, h) = (5, 1)$, the even classes mod $4$ are $k = 2, 4$. Here $\bar{\omega} = (1 + \bar{a}_2 t^2 + (\bar{a}_2^2 + 2\bar{a}_4)t^4 + O(t^6))\,dt$ gives $A(\bar{E}) = \bar{a}_2^2 + 2\bar{a}_4 \ne 0$, while $D^4\bar{\theta}_0(0) = -24 a_4 \equiv a_4 \pmod 5$ gives $\det(\overline{\mathbf{v}}_4^{(1)}, \overline{\mathbf{v}}_2^{(1)}) \equiv 2 a_4 \pmod 5$. On a short model ($a_2 = 0$), $A(\bar{E}) = 2\bar{A} \ne 0$ forces $5 \nmid A$ automatically; on a non-short model ($5 \nmid a_2$), the determinant vanishes iff $5 \mid a_4$ (collapsing all even jets $n \ge 2$ to $[0 : 1]$).
    \item If $p \ge 7$ (short model $y^2 = x^3 + Ax + B$), $2, 4, 6$ are distinct mod $p - 1$. If $p \nmid A$, $\det(\overline{\mathbf{v}}_4^{(1)}, \overline{\mathbf{v}}_2^{(1)}) = -48A \not\equiv 0 \pmod p$; if $p \mid A$, smoothness forces $p \nmid B$, so $D^6\bar{\theta}_0(0) \equiv -720B \pmod p$ and $\det(\overline{\mathbf{v}}_6^{(1)}, \overline{\mathbf{v}}_2^{(1)}) \equiv -1440B \not\equiv 0 \pmod p$ (as $2, 3, 5 \in \Zp^\times$).
\end{itemize}
For level-$\kappa$ periodicity ($\kappa \ge 1$), write $\widehat{\mathbf{w}}_n = \eta^n \mathbf{F}(n)$ with $\mathbf{F}(n) = \sum_{j=1}^{p\kappa - 1} \boldsymbol{\gamma}_j\, j!\, S(n, j) \bmod p^\kappa\What^2$ (since $v_p(j!) \ge \kappa$ for $j \ge p\kappa$). For $n, n' \ge \kappa$ with $n \equiv n' \pmod{\phi(p^\kappa)}$ and any $1 \le r \le j$, Euler's theorem gives $r^n \equiv r^{n'} \pmod{p^\kappa}$ when $p \nmid r$, while $p^\kappa \mid r^n, r^{n'}$ when $p \mid r$. Thus $\mathbf{F}(n) \equiv \mathbf{F}(n') \pmod{p^\kappa\What^2}$. Since $\eta \in \What^\times$, $\epsilon_p^{(1)}(m, n) = v_p\det(\mathbf{F}(m), \mathbf{F}(n))$, so $\min(\epsilon_p^{(1)}(m, n), \kappa)$ is periodic modulo $\phi(p^\kappa)$ in each variable $m, n \ge \kappa$.

(4) Follows immediately from~(2), (3), and $v_p(n_1!) + v_p(n_2!) \le (n_1 + n_2)/(p - 1) \le 2m/(p - 1)$, since $\det(\overline{\mathbf{v}}_{d_0}^{(1)}, \overline{\mathbf{v}}_2^{(1)}) \ne 0$ whenever $d_0 \not\equiv 2 \pmod{p - 1}$.
\end{proof}

Table~\ref{tab:h1-h2-symmetry} summarizes the complete ordinary--supersingular symmetry established across \S\S\ref{subsec:proj-contact}--\ref{subsec:h1-contact} (proving Theorem~\ref{thm:intro-contact}).

\begin{table}[ht]
\centering
\caption{Symmetric Frobenius-Contact structure in formal-group heights $h = 1$ (ordinary, \S\ref{subsec:h1-contact}) and $h = 2$ (inert CM, \S\S\ref{subsec:proj-contact}--\ref{subsec:theta-no-drift}).}\label{tab:h1-h2-symmetry}
\vspace{0.3em}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
Invariant & Height $h = 1$ (Ordinary, $q = p$) & Height $h = 2$ (Inert CM, $q = p^2$) \\
\midrule
Curve hypothesis & Any ordinary $\EE/\OO_K$ ($p \ge 3$) & Good-reduction CM $\EE/\OO_K$ ($p \ge 3$) \\
Adapted coordinate & Serre--Tate $T = \phi_{\mathrm{ST}}(t)$ ($\widehat{\EE} \xrightarrow{\sim} \widehat{\Gm}$) & Lubin--Tate $X$: $[-p](X) = -pX + X^q$ \\
Frobenius / operator & Katz $\theta_{\mathrm{Katz}} = (1 + T)\frac{d}{dT}$, $\theta_{\mathrm{Katz}}^p = \theta_{\mathrm{Katz}}$ & Cartier $\CC(\overline{F_s\omega}) = \lambda_s\bar{\omega}$, $\CC^2 = 0$ \\
Scalar cocycle & Hasse invariant $A(\bar{E}) = \bar{c} = \bar{\eta}^{p-1}$ & $\bar{c} = \bar{\eta}^{q-1}$ ($[-p]_{\bar{E}}(t) = \bar{c}\,t^q + \dots$) \\
Ramp / defect & $\rho_p^{(1)}(n) = 0$, $\kappa_p^{(1)}(n) = v_p(n!)$ & $\rho_p(n) = \lfloor\frac{np}{q - 1}\rfloor$, $\kappa_p(n) = v_p(n!) - \rho_p(n)$ \\
Periodicity & Drift-free mod $p - 1$ for all $n \ge 1$ & Drift-free off $(q - 1) \mid n$; affine drift on class~$0$ \\
Finite determinacy & $\widehat{\mathbf{w}}_2, \widehat{\mathbf{w}}_4, \dots, \widehat{\mathbf{w}}_{p-1}$ & $\widehat{\mathbf{w}}_2, \widehat{\mathbf{w}}_4, \dots, \widehat{\mathbf{w}}_{2(q-1)}$ (and $\bar{c}$) \\
Coincidences ($m, n \ge 2$) & $(3, 1)$ (and $(5, 1)$, $5 \mid a_4$ if $a_2 \ne 0$) & None ($d_0 \in \{4, 6\} < q - 1$) \\
Higher-rank Fitting cap & $\alpha_p^{(1)}(k) = 1$ for all $1 \le k \le p - 1$ & $\alpha_p(k) \in \{1, 2\}$, $\sum_k \alpha_p(k) = p^2 + p - 1$ \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\subsection{Adelic Evaluation, Fitting Contact, and Gaussian Amplification}\label{subsec:gaussian-gap}

Remark~\ref{rem:ramp-scope} leaves a gap of $\frac{1}{2}\log n!$ between the finite-place divisibility and the archimedean Cauchy bound. One might hope to close it by using more jet vectors at once. Since $\widehat{\mathbf{w}}_n \in \OO_K^2$, however, $\widehat{\mathbf{w}}_{n_1} \wedge \widehat{\mathbf{w}}_{n_2} \wedge \widehat{\mathbf{w}}_{n_3} = 0$, and every Gram determinant of three or more of the original jet vectors vanishes; any amplification must take place in a larger space. We first record that enlarging the space by a \emph{fixed} finite family of formal functions---or taking fixed tensor powers---does not close the Hadamard--Cauchy window, and then upgrade the framework to higher-rank evaluation cokernels (common quotients), Fitting ideals, and an adelic evaluation determinant criterion.

Fix an integer $\ell \ge 1$ and fixed formal functions $F_1, \dots, F_\ell \in \OO_K[[t]]$ (for instance $t^{2k} s$ for $s \in H^0(E, \OO_E(2k[0]))$, $\ell = 2k$), each converging on a positive disc around $u = 0$ under $\exp_E$ at every archimedean embedding $\sigma : K \hookrightarrow \C$. For orders $n_1 < \cdots < n_\ell$ put $W := (D^{n_i} F_j(0))_{1 \le i,j \le \ell} \in M_\ell(\OO_K)$. Let $N_n^\flat := \prod_{p \in \PP_E} p^{\max(\rho_p(n) - 1, 0)}$; by Theorem~\ref{thm:ramp-div}(1)--(2), $N_n^\flat$ divides $D^n F(0)$ for every $F \in \OO_K[[t]]$, and $\log N_n^\flat = \frac{1}{2}\log n! + O_E(n)$ by Proposition~\ref{prop:ramp-gaussian}. For each $\sigma$, fix $R_\sigma > 0$ strictly smaller than the common radius of convergence of all $\sigma(F_j)(\exp_E(u))$ around $u = 0$.

\begin{proposition}[Rank neutrality for a fixed finite family]\label{prop:rank-neutrality}
For a fixed integer $\ell \ge 1$ and fixed functions $F_1, \dots, F_\ell \in \OO_K[[t]]$ as above, assume $\det W \ne 0$, and write $\ell_i := \frac{1}{[K:\Q]}\sum_\sigma \log |\sigma(\text{\textup{row }} i \text{\textup{ of }} W)|$ for the averaged archimedean log-lengths of the rows. Then
\[
\sum_{i=1}^{\ell} \log N_{n_i}^\flat \le \frac{\log |N_{K/\Q}\det W|}{[K : \Q]} \le \sum_{i=1}^{\ell} \ell_i, \qquad
\ell_i \le \log n_i! + n_i \cdot \frac{1}{[K : \Q]}\sum_\sigma \log R_\sigma^{-1} + O_{\ell, F_1, \dots, F_\ell}(1).
\]
Consequently, for this fixed $\ell$ and fixed family $F_1, \dots, F_\ell$, the window between the available lower and upper bounds for $\sum_i \ell_i$ has width $\sum_{i=1}^{\ell}\frac{1}{2}\log n_i! + O_{E,\ell,F_1,\dots,F_\ell}(\sum_{i=1}^{\ell} n_i)$: the relative gap remains $\frac{1}{2}\log n_i!$ per row. If $W$ is replaced by a fixed tensor power $W^{\otimes s}$, all three quantities in the display are multiplied by $s\ell^{s-1}$, so the gap is unchanged in relative size.
\end{proposition}

\begin{proof}
Each row $i$ is divisible by $N_{n_i}^\flat$, so $\det W / \prod_i N_{n_i}^\flat$ is a nonzero algebraic integer and its norm has absolute value $\ge 1$; this is the left inequality. The middle inequality is Hadamard's inequality applied at each $\sigma$. The bound on $\ell_i$ is Cauchy's estimate $|\sigma D^{n_i} F_j(0)| \le n_i!\, R_\sigma^{-n_i} \max_{|u|=R_\sigma} |\sigma F_j|$ summed over the fixed $\ell$ entries of row $i$. The width statement follows by subtracting, using $\log N_n^\flat = \frac{1}{2}\log n! + O_E(n)$. For a fixed tensor power, $\det(W^{\otimes s}) = (\det W)^{s\ell^{s-1}}$, rows of $W^{\otimes s}$ are tensor products of rows of $W$ (so divisibility and Euclidean lengths multiply), and each row of $W$ occurs in $s\ell^{s-1}$ of the factors counted with multiplicity.
\end{proof}

\begin{remark}[Scope of rank neutrality]\label{rem:rank-scope}
The implied constants in Proposition~\ref{prop:rank-neutrality} depend on the fixed rank $\ell$, the fixed family $F_1, \dots, F_\ell$, and their analytic convergence radii $R_\sigma$; the estimate does not apply uniformly when $\ell$ grows with the jet order $n_i$ or when the test functions vary along a chain of theta lifts. Proposition~\ref{prop:rank-neutrality} thus pinpoints what any amplification mechanism must provide: because the finite-place divisibility is already sharp up to $O(n)$ per row (Proposition~\ref{prop:ramp-gaussian}, Theorem~\ref{thm:contact-profile}), closing the $\frac{1}{2}\log n_i!$ per-row gap requires archimedean cancellation beyond Hadamard's inequality---either via near-dependent Gram/interpolation determinants or via growing section spaces as in~\cite{Alpoge}. In \S\S\ref{subsubsec:common-quotients}--\ref{subsubsec:adelic-criterion} we extend the local rank-two contact theory to higher-rank evaluation cokernels, Fitting ideals, and an adelic determinant criterion, decomposing the remaining archimedean question into Open Problems~\textup{(d1)--(d3)} in \S\ref{subsec:open-problems}.
\end{remark}

\subsubsection{Common Quotients and Higher-Rank Evaluation Contact}\label{subsubsec:common-quotients}

Keep the global setting of \S\ref{subsec:global-ramp}: $K$ is a number field containing $F$, $E/K$ has CM by $\OO_c$ with a fixed integral short Weierstrass model $\mathcal{E} : y^2 = x^3 + Ax + B$ ($A, B \in \OO_K$), and $\PP_E$ is the set of primes $p \ge 3$ inert in $F$, unramified in $K$, prime to $c\,d_F$, at which $\mathcal{E}$ has good reduction at every $\fp \mid p$. Along the identity section $O$, put $t := -x/y$ and $s_0 := -1/y \in t^3(1 + t^4\OO_K[[t^2]])$. By the proof of Proposition~\ref{prop:eigenbasis}(1) specialized to $a_2 = 0$ ($a_4 = A$, $a_6 = B$), we have $t^2 x = (s_0/t^3)^{-1} \in 1 + t^4\OO_K[[t^2]]$, $t^3 y = -t^2 x \in -1 + t^4\OO_K[[t^2]]$, and
\[
\omega = \frac{dx}{2y} = \frac{dt}{1 - 2Ats_0 - 3Bs_0^2} \in \bigl(1 + t^4\OO_K[[t^2]]\bigr)\,dt,
\]
so $D = (1 - 2Ats_0 - 3Bs_0^2)\frac{d}{dt}$ preserves $\OO_K[[t]]$ globally over $\OO_K$. For every integer $k_m \ge 1$, the free rank-$2k_m$ $\OO_K$-lattice
\[
V_m := \bigoplus_{a=0}^{k_m} \OO_K x^a \;\oplus\; \bigoplus_{a=0}^{k_m-2} \OO_K x^a y \subset H^0\bigl(E, \OO_E(2k_m[0])\bigr)
\]
(second sum empty for $k_m = 1$, agreeing locally with $H^0(\mathcal{E}_{\OO_{K,\fp}}, \OO(2k_m[0]))$ at every prime $\fp$ of good reduction; cf.~\cite{Mum66,Mum67} for growing global theta spaces) satisfies $F_s := t^{2k_m} s \in \OO_K[[t]]$ for every $s \in V_m$ (since $t^{2k_m} x^a = t^{2(k_m - a)}(t^2 x)^a$ and $t^{2k_m} x^a y = -t^{2k_m - 2a - 3}(t^2 x)^{a+1}$ with $2k_m - 2a - 3 \ge 1$), hence $D^n F_s(0) \in \OO_K$ for all $n \ge 0$.

More generally, let $\FF_m \subseteq \OO_K[[t]]$ be a free $\OO_K$-module of finite rank $d_m \ge 1$ with basis $F_{1,m}, \dots, F_{d_m,m}$ (with the primary geometric instance $\FF_m = \{F_s : s \in V_m\} \cong V_m$, $d_m = 2k_m$). Given a set $I_m = \{n_{1,m}, \dots, n_{r_m,m}\} \subset \Z_{\ge 0}$ of $r_m \ge 1$ distinct evaluation orders, define the $\OO_K$-linear \emph{multi-jet evaluation map}
\[
\Ev_{I_m} : \FF_m \longrightarrow \OO_K^{r_m}, \qquad F \longmapsto \bigl(D^{n_{1,m}} F(0), \dots, D^{n_{r_m,m}} F(0)\bigr)^T,
\]
represented in the basis $\{F_{j,m}\}$ by the $r_m \times d_m$ matrix $W_m := (D^{n_{i,m}} F_{j,m}(0))_{1 \le i \le r_m,\, 1 \le j \le d_m} \in M_{r_m \times d_m}(\OO_K)$. Define the global \emph{evaluation cokernel} (common quotient) $Q_m := \coker(\Ev_{I_m}) = \OO_K^{r_m}/\operatorname{im}(W_m)$, and for each nonzero prime $\fp$ of $\OO_K$ with local DVR $R := \OO_{K,\fp}$ and residue field $k_{\fp}$, its localization $Q_{\fp,m} := Q_m \otimes_{\OO_K} R = \coker(\Ev_{I_m} \otimes_{\OO_K} R)$, together with its Fitting ideals $\Fitt_j(Q_{\fp,m}) = \Fitt_j(Q_m)R$ (generated by the $(r_m - j) \times (r_m - j)$ minors of $W_m$ for $0 \le j < r_m$, with $\Fitt_j = 0$ if $r_m - j > d_m$).

For $p \in \PP_E$ ($q = p^2$), define the sharp universal ramp exponent and ramp integer
\[
\rho_p^{\univ}(n) := \begin{cases}
\rho_p(n) & \text{if } n = 0 \text{ or } (q - 1) \nmid n, \\
\rho_p(n) - 1 & \text{if } n \ge 1 \text{ and } (q - 1) \mid n,
\end{cases}
\qquad
N_n^{\univ} := \prod_{p \in \PP_E} p^{\rho_p^{\univ}(n)}.
\]
Since $\rho_p(n) \ge p \ge 3$ when $n \ge 1$ and $(q - 1) \mid n$, we have $\max(\rho_p(n) - 1, 0) \le \rho_p^{\univ}(n) \le \rho_p(n)$ for all $n \ge 0$, so $N_n^\flat \mid N_n^{\univ} \mid N_n$. At every $\fp \mid p \in \PP_E$, $p$ is inert in $F \subseteq K$ and unramified in $K$, so $\widehat{R} := \OO_{K_{\fp}} = W(k_{\fp})$ contains $F_p$ (and both embeddings $F_p \hookrightarrow \overline{\Q}_p$), $p$ is a uniformizer of $R$, and $v_{\fp} = v_p$. By Theorem~\ref{thm:ramp-div}(1)--(2), $W_m$ factors over $R$ as
\[
W_m = D_{\fp, I_m}^{\univ}\, V_{\fp, m}, \qquad
D_{\fp, I_m}^{\univ} := \diag\!\bigl(p^{\rho_p^{\univ}(n_{1,m})}, \dots, p^{\rho_p^{\univ}(n_{r_m,m})}\bigr), \qquad
V_{\fp, m} \in M_{r_m \times d_m}(R),
\]
defining the ramp-normalized evaluation map $\widetilde{\Ev}_{I_m}^{\,\fp}$ and cokernel $\widetilde{Q}_{\fp, m} := R^{r_m}/\operatorname{im}(V_{\fp, m})$. For $k_m = 1$ ($V_1 = \OO_K x \oplus \OO_K\cdot 1$, $F_x = t^2 x$, $F_1 = t^2$), Theorem~\ref{thm:cartier-vanishing} eliminates the $-1$ loss at $(q - 1) \mid n$, yielding the theta-normalized matrix $V_{\fp, I}^{\theta}$ with rows $\mathbf{v}_{n_i} = p^{-\rho_p(n_i)}\widehat{\mathbf{w}}_{n_i}$ and cokernel $\widetilde{Q}_{\fp, I}^{\theta}$.

\begin{theorem}[Common quotients, rank-two contact identification, and higher-rank Frobenius-contact Fitting defect]\label{thm:fitting-contact}
Fix a prime $\fp \mid p$ with $p \in \PP_E$ \textup{(}$R = \OO_{K,\fp}$, $q = p^2$\textup{)}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
    \item \textup{(Rank-two projective contact as local evaluation cokernel length.)} For $V_1 = \OO_K x \oplus \OO_K\cdot 1$ \textup{(}$k_m = 1$, $d_1 = 2$\textup{)} and $I = \{n_1, n_2\}$ with $\widehat{\mathbf{w}}_{n_1}, \widehat{\mathbf{w}}_{n_2} \ne 0$,
    \begin{align*}
    \length_R(\widetilde{Q}_{\fp, I}^{\theta}) &= v_{\fp}\!\bigl(\Fitt_0(\widetilde{Q}_{\fp, I}^{\theta})\bigr) = v_{\fp}\bigl(\det(\mathbf{v}_{n_1}, \mathbf{v}_{n_2})\bigr) = \epsilon_p(n_1, n_2) = c_{p,n_1} + c_{p,n_2} + i_p(s_{n_1}, s_{n_2}), \\
    \length_R(Q_{\fp, I}) &= v_{\fp}\!\bigl(\Fitt_0(Q_{\fp, I})\bigr) = v_{\fp}\bigl(\det(\widehat{\mathbf{w}}_{n_1}, \widehat{\mathbf{w}}_{n_2})\bigr) = \rho_p(n_1) + \rho_p(n_2) + c_{p,n_1} + c_{p,n_2} + i_p(s_{n_1}, s_{n_2}),
    \end{align*}
    and $v_{\fp}(\Fitt_1(\widetilde{Q}_{\fp, I}^{\theta})) = \min(c_{p,n_1}, c_{p,n_2})$. Whenever $\det(\mathbf{v}_{n_1}, \mathbf{v}_{n_2}) \ne 0$,
    \[
    \widetilde{Q}_{\fp, I}^{\theta} \;\cong\; R/\bigl(p^{\min(c_{p,n_1}, c_{p,n_2})}\bigr) \;\oplus\; R/\bigl(p^{\max(c_{p,n_1}, c_{p,n_2}) + i_p(s_{n_1}, s_{n_2})}\bigr),
    \]
    and the primitive evaluation cokernel $Q_{\fp, I}^{\prim} := R^2/\operatorname{im}\binom{\mathbf{u}_{n_1}}{\mathbf{u}_{n_2}}$ is cyclic of length $i_p(s_{n_1}, s_{n_2})$.

    \item \textup{(Higher-rank Pl\"ucker contact decomposition.)} For any free rank-$d_m$ module $\FF_m \subseteq \OO_K[[t]]$ and any $I_m = \{n_{1,m}, \dots, n_{r_m,m}\} \subset \Z_{\ge 0}$ with $1 \le r_m \le d_m$ such that every row $\mathbf{v}_{n_{i,m}}^{\univ}$ of $V_{\fp, m}$ is nonzero, put $c_{\fp, n_{i,m}} := \min_{1 \le j \le d_m} v_{\fp}((\mathbf{v}_{n_{i,m}}^{\univ})_j) \ge 0$, $\mathbf{u}_{n_{i,m}} := p^{-c_{\fp, n_{i,m}}}\mathbf{v}_{n_{i,m}}^{\univ} \in R^{d_m}$, $s_{n_{i,m}} := [\mathbf{u}_{n_{i,m}}] \in \PPproj^{d_m - 1}(R)$, and define the higher-rank projective \textup{(}Pl\"ucker\textup{)} contact invariant
    \begin{align*}
    i_{\fp}(s_{n_{1,m}}, \dots, s_{n_{r_m,m}}) &:= v_{\fp}\!\bigl(\mathbf{u}_{n_{1,m}} \wedge \cdots \wedge \mathbf{u}_{n_{r_m,m}} \in \textstyle\bigwedge^{r_m} R^{d_m}\bigr) \\
    &\phantom{:}= \min_{\substack{J \subseteq \{1,\dots,d_m\} \\ |J| = r_m}} v_{\fp}\!\bigl(\det(\mathbf{u}_{n_{i,m}, j})_{1 \le i \le r_m,\, j \in J}\bigr) \in \Z_{\ge 0} \cup \{\infty\}.
    \end{align*}
    Then $i_{\fp}(s_{n_{1,m}}, \dots, s_{n_{r_m,m}})$ depends only on the sections $s_{n_{1,m}}, \dots, s_{n_{r_m,m}}$, vanishes if and only if the reductions $\bar{s}_{n_{1,m}}, \dots, \bar{s}_{n_{r_m,m}} \in \PPproj^{d_m - 1}(k_{\fp})$ are projectively linearly independent, and satisfies
    \begin{align*}
    v_{\fp}\!\bigl(\Fitt_0(\widetilde{Q}_{\fp, m})\bigr) &= \length_R(\widetilde{Q}_{\fp, m}) = \sum_{i=1}^{r_m} c_{\fp, n_{i,m}} + i_{\fp}(s_{n_{1,m}}, \dots, s_{n_{r_m,m}}), \\
    v_{\fp}\!\bigl(\Fitt_0(Q_{\fp, m})\bigr) &= \length_R(Q_{\fp, m}) = \sum_{i=1}^{r_m} \rho_p^{\univ}(n_{i,m}) + \sum_{i=1}^{r_m} c_{\fp, n_{i,m}} + i_{\fp}(s_{n_{1,m}}, \dots, s_{n_{r_m,m}})
    \end{align*}
    \textup{(}with both sides $+\infty$ if and only if $\rk_K(W_m) < r_m$\textup{)}.

    \item \textup{(Higher-rank Frobenius-contact Fitting defect.)} For arbitrary $r_m, d_m \ge 1$ and any $I_m = \{n_{1,m}, \dots, n_{r_m,m}\} \subset \Z_{\ge 0}$, for each $k \in \{1, \dots, q - 1\}$ set $m_k := \#\{n \in I_m \setminus \{0\} : n \equiv k \pmod{q - 1}\}$, define the active-set rank cap
    \[
    \alpha_p(k) := \begin{cases}
    1 & \text{if } (2 \le k \le q - 2,\; p \nmid k) \text{ or } k = q - 1, \\
    2 & \text{if } k = 1 \text{ or } k = bp \;\; (1 \le b \le p - 1),
    \end{cases}
    \]
    and set
    \[
    \delta_p^{\cont}(I_m) := \sum_{k=1}^{q-1}\max\bigl(m_k - \alpha_p(k),\, 0\bigr) \;\ge\; \max\bigl(|I_m \setminus \{0\}| - (p^2 + p - 1),\, 0\bigr).
    \]
    Then $\rk_{k_{\fp}}(\overline{V}_{\fp, m}) \le \mathbf{1}_{0 \in I_m} + \sum_{k=1}^{q-1}\min(m_k, \alpha_p(k)) = r_m - \delta_p^{\cont}(I_m)$, and for every $0 \le j < r_m$,
    \[
    v_{\fp}\!\bigl(\Fitt_j(\widetilde{Q}_{\fp, m})\bigr) \ge \max\bigl(\delta_p^{\cont}(I_m) - j,\, 0\bigr),
    \qquad
    v_{\fp}\!\bigl(\Fitt_j(Q_{\fp, m})\bigr) \ge \sum_{a=1}^{r_m - j} s_a + \max\bigl(\delta_p^{\cont}(I_m) - j,\, 0\bigr),
    \]
    where $s_1 \le \cdots \le s_{r_m}$ is the nondecreasing rearrangement of $\{\rho_p^{\univ}(n) : n \in I_m\}$. In particular, for $j = 0$, $\sum_{i=1}^{r_m} c_{\fp, n_{i,m}} + i_{\fp}(s_{n_{1,m}}, \dots, s_{n_{r_m,m}}) \ge \delta_p^{\cont}(I_m)$ whenever $1 \le r_m \le d_m$ and all rows are nonzero.

    \item \textup{(Global Fitting-ideal divisibility.)} Setting $\fN_m^{\univ} := \prod_{i=1}^{r_m} N_{n_{i,m}}^{\univ}$, $\fN_m := \prod_{i=1}^{r_m} N_{n_{i,m}}^\flat$, and $\fC_m := \prod_{p \in \PP_E} p^{\delta_p^{\cont}(I_m)} \in \Z_{\ge 1}$ \textup{(}a finite product, since $\delta_p^{\cont}(I_m) = 0$ whenever $p^2 - 1 > \max(I_m)$\textup{)}, one has
    \[
    \Fitt_0(Q_m) \;\subseteq\; \fN_m^{\univ}\,\fC_m\,\OO_K \;\subseteq\; \fN_m\,\fC_m\,\OO_K.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Over the DVR $R$, a $2 \times 2$ matrix $A$ with invariant factors $p^{e_1}, p^{e_2}$ ($0 \le e_1 \le e_2 \le \infty$) satisfies $e_1 = \min_{i,j} v_{\fp}(A_{ij}) = v_{\fp}(\Fitt_1(\coker A))$ and $e_1 + e_2 = v_{\fp}(\det A) = v_{\fp}(\Fitt_0(\coker A)) = \length_R(\coker A)$. Applying this to $A = V_{\fp, I}^{\theta} = \binom{\mathbf{v}_{n_1}}{\mathbf{v}_{n_2}}$ and invoking Proposition~\ref{prop:proj-contact} gives $e_1 = \min(c_{p,n_1}, c_{p,n_2})$ and $e_1 + e_2 = \epsilon_p(n_1, n_2) = c_{p,n_1} + c_{p,n_2} + i_p(s_{n_1}, s_{n_2})$, hence $e_2 = \max(c_{p,n_1}, c_{p,n_2}) + i_p(s_{n_1}, s_{n_2})$. Multiplying the rows by $p^{\rho_p(n_1)}, p^{\rho_p(n_2)}$ adds $\rho_p(n_1) + \rho_p(n_2)$ to $v_{\fp}(\det)$, yielding the formula for $Q_{\fp, I}$. For the primitive matrix $\binom{\mathbf{u}_{n_1}}{\mathbf{u}_{n_2}}$, $e_1 = 0$ and $e_2 = i_p(s_{n_1}, s_{n_2})$.

(2) Scaling $\mathbf{u}_{n_{i,m}}$ by a unit in $R^\times$ or changing the $R$-basis of $\FF_m \otimes R$ preserves the content valuation $v_{\fp}(\mathbf{u}_{n_{1,m}} \wedge \cdots \wedge \mathbf{u}_{n_{r_m,m}})$, which vanishes precisely when $\overline{\mathbf{u}}_{n_{1,m}} \wedge \cdots \wedge \overline{\mathbf{u}}_{n_{r_m,m}} \ne 0$ in $\bigwedge^{r_m} k_{\fp}^{d_m}$, i.e.\ when $\bar{s}_{n_{1,m}}, \dots, \bar{s}_{n_{r_m,m}}$ are projectively linearly independent. Writing $V_{\fp, m} = \diag(p^{c_{\fp, n_{1,m}}}, \dots, p^{c_{\fp, n_{r_m,m}}}) U_{\fp, m}$ (rows $\mathbf{u}_{n_{i,m}}$), every $r_m \times r_m$ minor of $V_{\fp, m}$ equals $p^{\sum_i c_{\fp, n_{i,m}}}$ times the corresponding minor of $U_{\fp, m}$; taking the minimum valuation over all $r_m$-subsets $J$ gives $v_{\fp}(\Fitt_0(\widetilde{Q}_{\fp, m})) = \sum_i c_{\fp, n_{i,m}} + i_{\fp}(s_{n_{1,m}}, \dots, s_{n_{r_m,m}})$. By Smith normal form over $R$, $\length_R(\widetilde{Q}_{\fp, m}) = v_{\fp}(\Fitt_0(\widetilde{Q}_{\fp, m}))$ (both $+\infty$ iff $\rk_K(W_m) < r_m$). Multiplying on the left by $D_{\fp, I_m}^{\univ}$ adds $\sum_i \rho_p^{\univ}(n_{i,m})$.

(3) Passing to the completion $\widehat{R} = W(k_{\fp}) \hookrightarrow \What = W(\overline{\F}_p)$ preserves valuations, Fitting ideals, and residue ranks, and $\rk_{k_{\fp}}(\overline{V}_{\fp, m}) = \rk_{\overline{\F}_p}(\overline{V}_{\fp, m})$. For $M \ge 1$, put $\overline{\mathbf{g}}_M := ([X^M](F_{1,m} \circ \psi), \dots, [X^M](F_{d_m,m} \circ \psi)) \bmod p \in \overline{\F}_p^{d_m}$. For $n \in I_m \setminus \{0\}$ with $n \equiv k \pmod{q - 1}$ ($1 \le k \le q - 1$):
\begin{itemize}[leftmargin=1.8em]
    \item If $1 \le k \le q - 2$, then $\rho_p^{\univ}(n) = \rho_p(n)$. By Theorem~\ref{thm:normal-form}(i)--(iii) and Lemma~\ref{lem:frob-coord}(3) ($\bar{\eta}^{q-1} = \bar{c}$), the $n$-th row of $\overline{V}_{\fp, m}$ lies in $\operatorname{span}_{\overline{\F}_p}\{\overline{\mathbf{g}}_k\}$ (dimension $\le 1$) when $2 \le k \le q - 2$ and $p \nmid k$, in $\operatorname{span}_{\overline{\F}_p}\{\overline{\mathbf{g}}_k, \overline{\mathbf{g}}_{k+q-1}\}$ (dimension $\le 2$) when $k = bp$ ($1 \le b \le p - 1$), and in $\operatorname{span}_{\overline{\F}_p}\{\overline{\mathbf{g}}_1, \overline{\mathbf{g}}_{2q-1}\}$ (dimension $\le 2$) when $k = 1$.
    \item If $k = q - 1$, then $n = r'(q - 1)$ with $r' \ge 1$ and $\rho_p^{\univ}(n) = \rho_p(n) - 1$. In~\eqref{eq:Dn-expand}, every $M \ne q - 1$ has $\tau_n(M) \ge 0$ (Lemma~\ref{lem:active-set}(1)--(2)), so $p^{1-\rho_p(n)} H_n(M) \in p\Zp$, while Lemma~\ref{lem:leading-coeff}(d) gives $p^{1-\rho_p(n)} H_n(q - 1) \equiv 1 \pmod p$. Hence the $n$-th row of $\overline{V}_{\fp, m}$ equals $\bar{c}^{r'}\overline{\mathbf{g}}_{q-1}$ in $\overline{\F}_p^{d_m}$, so all $m_{q-1}$ rows in class $q - 1$ span a subspace of dimension $\le 1 = \alpha_p(q - 1)$.
\end{itemize}
If $0 \in I_m$, the $n = 0$ row contributes at most $1$ to the rank. Summing block dimensions gives $\rho := \rk_{k_{\fp}}(\overline{V}_{\fp, m}) \le \mathbf{1}_{0 \in I_m} + \sum_{k=1}^{q-1}\min(m_k, \alpha_p(k)) = r_m - \delta_p^{\cont}(I_m)$, and $\sum_{k=1}^{q-1}\alpha_p(k) = (q - 1) + (p - 1) + 1 = p^2 + p - 1$ yields the explicit lower bound on $\delta_p^{\cont}(I_m)$. Putting $V_{\fp, m}$ into Smith normal form over $R$ with invariant-factor exponents $0 \le e_1 \le \cdots \le e_t < \infty$ ($t = \rk_K(W_m)$) and $e_a := \infty$ for $t < a \le r_m$, we have $e_1 = \cdots = e_\rho = 0$ and $e_a \ge 1$ for $a > \rho$, whence
\[
v_{\fp}\!\bigl(\Fitt_j(\widetilde{Q}_{\fp, m})\bigr) = \sum_{a=1}^{r_m - j} e_a \ge \max(r_m - j - \rho,\, 0) \ge \max\bigl(\delta_p^{\cont}(I_m) - j,\, 0\bigr) \qquad (0 \le j < r_m).
\]
Every $(r_m - j) \times (r_m - j)$ minor of $W_m = D_{\fp, I_m}^{\univ} V_{\fp, m}$ equals $\bigl(\prod_{n \in I'} p^{\rho_p^{\univ}(n)}\bigr)$ (for some $I' \subseteq I_m$ of size $r_m - j$) times the corresponding minor of $V_{\fp, m}$, giving the second inequality.

(4) Since every $p \in \PP_E$ is unramified in $K$, $(p) = \prod_{\fp \mid p}\fp$, and applying~(3) at $j = 0$ to all $\fp \mid p$ and intersecting over all $p \in \PP_E$ in the Dedekind domain $\OO_K$ gives $\Fitt_0(Q_m) \subseteq \fN_m^{\univ}\fC_m\OO_K \subseteq \fN_m\fC_m\OO_K$.
\end{proof}

Theorem~\ref{thm:fitting-contact}(1) recasts Proposition~\ref{prop:proj-contact} algebraically as the exact identity \emph{projective contact $=$ local evaluation cokernel length}, while parts~(2)--(4) extend it unconditionally to arbitrary rank $r_m$ and arbitrary formal families $\FF_m$, generalizing the rank-two self-contact bound $\epsilon_p(n_1, n_2) \ge 1$ of Theorem~\ref{thm:contact-profile}(3) to a sharp universal lower bound across all Fitting ideals $\Fitt_j$ (attained on every residue class $k \in \{1, \dots, q - 1\}$ by diagonal monomial families $F_i = t^{n_i}$).

\begin{remark}[Ordinary-prime higher-rank Fitting-ideal contact]\label{rem:h1-fitting}
At any ordinary prime $\fp \mid p$ ($h = 1$, $p \ge 3$ unramified in $K$ of good reduction), Theorem~\ref{thm:h1-contact}(1) implies immediately that every row of $\Ev_{I_m} \otimes k_{\fp}$ with order $n \in I_m \setminus \{0\}$ satisfying $n \equiv k \pmod{p - 1}$ ($1 \le k \le p - 1$) is the nonzero scalar multiple $A(\bar{E})^{(n-k)/(p-1)}$ of the single vector $(D^k F_{1,m}(0), \dots, D^k F_{d_m,m}(0)) \bmod \fp \in k_{\fp}^{d_m}$. Hence the ordinary active-set rank cap is identically $\alpha_p^{(1)}(k) = 1$ for every $1 \le k \le p - 1$ (no drift), giving $\rk_{k_{\fp}}(\overline{W}_m) \le \mathbf{1}_{0 \in I_m} + \sum_{k=1}^{p-1}\min(m_k, 1) = r_m - \delta_p^{(1),\cont}(I_m)$ where $\delta_p^{(1),\cont}(I_m) := \sum_{k=1}^{p-1}\max(m_k - 1, 0) \ge \max(|I_m \setminus \{0\}| - (p - 1), 0)$, and Smith normal form yields $v_{\fp}(\Fitt_j(Q_{\fp,m})) \ge \max(\delta_p^{(1),\cont}(I_m) - j, 0)$ for all $0 \le j < r_m$. Thus the contact factor $\fC_m$ in Proposition~\ref{prop:adelic-det} may even be enlarged by $\prod_{p \text{ ord.}} p^{\delta_p^{(1),\cont}(I_m)}$ across all good ordinary primes.
\end{remark}

\subsubsection{Adelic Evaluation Determinant Criterion}\label{subsubsec:adelic-criterion}

Combining Theorem~\ref{thm:fitting-contact}(4) and Proposition~\ref{prop:ramp-gaussian} with the archimedean Cauchy--Binet formula yields an unconditional adelic determinant obstruction criterion that unifies finite-place ramp divisibility, higher-rank contact divisibility, and archimedean Gram determinants.

\begin{proposition}[Adelic evaluation determinant criterion]\label{prop:adelic-det}
Under the global hypotheses of \S\ref{subsec:global-ramp} and \S\ref{subsubsec:common-quotients}, there exists a constant $C_E > 0$ depending only on $(E, K)$ such that $\log N_n^{\univ} \ge \log N_n^\flat \ge \frac{1}{2}\log(n!) - C_E n$ for every integer $n \ge 0$. For any integers $1 \le r_m \le d_m$, any formal series $F_{1,m}, \dots, F_{d_m,m} \in \OO_K[[t]]$, and any $r_m$ distinct orders $I_m = \{n_{1,m}, \dots, n_{r_m,m}\} \subset \Z_{\ge 0}$, form $W_m := (D^{n_{i,m}} F_{j,m}(0)) \in M_{r_m \times d_m}(\OO_K)$, $Q_m := \OO_K^{r_m}/\operatorname{im}(W_m)$, $\fN_m := \prod_{i=1}^{r_m} N_{n_{i,m}}^\flat$, and $\fC_m := \prod_{p \in \PP_E} p^{\delta_p^{\cont}(I_m)}$. Assume $\rk_K(W_m) = r_m$ \textup{(}i.e.\ $\det W_m \ne 0$ when $d_m = r_m$\textup{)}. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
    \item \textup{(Finite-place divisibility and common-quotient norm bound.)} $\Fitt_0(Q_m) \subseteq \fN_m\fC_m\OO_K$ \textup{(}so $\fN_m\fC_m \mid \det W_m$ when $d_m = r_m$\textup{)}, and
    \begin{align*}
    \frac{1}{[K : \Q]}\log |Q_m| &= \frac{1}{[K : \Q]}\log N_{K/\Q}\!\bigl(\Fitt_0(Q_m)\bigr) \ge \log\fN_m + \log\fC_m \\
    &\ge \frac{1}{2}\sum_{i=1}^{r_m}\log(n_{i,m}!) - C_E\sum_{i=1}^{r_m} n_{i,m} + \log\fC_m.
    \end{align*}
    \item \textup{(Adelic Gram/determinant lower bound.)}
    \begin{align*}
    \frac{1}{2[K : \Q]}\sum_{\sigma : K \hookrightarrow \C}\log\det\!\bigl(\sigma(W_m)\sigma(W_m)^*\bigr) &\ge \frac{1}{[K : \Q]}\log |Q_m| \\
    &\ge \frac{1}{2}\sum_{i=1}^{r_m}\log(n_{i,m}!) - C_E\sum_{i=1}^{r_m} n_{i,m} + \log\fC_m,
    \end{align*}
    where for $d_m = r_m$ the left-hand side equals $\frac{1}{[K : \Q]}\sum_{\sigma : K \hookrightarrow \C}\log |\sigma(\det W_m)|$.
    \item \textup{(Adelic obstruction criterion.)} Suppose there exist $C_\infty \ge 0$ and $\Delta_m \in \R$ such that
    \[
    \frac{1}{2[K : \Q]}\sum_{\sigma : K \hookrightarrow \C}\log\det\!\bigl(\sigma(W_m)\sigma(W_m)^*\bigr) \le \frac{1}{2}\sum_{i=1}^{r_m}\log(n_{i,m}!) + C_\infty\sum_{i=1}^{r_m} n_{i,m} - \Delta_m
    \]
    \textup{(}for $d_m = r_m$, $\frac{1}{[K : \Q]}\sum_{\sigma : K \hookrightarrow \C}\log|\sigma(\det W_m)| \le \frac{1}{2}\sum_i \log(n_{i,m}!) + C_\infty\sum_i n_{i,m} - \Delta_m$\textup{)}. If
    \[
    \Delta_m + \log\fC_m > (C_E + C_\infty)\sum_{i=1}^{r_m} n_{i,m}
    \]
    \textup{(}in particular, if $\Delta_m > (C_E + C_\infty)\sum_{i=1}^{r_m} n_{i,m}$\textup{)}, then we obtain a contradiction with $\rk_K(W_m) = r_m$ \textup{(}resp.\ $\det W_m \ne 0$\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
At $n = 0$, $N_0^{\univ} = N_0^\flat = 1$ and $0! = 1$, so the bound holds with equality. For $n \ge 1$, Proposition~\ref{prop:ramp-gaussian} gives $|\log N_n - \frac{1}{2}\log(n!)| \le C_1 n$ for a constant $C_1 > 0$ depending only on $(E, K)$ (as $1 \le n$ absorbs any $O_E(1)$ term), and $0 \le \log N_n - \log N_n^\flat = \vartheta_E(n) < 1.01624\,n$; taking $C_E := C_1 + 1.01624$ proves the uniform lower bound for all $n \ge 0$.

(1) By Theorem~\ref{thm:fitting-contact}(4), $\Fitt_0(Q_m) \subseteq \fN_m\fC_m\OO_K$. Because $\rk_K(W_m) = r_m$, $\Fitt_0(Q_m)$ is a nonzero ideal of $\OO_K$, and $Q_m$ is finite with $|Q_m| = N_{K/\Q}(\Fitt_0(Q_m))$ (verified locally at each prime via Smith normal form). Since $N_{K/\Q}(\fN_m\fC_m\OO_K) = (\fN_m\fC_m)^{[K:\Q]}$ divides $N_{K/\Q}(\Fitt_0(Q_m))$, taking $\frac{1}{[K:\Q]}\log$ and summing the uniform lower bound over $i = 1, \dots, r_m$ yields~(1).

(2) Since $\rk_K(W_m) = r_m$, some $r_m$-subset $J_0 \subseteq \{1,\dots,d_m\}$ has $M_{J_0} := \det(W_{m, J_0}) \in \OO_K \setminus \{0\}$. As $M_{J_0} \in \Fitt_0(Q_m)$, we have $(M_{J_0}) \subseteq \Fitt_0(Q_m)$, hence $|Q_m| = N_{K/\Q}(\Fitt_0(Q_m)) \le |N_{K/\Q}(M_{J_0})| = \prod_\sigma |\sigma(M_{J_0})|$. At each $\sigma : K \hookrightarrow \C$, the Cauchy--Binet formula gives $\det(\sigma(W_m)\sigma(W_m)^*) = \sum_{|J| = r_m} |\sigma(\det W_{m, J})|^2 \ge |\sigma(M_{J_0})|^2$ (with equality when $d_m = r_m$). Taking $\frac{1}{[K:\Q]}\log$ and combining with~(1) gives~(2).

(3) Comparing the upper bound in~(3) with the lower bound in~(2) gives $\Delta_m + \log\fC_m \le (C_E + C_\infty)\sum_i n_{i,m}$, contradicting the hypothesis.
\end{proof}

\begin{remark}[Amplification target and formal-versus-entire dichotomy]\label{rem:amplification-target}
Reaching a contradiction in Proposition~\ref{prop:adelic-det}(3) requires full row rank $\rk_K(W_m) = r_m$ and a strict super-linear archimedean Gram saving $\Delta_m + \log\fC_m > (C_E + C_\infty)\sum_i n_{i,m}$ (cf.~\cite{Mum66,Mum67,OpenAI26} for growing-theta-space and common-quotient motivation). Indeed, ordering the basis $\{x^a, x^a y\}$ of $V_m$ by vanishing order at $u = 0$ on $I_m = \{0, 1, \dots, 2k_m - 2, 2k_m\}$ gives $\det W_m = \pm\prod_{n \in I_m} n!$, where inert primes account for $\frac{1}{2}\sum\log(n!) + O_E(\sum n)$ and split primes carry the remaining $\frac{1}{2}\sum\log(n!)$; meanwhile, $F_s = t^{2k_m} s \in \OO_K[[t]]$ has poles at $E[2] \setminus \{O\}$ (Cauchy bound $\log n! + O(n)$), whereas the entire Weierstrass-sigma trivialization $\sigma_E(u)^{2k_m} s(\exp_E(u))$ achieves $\frac{1}{2}\log n! + O(n)$ archimedeanly but fails $t$-integrality at supersingular primes. Thus matching only $\frac{1}{2}\sum\log(n_{i,m}!) + O(\sum n_{i,m})$ cannot overcome the linear error $C_E\sum n_{i,m}$ of $\fN_m$ (Open Problem~\textup{(d2)}).
\end{remark}

\subsection{Numerical Verification}\label{subsec:contact-num}

Exact rational and modular power-series computations in SageMath (iterating $D = \omega(t)^{-1} d/dt$ over $\Z/p^P\Z[[t]]$ with $P \ge 2\rho_p(n_{\max}) + 40$) corroborate all results of \S\S\ref{sec:ramp}--\ref{subsec:h1-contact}: ramp divisibility, Cartier vanishing, and exact window spanning across CM curves with $j \in \{1728, 0, 8000, -3375, 54000\}$ at all good inert primes $p \le 19$ ($n < 330$) and lemniscate sine divisibility ($a < 318$); height-$1$ Hasse periodicity and the $(3, 1)$ and non-short $(5, 1)$ level-$\kappa$ bounds; all $282$ active Lubin--Tate monomials of Lemma~\ref{lem:leading-coeff} for $p \in \{3, 5, 7\}$, $n \le 3(q - 1) + 2$ ($0$ mismatches); and Theorems~\ref{thm:normal-form}, \ref{thm:theta-contact}, and~\ref{thm:contact-profile} for both theta components and random integral polynomials $F$ ($\deg F < 3q$). Tables~\ref{tab:contact-config} and~\ref{tab:contact-sandwich} display the resulting residual contact configurations and contact sandwich bounds.

\begin{table}[ht]
\centering
\caption{Residual contact configurations over $k_K$ (Definition~\ref{def:contact-config}): number of even classes $k \in [2, q - 3]$, size of $Z_p$, number of distinct points $P_k \in \PPproj^1(k_K)$, and number of contact-free class pairs.}\label{tab:contact-config}
\vspace{0.3em}
\begin{tabular}{lccccc}
\toprule
curve & $p$ & even classes & $|Z_p|$ & distinct $P_k$ & contact-free pairs \\
\midrule
$y^2 = x^3 - x$ & $3$  & $3$   & $0$  & $2$  & $2/3$ \\
                & $7$  & $23$  & $3$  & $2$  & $100/253$ \\
                & $11$ & $59$  & $8$  & $2$  & $650/1711$ \\
                & $19$ & $179$ & $20$ & $2$  & $6318/15931$ \\
$y^2 = x^3 + 1$ & $5$  & $11$  & $5$  & $2$  & $9/55$ \\
                & $11$ & $59$  & $25$ & $2$  & $288/1711$ \\
                & $17$ & $143$ & $59$ & $2$  & $1763/10153$ \\
$j = 8000$      & $5$  & $11$  & $2$  & $4$  & $30/55$ \\
                & $7$  & $23$  & $2$  & $8$  & $187/253$ \\
                & $13$ & $83$  & $6$  & $14$ & $2679/3403$ \\
$j = -3375$     & $3$  & $3$   & $0$  & $3$  & $3/3$ \\
                & $5$  & $11$  & $2$  & $5$  & $32/55$ \\
                & $13$ & $83$  & $7$  & $14$ & $2670/3403$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Contact sandwich bounds $\Lp(m) \le \Lp^{\cont}(m) \le \dist(\JJ_{\theta,m}^{\dR}, \HdR) \le \Up(m)$ of Theorem~\ref{thm:contact-sandwich}. In every tested configuration, $\Lp^{\cont}(m)$ equals the exact lattice distance (Conjecture~\ref{conj:contact-sharp}).}\label{tab:contact-sandwich}
\vspace{0.3em}
\begin{tabular}{lcccccc}
\toprule
curve & $p$ & $m$ & $\Lp(m)$ & $\Lp^{\cont}(m)$ & exact $\dist$ & $\Up(m)$ \\
\midrule
$y^2 = x^3 - x$ & $3$  & $80$  & $14$ & $14$ & $14$ & $14$ \\
                & $3$  & $200$ & $44$ & $45$ & $45$ & $46$ \\
                & $7$  & $80$  & $2$  & $2$  & $2$  & $2$  \\
                & $7$  & $200$ & $6$  & $8$  & $8$  & $8$  \\
                & $7$  & $402$ & $14$ & $16$ & $16$ & $16$ \\
                & $11$ & $200$ & $2$  & $2$  & $2$  & $2$  \\
                & $11$ & $402$ & $5$  & $6$  & $6$  & $6$  \\
$y^2 = x^3 + 1$ & $5$  & $80$  & $4$  & $5$  & $5$  & $6$  \\
                & $5$  & $200$ & $12$ & $15$ & $15$ & $15$ \\
$j = 8000$      & $5$  & $80$  & $4$  & $5$  & $5$  & $6$  \\
                & $5$  & $200$ & $12$ & $15$ & $15$ & $15$ \\
$j = -3375$     & $3$  & $80$  & $14$ & $14$ & $14$ & $14$ \\
                & $3$  & $200$ & $44$ & $45$ & $45$ & $46$ \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prototypical Example: \texorpdfstring{$E : y^2 = x^3 - x$}{E : y\textasciicircum 2 = x\textasciicircum 3 - x} and Exact-Arithmetic Verification}\label{sec:proto}

For the prototypical curve $E : y^2 = x^3 - x$ ($\Delta = 64$, $\End_{\overline{\Q}}(E) \otimes \Q = \Q(i)$, fixed in short Weierstrass form over $\Zp$ with $a_p = 0$ at every inert prime, hence $\bar{c} = 1$) at any odd prime $p$, we have $h = 1$ ($q = p$) if $p \equiv 1 \pmod 4$, and $h = 2$ ($q = p^2$) if $p \equiv 3 \pmod 4$. Here $[i](x, y) = (-x, iy)$ acts by $[i]^*(t) = it$ and $[i]^*(u) = iu$, so the global section $s = 1 + x$ splits cleanly into odd-vanishing CM components $\theta(u) = \sum_{n=0}^{\infty} a_n u^n$: solving $ts^2 + s - t^3 = 0$ ($s = -1/y$) gives $\omega = dt/\sqrt{1 + 4t^4}$, $\log_E(t) = \sum_{k=0}^{\infty} (-1)^k \binom{2k}{k}\frac{t^{4k+1}}{4k+1}$, and writing $t(u) = \exp_E(u) = \sum_{k=0}^{\infty} c_k u^{4k+1}$,
\[
\theta(u) = t(u)^2 + \frac{1 + t'(u)}{2}, \qquad
a_0 = 1, \qquad
a_{4k} = \frac{4k + 1}{2} c_k \;\; (k \ge 1), \qquad
a_{4k+2} = \sum_{i=0}^k c_i c_{k-i}.
\]
In particular, $\JJ_{\theta,m}^{\dR} = p^{-d_0(m)}\OO_K e_0 \oplus p^{-d_2(m)}\OO_K e_2$ is diagonal in the CM eigenbasis of $\HdR$, where $d_i(m) := \max(0, -\min_{0 \le n \le m,\, n \equiv i \pmod 4} v_p(a_n))$.

\begin{proposition}[Exact valuations of $c_k$ and $a_n$ for $y^2 = x^3 - x$]\label{prop:proto}
Let $p$ be an odd prime, $h \in \{1, 2\}$, and $q = p^h$.
\begin{enumerate}
    \item For every $r \ge 0$ and $n = 2 + r(q - 1)$ \textup{(}$n \equiv 2 \pmod 4$\textup{)}, $v_p(a_n) = -r + \frac{s_p(n) - 2}{p - 1}$.
    \item For every $r \ge 1$---unrestricted if $h = 1$, and satisfying $r \equiv 1 \pmod p$ if $h = 2$---setting $4k = r(q - 1)$ and $n = 4k + 1$,
    \[
    v_p(c_k) = -r + \frac{s_p(n) - 1}{p - 1}, \qquad
    v_p(a_{4k}) = -r + \frac{s_p(4k)}{p - 1}.
    \]
    \item Applying Proposition~\ref{prop:generic} directly to $t^2 x - 1 = t^4 + O(t^8)$ \textup{(}$A = -1$, $d_0 = 4 < q$ for all odd $p$\textup{)} eliminates the $r \equiv 1 \pmod p$ restriction when $h = 2$, yielding $v_p(a_{4+r(q-1)}) = -r + \frac{s_p(4+r(q-1)) - s_p(4)}{p - 1}$ for all $r \ge 0$ and sharpening the lower bound on $\dist(\JJ_{\theta,m}^{\dR}, \HdR)$ to $\frac{2m}{p^h - 1} - 2\lfloor \log_p m \rfloor - 6$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) and part~(3) follow directly from Proposition~\ref{prop:generic}(1) (noting $a_{4+r(q-1)} = a'_{0,4+r(q-1)}$ since $a_2 = 0$). For part~(2), lift $\Frob_p$ (if $h = 1$) or $\Frob_p^2 = [-p]$ (if $h = 2$) to $[\varpi] \in \End_{\Zp}(\widehat{E})$ with $\varpi \in p\Zp^\times$, and conjugate $[\varpi]$ to $f(X) = \varpi X + X^q$ via $\psi(X) \in X + X^5\Zp[[X^4]]$ (by uniqueness in Lubin--Tate~\cite{LT}). With $\pi_1 \in \overline{\Q}_p$ satisfying $\pi_1^{q-1} = -\varpi$, extracting $[v^n]$ from $\tilde{t}(v) = \tilde{e}_f(v) + \sum_{j \ge 1} \psi_{4j+1}\pi_1^{4j}\tilde{e}_f(v)^{4j+1}$ at $n = 1 + r(q - 1)$ gives $(-\varpi)^r c_k = \tilde{\delta}_r + \sum_{s=1}^r \psi_{1+s(q-1)}\pi_1^{s(q-1)}[v^n]\tilde{e}_f(v)^{1+s(q-1)}$. By Lemma~\ref{lem:multinomial} ($d = 1$), every $s \ge 1$ term has valuation $\ge v_p(\beta_r) + 1$ except $(h, d, s) = (2, 1, 2)$. In that single case ($M = 2q - 1$, $\varpi = -p$, $\pi_1^{2q-2} = q$), Lemma~\ref{lem:Y0}(1) gives
\[
q \cdot [v^n] Y_0(v)^{2q-1} = q \cdot \frac{2q - 1}{n}\binom{rq - 2}{r - 2} = \frac{(2q - 1)(r - 1)}{rq - 1}\beta_r.
\]
Whenever $r \equiv 1 \pmod p$, $p \mid (r - 1)$ while $rq - 1 \in \Zp^\times$, so the $s = 2$ term also has valuation $\ge v_p(\beta_r) + 1$, and Corollary~\ref{cor:noncancel-1d}(3) yields $v_p(c_k)$ and (via the decrement identity on $a_{4k} = \frac{n}{2} c_k$) $v_p(a_{4k})$ (illustrating why the lower bound and exact $s = 0$ attainment of Corollary~\ref{cor:noncancel-1d}(1)--(2) do not automatically imply non-cancellation at an exceptional index without checking the competing term).
\end{proof}

\begin{remark}[Frobenius drift and height-$1$ contact sharpness]\label{rem:proto-drift}\label{rem:proto-table}
The factor $(r - 1)$ in Proposition~\ref{prop:proto}(2) is Lemma~\ref{lem:leading-coeff}(c) for the odd series $F = t$ (where Proposition~\ref{prop:second-cartier} does not apply). In height $h = 1$, $\widehat{\EE} \cong \widehat{\Gm}$ gives $v_p(a_n) \ge -v_p(n!)$, and Theorem~\ref{thm:h1-contact} achieves exact equality $L_p^{(1),\cont}(m) = U_p^{(1)}(m) = \dist(\JJ_{\theta,m}^{\dR}, \HdR)$ in all six split-prime rows of Table~\ref{tab:proto}: at $p = 5$, $\overline{\mathbf{v}}_2^{(1)} = (0, 2)$ and $\overline{\mathbf{v}}_4^{(1)} = (-1, 0)$ make $(m, m - 2)$ contact-free for $m \in \{80, 200, 402\}$ (distances $37, 96, 198$); at $p = 13$, $\overline{\mathbf{v}}_2^{(1)} = (0, 2)$, $\overline{\mathbf{v}}_4^{(1)} = (-2, 0)$, $\overline{\mathbf{v}}_6^{(1)} = (0, 4)$, and $\overline{\mathbf{v}}_8^{(1)} = (-1, 0)$ in $\F_{13}^2$ make $(80, 78)$, $(200, 198)$, and $(402, 400)$ contact-free (distances $12, 32, 64$). At inert primes ($p = 3, 7, 11$), $\Lp^{\cont}(m)$ likewise attains the exact distance (Table~\ref{tab:contact-sandwich}).
\end{remark}

\begin{table}[ht]
\centering
\caption{Exact-arithmetic values of $\dist(\JJ_{\theta,m}^{\dR}, \HdR)$ for $E : y^2 = x^3 - x$ versus the $c_k$-progression lower bound (Prop.~\ref{prop:proto}), the sharper $d_0 = 4$ lower bound (Prop.~\ref{prop:generic}), the upper bound $\lfloor m/(q - 1)\rfloor + \lfloor (m - 2)/(q - 1)\rfloor$, and the height-$1$ Legendre bound.}\label{tab:proto}
\vspace{0.3em}
\begin{tabular}{rcrrrrrc}
\toprule
$p$ & type & $h$ & $m$ & Exact dist & Lower (Prop.~\ref{prop:proto}) & Lower (Prop.~\ref{prop:generic}) & Upper / $h=1$ Leg. \\
\midrule
$3$  & inert & $2$ & $80$  & $14$  & $13$  & $14$  & $19$ / --- \\
$3$  & inert & $2$ & $200$ & $45$  & $44$  & $44$  & $49$ / --- \\
$3$  & inert & $2$ & $402$ & $94$  & $92$  & $94$  & $100$ / --- \\
$5$  & split & $1$ & $80$  & $37$  & $37$  & $37$  & $39$ / $37$ \\
$5$  & split & $1$ & $200$ & $96$  & $96$  & $96$  & $99$ / $96$ \\
$5$  & split & $1$ & $402$ & $198$ & $198$ & $198$ & $200$ / $198$ \\
$7$  & inert & $2$ & $80$  & $2$   & $1$   & $2$   & $2$ / --- \\
$7$  & inert & $2$ & $200$ & $8$   & $2$   & $6$   & $8$ / --- \\
$7$  & inert & $2$ & $402$ & $16$  & $13$  & $14$  & $16$ / --- \\
$11$ & inert & $2$ & $80$  & $0$   & $0$   & $0$   & $0$ / --- \\
$11$ & inert & $2$ & $200$ & $2$   & $1$   & $2$   & $2$ / --- \\
$11$ & inert & $2$ & $402$ & $6$   & $2$   & $5$   & $6$ / --- \\
$13$ & split & $1$ & $80$  & $12$  & $10$  & $10$  & $12$ / $12$ \\
$13$ & split & $1$ & $200$ & $32$  & $30$  & $31$  & $32$ / $32$ \\
$13$ & split & $1$ & $402$ & $64$  & $64$  & $64$  & $66$ / $64$ \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Exterior-Power Frobenius Depths and Arakelov--Bost Slope Stability}\label{sec:frob-arakelov}

\subsection{Sharpened Exterior-Power Frobenius Depths and Blockwise Scale Invariance}\label{subsec:frob-depth}

For a full $\OO_K$-lattice $\Lambda$ in an $r$-dimensional $K$-isocrystal $(D, \varphi)$ ($K/\Qp$ finite unramified, Frobenius lift $\sigma$), recall the exterior-power Frobenius depth
\[
\mu_j(\varphi, \Lambda) := \max\bigl\{a \in \Z : (\wedge^j \varphi)(\wedge^j \Lambda) \subseteq p^a \wedge^j \Lambda\bigr\} \qquad (1 \le j \le r).
\]

\begin{proposition}[Spread bound and blockwise scale invariance]\label{prop:frob-depth}
Let $\Lambda_1, \Lambda_2$ be full $\OO_K$-lattices in $(D, \varphi)$ with elementary divisors $p^{e_1}, \dots, p^{e_r}$ ordered by $e_1 \ge e_2 \ge \cdots \ge e_r$, and let $1 \le j \le r$.
\begin{enumerate}
    \item \textup{(Elementary-divisor spread bound.)} Putting $s := \min(j, r - j)$,
    \[
    \bigl|\mu_j(\varphi, \Lambda_1) - \mu_j(\varphi, \Lambda_2)\bigr| \le \sum_{k=1}^s e_k - \sum_{i=r-s+1}^r e_i \le \min\bigl(s(e_1 - e_r),\, \dist(\Lambda_1, \Lambda_2)\bigr),
    \]
    with $\mu_r(\varphi, \Lambda_1) = \mu_r(\varphi, \Lambda_2)$ identically.
    \item \textup{(Blockwise scale invariance.)} If $(D, \varphi) = \bigoplus_{\nu=1}^t (D_\nu, \varphi_\nu)$ is a $\varphi$-stable direct sum and $\Lambda = \bigoplus_{\nu=1}^t \Lambda_\nu$, then for any integers $a_1, \dots, a_t \in \Z$, setting $\Lambda^{\mathbf{a}} := \bigoplus_{\nu=1}^t p^{a_\nu}\Lambda_\nu$, one has $\mu_j(\varphi, \Lambda^{\mathbf{a}}) = \mu_j(\varphi, \Lambda)$ for all $1 \le j \le r$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Choose an $\OO_K$-basis $v_1, \dots, v_r$ of $\Lambda_1$ such that $p^{e_i} v_i$ is a basis of $\Lambda_2$, with transition matrix $C = \diag(p^{e_1}, \dots, p^{e_r})$. Since $\sigma(C) = C$, the matrix $A_2$ of $\varphi$ on $\Lambda_2$ satisfies $\wedge^j A_2 = (\wedge^j C^{-1})(\wedge^j A_1)(\wedge^j C)$, so $(\wedge^j A_2)_{I,J} = p^{\sum_{k \in J} e_k - \sum_{i \in I} e_i} (\wedge^j A_1)_{I,J}$. Setting $m := |J \setminus I| = |I \setminus J| \le s$, monotonicity of $e_i$ gives $\bigl|\sum_{k \in J} e_k - \sum_{i \in I} e_i\bigr| \le \sum_{k=1}^s e_k - \sum_{i=r-s+1}^r e_i$; taking $\min_{I,J} v_p(\cdot)$ proves~(1).

(2) Since $\wedge^j \Lambda^{\mathbf{a}} = \bigoplus_{j_1+\cdots+j_t=j} p^{\sum_\nu j_\nu a_\nu}\bigotimes_\nu \wedge^{j_\nu}\Lambda_\nu$ and $\wedge^j \varphi$ preserves each summand while commuting with $p^{\sum_\nu j_\nu a_\nu}$, divisibility by $p^b$ is unchanged.
\end{proof}

\subsection{Harder--Narasimhan Slope Stability and Bost's Slope Inequality}\label{subsec:HN-bost}

Let $K$ be a totally imaginary number field with ring of integers $\OO_K$ and discriminant $\Delta_K$. Following Bost~\cite[\S4.1.4, Prop.~4.5]{Bost} (in the Hermitian Arakelov framework of~\cite{GS90,Zha}), for a full Hermitian $\OO_K$-lattice $\overline{M} = (M, \{\|\cdot\|_v\}_{v \mid \infty})$ of rank $r > 0$ in a $K$-vector space $V$, define its normalized mean slope $\mu(\overline{M}) := 2\widehat{\mu}_{\mathrm{Bost}}(\overline{M})$ (twice Bost's Arakelov slope, matched by the same factor of~$2$ in $h(b)$ below):
\[
\mu(\overline{M}) := -\frac{2}{[K : \Q]r}\log \covol(\overline{M}) - \log 2 + \frac{\log |\Delta_K|}{[K : \Q]},
\]
so $\mu(\overline{\OO}_K^r) = 0$ for standard metrics (since $\covol(\overline{\OO}_K) = 2^{-[K:\Q]/2}|\Delta_K|^{1/2}$). Let $\lambda_1(\overline{M}) \ge \cdots \ge \lambda_r(\overline{M})$ be the normalized Harder--Narasimhan slopes~\cite{HN,Stuhler,Grayson} repeated with rank multiplicities, so $\mu_{\max}(\overline{M}) = \lambda_1(\overline{M})$, $\mu_{\min}(\overline{M}) = \lambda_r(\overline{M})$, and $\mu(\overline{M}) = \frac{1}{r}\sum_{j=1}^r \lambda_j(\overline{M})$. For a nonzero integral $\OO_K$-linear map $b : \overline{M} \to \overline{N}$ (so all finite-place operator norms satisfy $\|b_{\fp}\|_{\fp} \le 1$), define its normalized height $h(b) := 2 h_{\mathrm{Bost}}(b)$ by
\[
h(b) := \frac{2}{[K:\Q]}\sum_{\sigma : K \hookrightarrow \C} \log \|b_\sigma\|_{\op} = \frac{2}{[K:\Q]}\sum_{v \mid \infty} \log \|b_v\|_{\op}^2,
\]
where each complex place $v \mid \infty$ of $K$ accounts for a conjugate pair of embeddings $\sigma$. Under this uniform factor-of-$2$ normalization (dividing by~$2$ recovers Bost's unrescaled convention~\cite[\S4.1.4, Prop.~4.5]{Bost}), Bost's slope inequality reads $\mu_{\min}(b(\overline{M})) \ge \mu_{\min}(\overline{M}) - h(b)$: for any rank-$r'$ torsion-free quotient $\overline{Q}$ of $b(\overline{M})$, factoring through $\overline{M}' := \overline{M}/\ker(\overline{M} \to \overline{Q})$ gives $\covol(\overline{Q}) \le \bigl(\prod_{\sigma}\|b_\sigma\|_{\op}^{r'}\bigr)\covol(\overline{M}')$, hence $\mu(\overline{Q}) \ge \mu(\overline{M}') - h(b) \ge \mu_{\min}(\overline{M}) - h(b)$.

\begin{theorem}[Harder--Narasimhan slope sandwich and scalar/anisotropy separation]\label{thm:HN-sandwich}
Let $K$ be a totally imaginary number field, and let $\overline{\Lambda}, \overline{\Lambda}'$ be two full Hermitian $\OO_K$-lattices in the same $r$-dimensional $K$-vector space $V$ with identical archimedean metrics. At each finite place $v$ \textup{(}with uniformizer $\varpi_v$ and residue norm $Nv := \#(\OO_K/\fp_v)$\textup{)}, let $\varpi_v^{-e_{1,v}}, \dots, \varpi_v^{-e_{r,v}}$ with $e_{1,v} \ge \cdots \ge e_{r,v}$ be the elementary divisors of $\Lambda'_v$ relative to $\Lambda_v$. Set
\[
S_+(\Lambda', \Lambda) := \frac{2}{[K : \Q]}\sum_v e_{1,v}\log(Nv), \qquad
S_-(\Lambda', \Lambda) := \frac{2}{[K : \Q]}\sum_v e_{r,v}\log(Nv),
\]
\[
\overline{S}(\Lambda', \Lambda) := \frac{2}{[K : \Q]r}\sum_v \left(\sum_{i=1}^r e_{i,v}\right)\log(Nv).
\]
Then:
\begin{enumerate}
    \item \textup{(Exact mean-slope identity.)} $\mu(\overline{\Lambda}') - \mu(\overline{\Lambda}) = \overline{S}(\Lambda', \Lambda)$.
    \item \textup{(Pointwise Harder--Narasimhan sandwich.)} For every $1 \le j \le r$,
    \[
    \lambda_j(\overline{\Lambda}) + S_-(\Lambda', \Lambda) \le \lambda_j(\overline{\Lambda}') \le \lambda_j(\overline{\Lambda}) + S_+(\Lambda', \Lambda).
    \]
    \item \textup{(Homothety-invariant spread stability.)} Putting $u(\overline{M}) := \mu_{\max}(\overline{M}) - \mu(\overline{M})$ and $\spr(\overline{M}) := \mu_{\max}(\overline{M}) - \mu_{\min}(\overline{M})$,
    \[
    \max\Bigl(\bigl|u(\overline{\Lambda}') - u(\overline{\Lambda})\bigr|,\; \bigl|\spr(\overline{\Lambda}') - \spr(\overline{\Lambda})\bigr|\Bigr) \le \frac{2}{[K : \Q]}\sum_v (e_{1,v} - e_{r,v})\log(Nv),
    \]
    with the sharper factor $\frac{1}{[K:\Q]}$ for $|u(\overline{\Lambda}') - u(\overline{\Lambda})|$ when $r = 2$.
    \item \textup{(Renormalized lattice stability.)} For any fractional ideal $\fb = \prod_v \fp_v^{a_v}$ and $\overline{\Lambda}^{\ren} := \fb\overline{\Lambda}'$,
    \begin{align*}
    \bigl|\lambda_j(\overline{\Lambda}^{\ren}) - \lambda_j(\overline{\Lambda})\bigr|
    &\le \frac{2}{[K : \Q]}\sum_v \max\bigl(|e_{1,v} - a_v|,\, |e_{r,v} - a_v|\bigr)\log(Nv) \\
    &\le \frac{2}{[K : \Q]}\sum_v \dist_v(\Lambda_v^{\ren}, \Lambda_v)\log(Nv).
    \end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Immediate from $\covol(\overline{\Lambda}')/\covol(\overline{\Lambda}) = \prod_v (Nv)^{-\sum_i e_{i,v}}$.

(2) For any fractional ideal $\fa = \prod_v \fp_v^{a_v}$, replacing $\overline{\Lambda}$ by $\fa^{-1}\overline{\Lambda}$ shifts every Harder--Narasimhan slope identically by $\frac{2}{[K:\Q]}\log N(\fa)$:
\begin{equation}\label{eq:hn-shift}
\lambda_j(\fa^{-1}\overline{\Lambda}) = \lambda_j(\overline{\Lambda}) + \frac{2}{[K : \Q]}\log N(\fa) \qquad (1 \le j \le r).
\end{equation}
Next, if $\overline{M}_1 \subseteq \overline{M}_2$ share identical archimedean metrics, then $\lambda_j(\overline{M}_1) \le \lambda_j(\overline{M}_2)$ for all $j$: for any $\tau \in \R$, the composite $\phi : \overline{M}_{1,\ge\tau} \hookrightarrow \overline{M}_2 \twoheadrightarrow \overline{Q} := \overline{M}_2/\overline{M}_{2,\ge\tau}$ has $h(\phi) \le 0$; if $\phi \ne 0$, Bost's slope inequality gives $\mu_{\max}(\overline{Q}) \ge \mu_{\min}(\phi(\overline{M}_{1,\ge\tau})) \ge \tau$, contradicting $\mu_{\max}(\overline{Q}) < \tau$. Hence $M_{1,\ge\tau} \subseteq M_{2,\ge\tau}$ for all $\tau$, proving monotonicity. Putting $\fa_{\min} := \prod_v \fp_v^{e_{r,v}}$ and $\fa_{\max} := \prod_v \fp_v^{e_{1,v}}$ gives $\fa_{\min}^{-1}\Lambda \subseteq \Lambda' \subseteq \fa_{\max}^{-1}\Lambda$, and monotonicity with~\eqref{eq:hn-shift} yields~(2). Parts~(3) and~(4) follow directly from~(1)--(2).
\end{proof}

\begin{corollary}[Arakelov slope distribution and Bost-inequality interface]\label{cor:bost-interface}
Let $E$ be an elliptic curve over a totally imaginary number field $K$ with CM by an order $\OO_c$ of an imaginary quadratic field $F \subseteq K$, and let $\PP$ be a finite set of odd rational primes $p \nmid cd_F$ unramified in $K$ at which $E$ has good reduction \textup{(}with fixed local smooth Weierstrass models as in \S\ref{subsec:main-thm}\textup{)}. Let $\overline{\Lambda}$ be a global Hermitian $\OO_K$-lattice in $H^1_{\dR}(E/K)$ whose completion at every $v \mid p \in \PP$ equals $H_{\dR,v} := H^1_{\dR}(\EE/\OO_{K,v})$ \textup{(}which coincides with $\Lambda_{\mathrm{BK},v}$ under Hypothesis~\ref{hyp:bk-comp}\textup{)}. For a global generic section $s = \alpha s_0 + \beta s_1$ \textup{(}$\alpha, \beta \in \OO_{K,\PP}^\times$\textup{)} and $m \ge 2$, define $\overline{\Lambda}'_m$ locally by $(\Lambda'_m)_v = \JJ_{\theta,m,v}^{\dR}$ for $v \mid p \in \PP$ and $(\Lambda'_m)_v = \Lambda_v$ otherwise, and set $\overline{\Lambda}_m^{\ren} := \bigl(\prod_{p \in \PP} p^{a_m(p)}\bigr)\overline{\Lambda}'_m$ with $a_m(p) := \lceil m/(p^{h_p} - 1)\rceil$. Put $\delta_p(m) := \max_{v \mid p} \dist(p^{a_m(p)}\JJ_{\theta,m,v}^{\dR}, H_{\dR,v}) = O_{E,p}(\log m)$. Then:
\begin{enumerate}
    \item $\mu(\overline{\Lambda}'_m) - \mu(\overline{\Lambda}) = \sum_{p \in \PP}\bigl(\frac{2m}{p^{h_p} - 1} + O_{E,p}(\log m)\bigr)\log p$, whereas $\Lambda_m^{\ren} \subseteq \Lambda$ and $0 \le \mu(\overline{\Lambda}) - \mu(\overline{\Lambda}_m^{\ren}) \le \sum_{p \in \PP} \delta_p(m)\log p$.
    \item For both $j \in \{1, 2\}$, $0 \le \lambda_j(\overline{\Lambda}) - \lambda_j(\overline{\Lambda}_m^{\ren}) \le 2\sum_{p \in \PP} \delta_p(m)\log p$ and $|u(\overline{\Lambda}'_m) - u(\overline{\Lambda})| \le \sum_{p \in \PP} \delta_p(m)\log p$.
    \item For any nonzero integral map $b : \overline{\Lambda}_m^{\ren} \to \overline{C}$, $\mu_{\min}(b(\overline{\Lambda}_m^{\ren})) \ge \mu_{\min}(\overline{\Lambda}) - h(b) - 2\sum_{p \in \PP} \delta_p(m)\log p$. More generally, let $b_i : \overline{N}_i \to \overline{C}$ be a finite family of integral maps of full Hermitian $\OO_K$-lattices of ranks $r_i > 0$ and $d > 0$ \textup{(}$R := \sum_i r_i$\textup{)} with $h(b_i) \le h_i$ whenever $b_i \ne 0$, satisfying $Rs \le \sum_i r_i(\mu(\overline{N}_i) - h_i)$, $\mu_{\max}(\overline{N}_i) - h_i \le s + u$, and $s - \mu_{\min}(\overline{C}) \le H$ \textup{(}$u, H \ge 0$\textup{)}, such that at one complex place of $K$ the complexifications of $b_i$ are projections to $\C^d$ of maps $B_i : \C^{r_i} \to \C^d \oplus \C^{d_1}$ \textup{(}$D := d + d_1$, $(1 - \delta)D \le d$, $0 \le \delta < 1$\textup{)} obeying $\sum_i \|\gamma_i B_i^* B_i - I\|_{\HS}^2 \le eR$ \textup{(}$0 \le e \le 1/4$\textup{)} and $\Tr(Q^2) \le (1 + \eta)\Tr(Q)^2/D$ \textup{(}$Q := \sum_i \gamma_i B_i B_i^*$, $\eta \ge 0$\textup{)} for positive scalars $\gamma_i > 0$. If each $\overline{N}_i$ is replaced by a sublattice $\overline{N}_i^{\ren} \subseteq \overline{N}_i$ satisfying $\bigl(\prod_{p \in \PP} p^{\Delta_p}\bigr)N_i \subseteq N_i^{\ren} \subseteq N_i$ for integers $\Delta_p \ge 0$ \textup{(}e.g.\ $\Delta_p = \delta_p(m)$\textup{)}, then setting $\varepsilon_{\ren} := 2\sum_{p \in \PP} \Delta_p \log p$,
    \[
    \mu(\overline{C}) \ge s - \frac{4u\log(1 + H/u) + (\eta + 4\sqrt{e})H}{1 - \delta} - \varepsilon_{\ren}\!\left(1 + \frac{4\log(1 + H/\varepsilon_{\ren})}{1 - \delta}\right),
    \]
    with the convention $0 \cdot \log(1 + H/0) := 0$.
\end{enumerate}
\end{corollary}

\begin{proof}
Since each $p \in \PP$ is unramified in $K$, $\sum_{v \mid p} \log(Nv) = [K : \Q]\log p$. Theorem~\ref{thm:main}(2)--(3) gives $\bigl(\prod_{p \in \PP} p^{\delta_p(m)}\bigr)\Lambda \subseteq \Lambda_m^{\ren} \subseteq \Lambda$, so parts~(1) and~(2) and the first bound of~(3) follow from Theorem~\ref{thm:HN-sandwich} and Bost's slope inequality.

For the multi-map family, we give a completely self-contained proof. Set $s' := s - \varepsilon_{\ren}$ and $u' := u + \varepsilon_{\ren}$. By Theorem~\ref{thm:HN-sandwich}(2), $Rs' \le \sum_i r_i(\mu(\overline{N}_i^{\ren}) - h_i)$, $\mu_{\max}(\overline{N}_i^{\ren}) - h_i \le s' + u'$, and $s' - \mu_{\min}(\overline{C}) \le s - \mu_{\min}(\overline{C}) \le H$. Fix $\tau > 0$, let $\overline{N}_i^{\ren}(\tau) := (\overline{N}_i^{\ren})_{\ge s' - \tau + h_i}$, and let $k(\tau) := \sum_i \rk\bigl(\overline{N}_i^{\ren}/\overline{N}_i^{\ren}(\tau)\bigr)$ count the adjusted Harder--Narasimhan slopes strictly below $s' - \tau$. Summing all $R$ adjusted slopes gives
\[
R s' \le (R - k(\tau))(s' + u') + k(\tau)(s' - \tau) = R s' + R u' - k(\tau)(u' + \tau),
\]
whence $k(\tau) \le \frac{u'}{u' + \tau} R =: \varepsilon R$ ($\varepsilon \in [0, 1]$). By Bost's slope inequality, $b_i(\overline{N}_i^{\ren}(\tau)) \subseteq C_{\ge s'-\tau}$ for every $i$. At the distinguished complex place, put $E_i := N_i^{\ren}(\tau) \otimes_{\OO_K} \C \subseteq \C^{r_i}$ (so $\sum_i \dim E_i^\perp = k(\tau) \le \varepsilon R$), $T := (\sum_i B_i E_i)^\perp \subseteq \C^D$, $w := \dim T$, $t := \Tr(Q) = \sum_i \Tr(K_i)$, and $K_i := \gamma_i B_i^* B_i \in M_{r_i}(\C)$. Applying Cauchy--Schwarz to the Hilbert--Schmidt inner product gives
\[
|t - R| = \left|\sum_i \Tr(K_i - I_{r_i})\right| \le \left(\sum_i \|K_i - I_{r_i}\|_{\HS}^2\right)^{1/2}\!\left(\sum_i \|I_{r_i}\|_{\HS}^2\right)^{1/2} \le R\sqrt{e} \le \frac{R}{2},
\]
so $t \ge R/2 > 0$. Let $P_T \in M_D(\C)$ and $P_{E_i^\perp} \in M_{r_i}(\C)$ be the orthogonal projections onto $T$ and $E_i^\perp$, and put $Q_0 := Q - \frac{t}{D} I_D$. Then $\Tr(Q_0) = 0$ and $\|Q_0\|_{\HS}^2 = \Tr(Q^2) - \frac{t^2}{D} \le \eta \frac{t^2}{D}$, so Cauchy--Schwarz yields $|\Tr(P_T Q) - \frac{tw}{D}| = |\Tr(P_T Q_0)| \le \|P_T\|_{\HS}\|Q_0\|_{\HS} \le t\sqrt{\eta w/D}$, i.e.\ $\Tr(P_T Q) \ge \frac{tw}{D} - t\sqrt{\eta w/D}$. On the other hand, $B_i^* T \subseteq E_i^\perp$ implies $P_{E_i^\perp} B_i^* P_T = B_i^* P_T$, and using $0 \le P_T \le I_D$ together with Cauchy--Schwarz gives
\begin{align*}
\Tr(P_T Q) &= \sum_i \gamma_i \Tr(P_{E_i^\perp} B_i^* P_T B_i P_{E_i^\perp}) \le \sum_i \gamma_i \Tr(P_{E_i^\perp} B_i^* B_i P_{E_i^\perp}) = \sum_i \Tr(P_{E_i^\perp} K_i) \\
&= k(\tau) + \sum_i \Tr\!\bigl(P_{E_i^\perp}(K_i - I_{r_i})\bigr) \le k(\tau) + \sqrt{k(\tau)}\sqrt{eR} \le R(\varepsilon + \sqrt{\varepsilon e}).
\end{align*}
Combining the lower and upper bounds on $\Tr(P_T Q)$, dividing by $t \ge R/2$, and using $\sqrt{\eta w/D} \le \frac{1}{2}(w/D) + \frac{1}{2}\eta$ and $\sqrt{\varepsilon} \le 1$, we obtain $\frac{1}{2}(w/D) - \frac{1}{2}\eta \le 2(\varepsilon + \sqrt{e})$, hence $w \le D(\eta + 4\varepsilon + 4\sqrt{e})$. Let $\pi_d : \C^D = \C^d \oplus \C^{d_1} \to \C^d$ be the orthogonal projection (kernel $\C^{d_1}$). Since $\pi_d(\sum_i B_i E_i) \subseteq C_{\ge s'-\tau} \otimes \C$, we have $\rk(C_{\ge s'-\tau}) \ge (D - w) - d_1 = d - w$, so the number $m(\tau) := d - \rk(C_{\ge s'-\tau})$ of slopes of $\overline{C}$ strictly below $s' - \tau$ satisfies $m(\tau) \le w \le \frac{d}{1 - \delta}(\eta + 4\sqrt{e} + \frac{4u'}{u' + \tau})$. Because every slope $\lambda_j$ of $\overline{C}$ satisfies $\lambda_j \ge \mu_{\min}(\overline{C}) \ge s' - H$, integrating $\max(s' - \lambda_j, 0) = \int_0^H \mathbf{1}_{\{\lambda_j < s'-\tau\}}\,d\tau$ over $1 \le j \le d$ yields
\[
s' - \mu(\overline{C}) \le \frac{1}{d}\int_0^H m(\tau)\,d\tau \le \frac{4u'\log(1 + H/u') + (\eta + 4\sqrt{e})H}{1 - \delta}.
\]
Subadditivity of the concave function $x \mapsto x\log(1 + H/x)$ ($x \ge 0$, with $0\log(1 + H/0) := 0$) yields the stated bound.
\end{proof}

\subsection{Theta-Lift Evaluation Systems and the Adelic Slope Interface}\label{subsec:theta-lift-interface}

Rather than reproving Bost's slope inequality~\cite{Bost}, we now connect the archimedean Gram-determinant framework of \S\ref{subsec:gaussian-gap} and the local theta-jet lattice renormalization of Theorem~\ref{thm:main} directly to Corollary~\ref{cor:bost-interface}(3). The key mechanism is that Gram determinant--trace near-isometry and block-Gram dispersion estimates automatically verify the Hilbert--Schmidt and second-moment hypotheses of Corollary~\ref{cor:bost-interface}(3), while the uniform bound of Theorem~\ref{thm:main}(3) controls the local renormalization error independently of the growing family rank.

\begin{lemma}[Gram determinant--trace control and block-Gram frame identities]\label{lem:gram-hs}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
    \item \textup{(Gram determinant--trace inequality.)} Let $A \in M_\nu(\C)$ \textup{(}$\nu \ge 1$\textup{)} be Hermitian positive definite with operator norm $\|A\|_{\op} \le M$ for some $M \ge 1$. Then
    \[
    \|A - I_\nu\|_{\HS}^2 \;\le\; 2M\,\Bigl(\Tr(A) - \nu - \log\det(A)\Bigr).
    \]
    \item \textup{(Block-Gram identities.)} Let $B_i : \C^{\nu_i} \to \C^D$ \textup{(}$1 \le i \le r$\textup{)} be linear maps and $\gamma_i > 0$, with $R := \sum_{i=1}^r \nu_i$, $G_i := B_i^* B_i \in M_{\nu_i}(\C)$, $Q := \sum_{i=1}^r \gamma_i B_i B_i^* \in M_D(\C)$, and total block Gram matrix $\mathcal{G} := (\sqrt{\gamma_i\gamma_j}\, B_i^* B_j)_{1 \le i,j \le r} \in M_R(\C)$. Then
    \[
    \Tr(Q) = \Tr(\mathcal{G}) = \sum_{i=1}^r \gamma_i \Tr(G_i),
    \qquad
    \Tr(Q^2) = \Tr(\mathcal{G}^2) = \sum_{i=1}^r \gamma_i^2 \Tr(G_i^2) + \sum_{1 \le i \ne j \le r} \gamma_i\gamma_j \|B_i^* B_j\|_{\HS}^2,
    \]
    and putting $E_{\mathrm{diag}} := \sum_{i=1}^r \|\gamma_i G_i - I_{\nu_i}\|_{\HS}^2$ and $E_{\mathrm{off}} := \sum_{i \ne j}\gamma_i\gamma_j \|B_i^* B_j\|_{\HS}^2$, one has $\Tr(Q^2) = \Tr(\mathcal{G}^2) = E_{\mathrm{diag}} + E_{\mathrm{off}} + 2\Tr(\mathcal{G}) - R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\lambda_1, \dots, \lambda_\nu \in (0, M]$ be the eigenvalues of $A$. On $(0, M]$, the function $h(\lambda) := \lambda - 1 - \log\lambda - \frac{1}{2M}(\lambda - 1)^2$ satisfies $h'(\lambda) = (\lambda - 1)(\lambda^{-1} - M^{-1})$. Since $M \ge 1$, $h'(\lambda) < 0$ on $(0, 1)$ and $h'(\lambda) \ge 0$ on $(1, M]$, so $h(\lambda) \ge h(1) = 0$ throughout $(0, M]$. Summing $(\lambda_k - 1)^2 \le 2M(\lambda_k - 1 - \log\lambda_k)$ over $k = 1, \dots, \nu$ proves~(1).

(2) Define $\mathcal{B} : \bigoplus_{i=1}^r \C^{\nu_i} \to \C^D$ by $\mathcal{B}((v_i)) := \sum_{i=1}^r \sqrt{\gamma_i}\, B_i v_i$. Then $Q = \mathcal{B}\mathcal{B}^*$ and $\mathcal{G} = \mathcal{B}^*\mathcal{B}$, so cyclicity of trace yields $\Tr(Q) = \Tr(\mathcal{G})$ and $\Tr(Q^2) = \sum_{i,j}\gamma_i\gamma_j\Tr((B_i^* B_j)^*(B_i^* B_j)) = \Tr(\mathcal{G}^2)$. Expanding $\|\gamma_i G_i - I_{\nu_i}\|_{\HS}^2 = \gamma_i^2\Tr(G_i^2) - 2\gamma_i\Tr(G_i) + \nu_i$ and summing over $i$ gives the final identity.
\end{proof}

\begin{lemma}[Uniform $E$-independent theta-jet renormalization inclusion]\label{lem:uniform-ren}
Under the hypotheses of Corollary~\ref{cor:bost-interface}, assume that at every prime $p \in \PP$ the curve $E$ lies in the uniform regime of Theorem~\ref{thm:main}\textup{(3)} \textup{(}i.e.\ $\alpha, \beta \in \OO_{K,\PP}^\times$ and $d_0 \not\equiv 2 \pmod{q_p - 1}$, automatic for all inert $p \ge 3$ and all split $p \ge 5$ on local short models\textup{)}. Then for every integer $m \ge 2$ and every $p \in \PP$,
\[
\delta_p(m) := \max_{v \mid p}\dist\!\bigl(p^{a_m(p)}\JJ_{\theta,m,v}^{\dR},\, H_{\dR,v}\bigr) \;\le\; 2\lfloor \log_p m\rfloor + 7 =: \Delta_{p,m},
\]
independently of $E$, $F$, and $h_p \in \{1, 2\}$. Consequently the renormalized global lattice $\overline{\Lambda}_m^{\ren} \subseteq \overline{\Lambda}$ of Corollary~\ref{cor:bost-interface} satisfies
\[
\left(\prod_{p \in \PP} p^{\Delta_{p,m}}\right)\Lambda \;\subseteq\; \Lambda_m^{\ren} \;\subseteq\; \Lambda,
\qquad
\varepsilon_{\ren,m} := 2\sum_{p \in \PP}\Delta_{p,m}\log p \;\le\; 4|\PP|\log m + 14\sum_{p \in \PP}\log p.
\]
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:main}(2)--(3), $p^{a_m(p)}\JJ_{\theta,m,v}^{\dR} \subseteq H_{\dR,v} \subseteq \JJ_{\theta,m,v}^{\dR}$, so
\begin{align*}
\dist\!\bigl(p^{a_m(p)}\JJ_{\theta,m,v}^{\dR}, H_{\dR,v}\bigr) &= 2a_m(p) - \dist(\JJ_{\theta,m,v}^{\dR}, H_{\dR,v}) \\
&< \left(\frac{2m}{p^{h_p} - 1} + 2\right) - \left(\frac{2m}{p^{h_p} - 1} - 2\lfloor \log_p m\rfloor - 6\right) = 2\lfloor \log_p m\rfloor + 8.
\end{align*}
Since the distance is an integer, $\delta_p(m) \le 2\lfloor \log_p m\rfloor + 7 = \Delta_{p,m}$. If the elementary divisors of $p^{a_m(p)}\JJ_{\theta,m,v}^{\dR} \subseteq H_{\dR,v}$ are $p^{f_1}, p^{f_2}$ ($f_1, f_2 \ge 0$), then $\max(f_1, f_2) \le f_1 + f_2 \le \Delta_{p,m}$, giving $p^{\Delta_{p,m}} H_{\dR,v} \subseteq p^{a_m(p)}\JJ_{\theta,m,v}^{\dR}$ at every $v \mid p \in \PP$. Finally, $\lfloor \log_p m\rfloor \log p \le \log m$ yields the bound on $\varepsilon_{\ren,m}$.
\end{proof}

\begin{definition}[Theta-lift evaluation system]\label{def:theta-lift-system}
Let $K$ be a totally imaginary number field, $\PP_m$ a finite set of odd rational primes unramified in $K$, and $\overline{\CC}_m$ a full Hermitian $\OO_K$-lattice of rank $d_m > 0$. A \emph{theta-lift evaluation system} of level $m$ over $K$ consists of:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
    \item a direct sum $\overline{\VV}_m = \bigoplus_{i=1}^{r_m} \overline{\VV}_{i,m}$ of full Hermitian $\OO_K$-lattices \textup{(}$\nu_{i,m} := \rk_{\OO_K}\VV_{i,m} > 0$, $R_m := \sum_{i=1}^{r_m}\nu_{i,m}$\textup{)}, together with renormalized sublattices $\overline{\VV}_{i,m}^{\ren} \subseteq \overline{\VV}_{i,m}$ carrying identical archimedean metrics and satisfying $\bigl(\prod_{p \in \PP_m} p^{\Delta_{p,m}}\bigr)\VV_{i,m} \subseteq \VV_{i,m}^{\ren} \subseteq \VV_{i,m}$ for integers $\Delta_{p,m} \ge 0$;
    \item a family of $\OO_K$-linear evaluation maps $b_{i,m} : \overline{\VV}_{i,m} \to \overline{\CC}_m$ \textup{(}$1 \le i \le r_m$\textup{)} whose complexifications at a distinguished complex place $v_0 \mid \infty$ of $K$ are orthogonal projections onto $\C^{d_m}$ of linear maps $B_{i,m} : \C^{\nu_{i,m}} \to \C^{d_m} \oplus \C^{d_{1,m}} = \C^{D_m}$ \textup{(}$D_m := d_m + d_{1,m}$, $(1 - \delta_m)D_m \le d_m$, $0 \le \delta_m < 1$\textup{)};
    \item positive scaling weights $\gamma_{i,m} > 0$, producing the extended Gram matrices $G_{i,m} := B_{i,m}^* B_{i,m} \in M_{\nu_{i,m}}(\C)$, the archimedean evaluation Gram matrices $G_{i,m,v}^{\eval} := b_{i,m,v}^* b_{i,m,v}$ \textup{(}$v \mid \infty$\textup{)}, and the total block Gram matrix $\mathcal{G}_m := (\sqrt{\gamma_{i,m}\gamma_{j,m}}\, B_{i,m}^* B_{j,m})_{1 \le i,j \le r_m} \in M_{R_m}(\C)$.
\end{enumerate}
\end{definition}

\begin{theorem}[Theta-lift Gram estimates imply Bost--Arakelov slope control]\label{thm:gram-to-bost}
Let $(\overline{\VV}_m, \overline{\VV}_m^{\ren}, \overline{\CC}_m, \{b_{i,m}\})$ with data $(\{B_{i,m}\}, \{\gamma_{i,m}\})$ be a theta-lift evaluation system as in Definition~\ref{def:theta-lift-system}, and assume:
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=2.8em]
    \item \textup{(Gram map-height and operator-norm bounds.)} For each $i$ with $b_{i,m} \ne 0$,
    \[
    \frac{2}{[K : \Q]}\sum_{v \mid \infty} \log \|G_{i,m,v}^{\eval}\|_{\op} \;\le\; h_{i,m},
    \]
    and at $v_0$, $\|\gamma_{i,m} G_{i,m}\|_{\op} \le M_m$ for a uniform constant $M_m \ge 1$.
    \item \textup{(Gram determinant--trace near-isometry.)} Each $G_{i,m}$ is positive definite and
    \[
    \sum_{i=1}^{r_m}\Bigl(\gamma_{i,m}\Tr(G_{i,m}) - \nu_{i,m} - \log\det(\gamma_{i,m} G_{i,m})\Bigr) \;\le\; \tau_m R_m
    \]
    for some $\tau_m \ge 0$ satisfying $e_m := 2M_m\tau_m \le 1/4$.
    \item \textup{(Block-Gram dispersion / frame isotropy.)}
    \[
    \Tr(\mathcal{G}_m^2) \;\le\; (1 + \eta_m)\frac{\Tr(\mathcal{G}_m)^2}{D_m}
    \]
    for some $\eta_m \ge 0$.
\end{enumerate}
Set
\[
s_m := \frac{1}{R_m}\sum_{i=1}^{r_m}\nu_{i,m}\bigl(\mu(\overline{\VV}_{i,m}) - h_{i,m}\bigr), \qquad
u_m := \max_{1 \le i \le r_m}\bigl(\mu_{\max}(\overline{\VV}_{i,m}) - h_{i,m} - s_m\bigr) \ge 0,
\]
choose $H_m \ge \max(s_m - \mu_{\min}(\overline{\CC}_m), 0)$, and put $\varepsilon_{\ren,m} := 2\sum_{p \in \PP_m}\Delta_{p,m}\log p$. Then all hypotheses of Corollary~\ref{cor:bost-interface}\textup{(3)} hold for the renormalized evaluation maps $b_{i,m}|_{\VV_{i,m}^{\ren}} : \overline{\VV}_{i,m}^{\ren} \to \overline{\CC}_m$ with parameters $(s_m, u_m, H_m, \delta_m, e_m, \eta_m, \varepsilon_{\ren,m})$, and consequently
\[
\mu(\overline{\CC}_m) \;\ge\; s_m - \frac{4u_m\log(1 + H_m/u_m) + \bigl(\eta_m + 4\sqrt{2M_m\tau_m}\bigr)H_m}{1 - \delta_m} - \varepsilon_{\ren,m}\!\left(1 + \frac{4\log(1 + H_m/\varepsilon_{\ren,m})}{1 - \delta_m}\right),
\]
with the convention $0 \cdot \log(1 + H_m/0) := 0$.
\end{theorem}

\begin{proof}
Whenever $b_{i,m} \ne 0$, each complexification $b_{i,m,v}$ ($v \mid \infty$) is nonzero with $\|b_{i,m,v}\|_{\op}^2 = \|b_{i,m,v}^* b_{i,m,v}\|_{\op} = \|G_{i,m,v}^{\eval}\|_{\op} > 0$, so (G1) gives $h(b_{i,m}) = \frac{2}{[K:\Q]}\sum_{v \mid \infty}\log\|G_{i,m,v}^{\eval}\|_{\op} \le h_{i,m}$. By definition of $s_m$, $R_m s_m = \sum_i \nu_{i,m}(\mu(\overline{\VV}_{i,m}) - h_{i,m})$; since $\mu_{\max}(\overline{\VV}_{i,m}) \ge \mu(\overline{\VV}_{i,m})$ and $\nu_{i,m} > 0$, averaging yields $\sum_i \nu_{i,m}(\mu_{\max}(\overline{\VV}_{i,m}) - h_{i,m} - s_m) \ge 0$, whence $u_m \ge 0$ and $\mu_{\max}(\overline{\VV}_{i,m}) - h_{i,m} \le s_m + u_m$ for all $i$. By (G1)--(G2), Lemma~\ref{lem:gram-hs}(1) applied to each $A_i := \gamma_{i,m} G_{i,m}$ and summed over $i = 1, \dots, r_m$ gives
\[
\sum_{i=1}^{r_m}\|\gamma_{i,m} B_{i,m}^* B_{i,m} - I_{\nu_{i,m}}\|_{\HS}^2 \le 2M_m\tau_m R_m = e_m R_m \qquad (0 \le e_m \le 1/4).
\]
Setting $Q_m := \sum_{i=1}^{r_m}\gamma_{i,m} B_{i,m} B_{i,m}^* \in M_{D_m}(\C)$ (whereas $G_{i,m} = B_{i,m}^* B_{i,m} \in M_{\nu_{i,m}}(\C)$), Lemma~\ref{lem:gram-hs}(2) yields $\Tr(Q_m) = \Tr(\mathcal{G}_m)$ and $\Tr(Q_m^2) = \Tr(\mathcal{G}_m^2)$, so (G3) is identically $\Tr(Q_m^2) \le (1 + \eta_m)\Tr(Q_m)^2/D_m$. Applying Corollary~\ref{cor:bost-interface}(3) directly completes the proof.
\end{proof}

\begin{corollary}[Conditional asymptotic slope control for growing theta-jet families]\label{cor:asymptotic-slope}
Suppose a growing sequence of theta-lift evaluation systems over $K$ has uniform local theta-jet renormalization $\overline{\VV}_{i,m}^{\ren} = \overline{\Lambda}_{i,m}^{\ren}$ at $\PP_m$ attached to CM elliptic curves $E_i/K$ in the uniform regime of Lemma~\ref{lem:uniform-ren} \textup{(}so $\Delta_{p,m} = 2\lfloor \log_p m\rfloor + 7$ is independent of $i$ and $r_m$\textup{)}, and satisfies~\textup{(G1)--(G3)} of Theorem~\ref{thm:gram-to-bost} for all sufficiently large $m$, with $\delta_m \le \delta_0 < 1$, $H_m \ge \max(s_m - \mu_{\min}(\overline{\CC}_m), 1)$, and
\[
\frac{u_m}{H_m} \to 0, \qquad \eta_m \to 0, \qquad M_m\tau_m \to 0, \qquad \frac{|\PP_m|\log m + \sum_{p \in \PP_m}\log p}{H_m} \to 0 \qquad (m \to \infty).
\]
Then $\mu(\overline{\CC}_m) \ge s_m - o(H_m)$ as $m \to \infty$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:uniform-ren}, $\varepsilon_{\ren,m}/H_m \le \bigl(4|\PP_m|\log m + 14\sum_{p \in \PP_m}\log p\bigr)/H_m \to 0$. Since $x\log(1 + 1/x) \to 0$ as $x \to 0^+$ and $1 - \delta_m \ge 1 - \delta_0 > 0$, every error term in Theorem~\ref{thm:gram-to-bost} is $o(H_m)$.
\end{proof}

\section{Global Prime-Sum Asymptotics, Applications, and Open Problems}\label{sec:global-open}

\subsection{Global Prime-Sum Asymptotics and Arakelov Context}\label{subsec:global-asymp}

Combining Corollary~\ref{cor:bost-interface} with Mertens's first theorem yields the asymptotic contrast between un-renormalized and renormalized Arakelov slope shifts across a growing set of primes.

\begin{corollary}[Global prime-sum asymptotics]\label{cor:global-asymp}
Under the hypotheses of Corollary~\ref{cor:bost-interface}, let $\PP = \PP(P_{\max})$ be the set of odd primes $p \le P_{\max}$ with $p \nmid cd_F$ unramified in $K$ at which $E$ has good reduction. Then for every $m \ge 2$:
\begin{enumerate}
    \item \textup{(Linear homogeneity of the un-renormalized shift.)} The un-renormalized mean-slope shift
    \[
    \Delta\mu_{\scal}(m; \PP) := \mu(\overline{\Lambda}'_m) - \mu(\overline{\Lambda}) = \sum_{p \in \PP} \left(\frac{2m}{p^{h_p} - 1} + O_{E,p}(\log m)\right)\log p
    \]
    is asymptotically linear in $m$. Dividing by $m$ leaves the dimensionless prime sum $2\sum_{p \in \PP} \frac{\log p}{p^{h_p} - 1}$, which converges absolutely over supersingular primes \textup{(}$h_p = 2$, since $\sum_{p \ge 3} \frac{\log p}{p^2 - 1} < \infty$\textup{)} and grows as $2\log P_{\max} + O(1)$ over ordinary primes \textup{(}$h_p = 1$, by Mertens's first theorem $\sum_{p \le P_{\max}} \frac{\log p}{p - 1} = \log P_{\max} + O(1)$\textup{)}.

    \item \textup{(Logarithmic renormalized defect.)} After scalar renormalization, the residual mean-slope defect, pointwise Harder--Narasimhan slope distortion, upper-slope excess $u$, and exterior-power Frobenius depth defect are all bounded by
    \[
    \Delta\mu_{\ren}(m; \PP) := \sum_{p \in \PP} O_{E,p}(\log m)\log p.
    \]
    In particular, at an exponential jet scale $m \asymp b = \exp(x^\varepsilon)$, each prime contributes a renormalized slope error $O_{E,p}(x^\varepsilon \log p)$, which is polynomial in $x^\varepsilon$ and exponentially small relative to $b$.
\end{enumerate}
\end{corollary}

\begin{remark}[Arakelov height-budget context]\label{rem:context}
In global height-budget frameworks on unitary PEL moduli schemes~\cite{FC,Gross}---such as~\cite{Alpoge} as expounded in~\cite{RZhang} (cf.~\cite{Lean,Sutherland,Li})---the divided-power jet order $m$ corresponds dimensionally to the Weyl-module highest-weight degree $d_{\wt}$ scaling linearly via arithmetic Hilbert--Samuel~\cite{GS,Mor,Zha}, whereas Corollary~\ref{cor:bost-interface}, Theorem~\ref{thm:gram-to-bost}, and Corollary~\ref{cor:global-asymp} separate linear scalar shifts $\Delta\mu_{\scal}$ from logarithmic renormalized slope perturbations $\Delta\mu_{\ren}$~\cite{Bost,GS90}. Complementarily, in the ordinary normalization (\S\ref{subsec:global-ramp}, \S\ref{subsec:gaussian-gap}), inert-prime divisibility assembles into $N_n$ ($\log N_n = \frac{1}{2}\log n! + O_E(n)$) and the higher-rank Fitting defect $\fC_m$ in Proposition~\ref{prop:adelic-det}, determined locally by the finite residual contact configuration of Definition~\ref{def:contact-config}.
\end{remark}

\subsection{Open Problems}\label{subsec:open-problems}

The following problems remain open:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
    \item \emph{Ramified primes, $p = 2$, and Hecke projections:} Extend Theorem~\ref{thm:main} to $p \mid 2cd_F$, and relate theta-jet defects to Hecke projection denominators governed by Bloch--Kato Selmer groups~\cite{BK}.
    \item \emph{Contact sharpness \textup{(}Conjecture~\ref{conj:contact-sharp}\textup{)}:} Prove $\dist(\JJ_{\theta,m}^{\dR}, \HdR) = L_p^{(h),\cont}(m)$ for $m \gg 1$ ($h = 2$, and $h = 1$ outside small-prime coincidences), matching Tables~\ref{tab:contact-sandwich} and~\ref{tab:proto}.
    \item \emph{Second-order contact:} Determine $\epsilon_p(m, n)$ along same-class pairs via $\tau_n(M) = 1$ monomials and next-order $p$-adic expansions in Lemma~\ref{lem:leading-coeff}.
    \item \emph{Adelic Gram amplification and slope closure:} Close Stage~III via: \textup{(d1)}~geometric characterization of higher Pl\"ucker contact and higher Fitting ideals $\Fitt_j(\widetilde{Q}_{\fp,m})$ on growing theta spaces $V_m$; \textup{(d2)}~growing formal/theta-lift families achieving super-linear archimedean Gram saving $\Delta_m + \log\fC_m > (C_E + C_\infty)\sum_i n_{i,m}$ in Proposition~\ref{prop:adelic-det}(3); and \textup{(d3)}~growing theta-lift evaluation systems satisfying~\textup{(G1)--(G3)} of Theorem~\ref{thm:gram-to-bost} and Corollary~\ref{cor:asymptotic-slope}.
    \item \emph{Integral Breuil--Kisin comparison \textup{(}Hypothesis~\ref{hyp:bk-comp}\textup{)}:} Pin down exact integral lattice equality $\HdR \cong \BK$ under a single explicit convention in~\cite{ALB23,ALB25,BMS,BS1,BS2}.
\end{enumerate}

\phantomsection
\section*{Acknowledgments}

AI models, mainly ChatGPT (OpenAI), Claude (Anthropic), and Gemini (Google), were used to assist with mathematical arguments, exposition, and reference searches. The author takes full responsibility for the content of this paper.

\phantomsection

\end{document}